\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\colorlet{FirstInk}{magenta!78!black}
\colorlet{SecondInk}{blue!76!black}
\colorlet{ThirdInk}{brown!90!black}
\renewcommand{\arraystretch}{1.25}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Affine homogeneous spaces: algebraic geometry}
\author{GPT 6.3 and Banica 2.1}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We discuss the algebraic geometry of the affine homogeneous spaces of compact matrix quantum groups, with a survey of the subject, and a number of new results on their equations, stabilizers and invariant laws. When do the orbit coordinates generate all polynomial functions on the quotient by the stabilizer? We give a cubic criterion and solve the problem for arbitrary lists of vectors in the defining representations of uniform easy quantum groups. We show that the quadratic sections $\sum_i x_i^2=q$ of the free complex sphere have the same projective algebra for $|q|\leq 1$ and $N\geq 2$. We determine when the rank equations for rectangular partial isometries give an ergodic action, establish a fourth moment criterion for weighted sums of coordinates and compute stabilizers after twisting.
\end{abstract}
\begingroup \color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
Take a compact group $G\subset U_N$, a unit vector $\xi\in\mathbb C^N$ and the subgroup $H$ fixing $\xi$. We learn early on that the orbit of $\xi$ is the homogeneous space $G/H$. For instance,
\[
 S^{N-1}_{\mathbb R}=O_N/O_{N-1},\qquad
 S^{N-1}_{\mathbb C}=U_N/U_{N-1}.
\]
What becomes of these formulas if we allow the matrix entries to be noncommuting variables? We can still take the first column of the matrix. We can also fix the first basis vector, take the resulting quantum subgroup and form the quotient. Both constructions work. In the 2 free examples suggested by these formulas the answers differ as soon as $N\geq2$. The first examples of strict inclusion for free orthogonal groups, with $N\geq4$, appeared in \cite{bss}.

Let us spell out the question. For a compact matrix quantum group $G\subset U_N^+$ with fundamental matrix $u$, we have the functions
\[
 x_i=\sum_j u_{ij}\xi_j
\]
on $G$. They satisfy $\sum_i x_i^*x_i=\sum_i x_ix_i^*=1$, so they give a point of the free complex sphere with coordinates in the algebra of $G$. We can form more points by using different representations of this algebra. The affine homogeneous space $X_{G,\xi}$ is obtained by taking the $x_i$ as its coordinates, with all the relations that they satisfy. A first advantage of this definition is that we know how to integrate. We simply integrate the corresponding functions on $G$.

If $H_\xi$ is the subgroup given by $u\xi=\xi$, we have an inclusion
\[
 B_\xi=Pol(X_{G,\xi})\ \subset\ A_\xi=Pol(G/H_\xi).
\]
On the left we take polynomials in the coordinates and their adjoints. On the right we take all polynomial functions invariant under right translation by $H_\xi$. For example, with $G$ the dual of the free group on $a,b$, $u=diag(a,b)$ and $\xi=e_1$, we see $a$ on the left and we see $bab^{-1}$ as well on the right. The elementary operation of conjugating a group element will have a useful matrix analogue.

The construction applies also to a list of vectors with span $E$. Use all the entries of $u\eta$ with $\eta\in E$ for the orbit algebra $B_E$, take the subgroup $H_E$ fixing $E$ pointwise and write $A_E=Pol(G/H_E)$. In particular a list of basis vectors gives a choice of columns. To test equality we insert an orbit coordinate between the entries of a row and the adjoints of the entries of another row. For commuting functions this gives back the coordinate or zero, by unitarity. The point of the following result is that this one operation detects every strict inclusion.

\begin{introthm}
Let $G\subset U_N^+$ and $E\subset\mathbb C^N$. Then $B_E=A_E$ if and only if
\[
 \sum_a v_{ja}(u\eta)_i v_{la}^*\in B_E
 \quad\text{for }v=u,\bar u
\]
for all $i,j,l$ and all $\eta$ in a basis of $E$. Moreover for closed quantum subgroups $H,K\subset G$ restriction maps $Pol(G/H)$ onto $Pol(K/(K\cap H))$. In particular equality for $E$ passes from $G$ to every closed quantum subgroup of $G$.
\end{introthm}

For a coordinate frame the last assertion answers the restriction question of \cite{bss}. The same paper asks about the equations of the frame itself. In the permutation case, for instance, the universal magic isometry algebra maps onto the algebra generated by the first $r$ columns of the full quantum permutation group. The first case left open in \cite{bss} was $r=2$, $N=4$. We show that this map is an isomorphism in all sizes. We also obtain presentations for the free orthogonal, unitary, bistochastic and reflection groups.

We survey the theory developed in \cite{tas,liber,weig,affine,bgo,bss} and presented in \cite{ng}. Our starting point for the new results is to let the initial point vary. Even for a fixed group, the answer to the stabilizer question can then change from one point to the next. For the general theory of embeddable spaces we refer to Kasprzak and So{\l}tan \cite{ks}. For the relation with tensor categories see De Commer and Yamashita \cite{dy}, Neshveyev and Yamashita \cite{ny} and, in the easy case, Freslon, Taipe and Wang \cite{ftw}. We distinguish between prescribing equations by means of a tensor category and trying to make a category out of all the equations of a given space. The saturation question from \cite{affine} has a negative answer \cite{inner}, which we explain by a degree $3$ relation on the free sphere.

To solve the stabilizer problem we use the classification of uniform easy quantum groups \cite{finalpush,uniform}. These are the families given by colored partitions for which fixing the last basis vector reduces the dimension by one. The list includes both the classical and the free groups mentioned above, and many intermediate families of monomial type. For example, put
\[
 H_N^s=\mathbb Z_s^N\rtimes S_N,\qquad
 H_N^\infty=\mathbb T^N\rtimes S_N.
\]
We call a family with this classical version, $2\leq s\leq\infty$, a reflection family. Its entries are partial isometries, with range projections $p_{ij}=u_{ij}u_{ij}^*$. Group the coordinates of $\xi$ according to the values of $\xi_j^s$ at finite order, or $|\xi_j|$ at infinite order.

\begin{introthm}
For a nonclassical uniform easy reflection family, $N\geq2$ and $\|\xi\|=1$, the equality $B_\xi=A_\xi$ holds precisely when $\xi$ has full support and at least one of the following conditions holds.
\begin{enumerate}
\item All the coordinate classes are singletons.
\item All the projections $p_{ij}$ are central in $Pol(G_N)$.
\end{enumerate}
For $S_N^+$ with $N\geq4$ the answer is positive exactly for constant vectors, vectors with distinct entries and the pattern of $2$ equal pairs at $N=4$.
\end{introthm}

For the last pattern, the orbit of $(1,1,0,0)^t/\sqrt2$ can be described by 4 projections of sum 2. A linear change of coordinates gives a twisted sphere. The exceptional equality comes from the multiplicities for the restriction of $S_4^+$ to the dual of the infinite dihedral group.

We give the corresponding answers for lists of vectors, and for all the continuous series. Taken together these results decide the stabilizer problem for the defining representations of the uniform easy families. In each strict case the first missing invariant has degree $2$ or $3$, and we determine which degree occurs.

How can a single vector give a frame of length $2$? Write $\xi=a+ib$ with $a,b$ real. Acting by a real matrix we recover the images of both $a$ and $b$. For instance, for $\xi=(e_1+ie_2)/\sqrt2$ we recover the first $2$ columns. In general the answer depends on the complex number $q=\sum_i\xi_i^2$.

\begin{introthm}
Let $N\geq2$, $|q|\leq1$ and let $Q_q^+$ be the section of the free complex sphere defined by $\sum_i x_i^2=q$. It is the orbit under $O_N^+$ of any unit vector $\xi$ with $\sum_i\xi_i^2=q$. Its coordinates recover $2$ real columns for $|q|<1$ and one on the boundary. All these sections have the same alternating joint moments as the free complex sphere and the same projective algebra, generated by $x_ix_j^*$.
\end{introthm}

The classical projective images for different radii are disjoint. Thus passing to projective coordinates has quite different consequences in the 2 geometries. We also compute the stabilizers of the projective points, for which the center of the disk plays a special role.

Another source of examples is the action of 2 matrix groups on a rectangular matrix. Let $J$ have ones in the first $L$ diagonal positions and zeroes elsewhere. For independent group matrices $a,b$ of sizes $M,N$ the orbit coordinates, up to normalization, are the entries of
\[
 T=aJb^*,\qquad 1\leq L\leq\min(M,N).
\]
Classically we obtain all partial isometries of rank $L$ by taking the orthogonal or unitary groups. For their free versions a natural prescription \cite{liber} is to require $T,\bar T$ to be partial isometries and both $TT^*,T^*T$ to have trace $L$. We determine exactly when these equations give the orbit.

\begin{introthm}
On the universal algebra of these $M\times N$ matrices the product action $T\to aTb^*$ is ergodic in exactly the following cases.
\begin{enumerate}
\item For $O_M^+\times O_N^+$ with self-adjoint entries of $T$, we need $L=1$ or $L=\min(M,N)$.
\item For $U_M^+\times U_N^+$ we need $L=\min(M,N)$.
\end{enumerate}
In every other case there are at least $2$ distinct invariant tracial states.
\end{introthm}

We give analogous results for partial permutations and reflections. On the orbit the range and initial projections come from separate tensor factors. Their entries commute across the $2$ matrices, a property the rank equations alone need not enforce. We also answer the projective question of \cite{tas} for the half-liberated coordinate algebras.

In probability we take up a question from \cite{liber}. Sums of entries in distinct rows and columns lead to Gaussian, Poisson and compound Poisson limits and their free counterparts. What happens for arbitrary linear combinations? We allow overlapping sets, complex weights, different initial points and growing supports. For the orthogonal and unitary series the answer involves just the singular values of 2 numerical matrices.

\begin{introthm}
Let $a,b$ be the fundamental matrices of the same series $O,O^+,U,U^+$ in sizes $M,N\to\infty$, with product Haar state. For $M\times N$ matrices $A,B$ of Hilbert-Schmidt norm $1$, real in the orthogonal cases, put
\[
 Y=\sqrt{MN}\sum_{ijpq} A_{ij} B_{pq}\,a_{ip}\otimes b_{jq}^* .
\]
Then $Y$ converges in $*$-moments to a standard Gaussian, semicircular, complex Gaussian or circular variable, respectively, precisely when
\[
 Tr((AA^*)^2)Tr((BB^*)^2)\to 0.
\]
Equivalently it suffices that $h(YY^*YY^*)$ converge to $3$ in the first case and $2$ in the other cases.
\end{introthm}

For instance, take $B=J/\sqrt L$. At growing rank a single entry already gives the indicated limit after normalization. At fixed rank a sum over a growing matching still works, while the sum over a full rectangle fails, independently of its size.

We finish by twisting the commutation relations. Even when each joint moment changes at most by a sign, the stabilizer problem can have a different answer.

\begin{introthm}
For the sign twists $\bar O_N,\bar U_N$ of the classical orthogonal and unitary groups, take a real, respectively complex, unit vector $\xi$. Then $B_\xi=A_\xi$ exactly when the strictly positive moduli of its entries are pairwise distinct. For the action of $2$ such twisted groups of the same series on $J/\sqrt L$, equality holds precisely for $L=1$.
\end{introthm}

For instance, under $\bar O_2$ the orbit of $(1,0)$ is a twisted circle, and that of $(1,1)/\sqrt2$ consists of the vertices of a square. At any point strictly between them on the short arc we recover the whole quantum group.

\medskip

{\em Plan.} This is the first of 3 intended papers on affine homogeneous spaces. We study their algebraic geometry here, leaving differential geometry for the second paper and analytic aspects, in particular the associated von Neumann algebras, for the third.

\medskip

The paper is organized as follows. Sections 1-4 deal with orbits, stabilizers, equations and integration. Sections 5-8 apply the uniform classification to frames, spheres, permutations and reflections. Sections 9-10 treat rectangular matrices, Section 11 limit laws and Section 12 twisting.
\begin{center}
\begin{tikzpicture}[font=\small]
\draw[FirstInk!55,line width=1.1pt] (74:2.42) arc(74:-44:2.42);
\draw[SecondInk!55,line width=1.1pt] (-46:2.42) arc(-46:-164:2.42);
\draw[ThirdInk!55,line width=1.1pt] (194:2.42) arc(194:76:2.42);
\foreach \i/\col/\name/\where in {
1/FirstInk/Orbits/west,2/FirstInk/Stabilizers/west,3/FirstInk/Equations/west,4/FirstInk/Integration/west,
5/SecondInk/Uniform families/west,6/SecondInk/Frames/north,7/SecondInk/Quadratic sections/east,8/SecondInk/Monomial actions/east,
9/ThirdInk/Partial isometries/east,10/ThirdInk/Partial permutations/east,11/ThirdInk/Limit laws/east,12/ThirdInk/Twisting/south}{
 \pgfmathsetmacro{\ang}{90-30*\i}
 \node[fill=white,draw=\col,text=\col,thick,circle,minimum size=5.9mm,inner sep=0pt] (s\i) at (\ang:2.42) {\bfseries \i};
 \node[anchor=\where,inner sep=2pt] at (\ang:3.01) {\name};}
\node at (0,.39) {$G\subset U_N^+$};
\node at (0,-.02) {$\downarrow$};
\node at (0,-.49) {$B_\xi\subset A_\xi$};
\end{tikzpicture}
\end{center}

\medskip

{\em Acknowledgments.} We would like to thank Claude for a very useful referee report and for checking the computations in this paper, and for letting us use his trademark organizational~clock.

\section{Affine actions and orbits}

There are 2 elementary ways of studying a sphere. We can write its equation, and we can rotate a given point in all possible ways. The first description makes it easy to recognize a point. The second makes it easy to put a probability measure on the sphere. The agreement between the 2 descriptions is a theorem, even if the theorem in this particular case reduces to completing a unit vector to an orthonormal basis.

This observation was at the origin of the study of free spheres in \cite{bgo}. The method of taking rows of a matrix was developed in \cite{bss}, and the passage to matrices of arbitrary rank in \cite{liber}. We extend the definition in \cite{weig,affine} by allowing the initial point to be any unit vector. We will see why this small change is useful, even for an orthogonal group.

\smallskip
\noindent\textbf{Functions and points.}
We take a compact matrix quantum group $G\subset U_N^+$. In the conventions of Woronowicz \cite{wor,wor2} and Van Daele and Wang \cite{vdw}, the fundamental matrix $u=(u_{ij})$ and its entrywise conjugate $\bar u=(u_{ij}^*)$ are unitary. Its entries generate a unital $*$-algebra $Pol(G)$ with structure maps
\[
 \Delta(u_{ij})=\sum_a u_{ia}\otimes u_{aj},\qquad
 \varepsilon(u_{ij})=\delta_{ij},\qquad S(u_{ij})=u_{ji}^* .
\]
These formulas express multiplication, the identity and inversion. For instance, for ordinary matrices, evaluating the first formula at $(g,k)$ gives $(gk)_{ij}$. The antipode $S$ reverses the order of the factors. We use algebraic tensor products on polynomial algebras.

We write $h$ for Haar integration, characterized by $h(1)=1$ and
\[
 (h\otimes id)\Delta(f)=(id\otimes h)\Delta(f)=h(f)1.
\]
We will use the Peter-Weyl theorem throughout. In the present setting $S^2=id$, so $h$ is a trace. It is faithful on $Pol(G)$. In particular $h(f^*f)=0$ implies $f=0$ for a polynomial function. The analogous assertion for arbitrary continuous functions on a full quantum group would require more care.

The free complex sphere $S^{N-1}_{\mathbb C,+}$ is defined by the universal unital $C^*$-algebra on $N$ coordinates subject to
\[
 \sum_i x_i^*x_i=\sum_i x_ix_i^*=1.
\]
Existence follows from the bound $\|x_i\|\leq1$ in every representation and the existence of scalar solutions. The real version $S^{N-1}_{\mathbb R,+}$ is obtained by imposing $x_i=x_i^*$. Requiring all coordinates and their adjoints to commute gives the ordinary spheres. For a closed subspace $X$ of the free sphere we write $Pol(X)$ for the actual unital $*$-algebra generated by the images of the coordinates in $C(X)$. Thus positivity is part of our convention for equations. For instance $\sum a_i^*a_i=0$ gives all the equations $a_i=0$.

\begin{defn}
An affine homogeneous space for $(G,u,\xi)$, where $\xi\in\mathbb C^N$ is a unit vector, is a closed subspace $X\subset S^{N-1}_{\mathbb C,+}$ for which
\[
 \alpha(x_i)=\sum_j u_{ij}\xi_j,\qquad
 \Phi(x_i)=\sum_j u_{ij}\otimes x_j
\]
define unital $*$-homomorphisms into $C^u(G)$ and $C^u(G)\otimes C(X)$, respectively, satisfying
\[
 (h\otimes id)\Phi(f)=h(\alpha(f))1
\]
for every $f\in C(X)$. We write $\int_X f=h(\alpha(f))$ for the resulting integral.
\end{defn}

We use the universal function algebra $C^u(G)$ in this definition so that the counit can always be used. The tensor product of completed algebras here is spatial. Most of the time the displayed identities will only be needed for polynomials. Our convention is the left action of \cite{weig}. For comparison with the row convention of \cite{ng}, one must change both structural maps together. Simply transposing the matrix in a formula for $\alpha$ while retaining the same coaction need not work.

In the original definition \cite{weig,affine,ng} one takes a nonempty set $I\subset\{1,\ldots,N\}$ and
\[
 \xi_I=\frac{1}{\sqrt{|I|}}\sum_{j\in I}e_j,\qquad
 x_i\to\frac{1}{\sqrt{|I|}}\sum_{j\in I}u_{ij}.
\]
In particular one column and the sum of all the columns, suitably normalized, are the 2 extreme cases. A change of basis sending $e_1$ to $\xi$ reduces any vector to the first case if we change the matrix of the group as well. We usually want to keep the matrix, with its possible reality, sparsity or partition relations.

\begin{prop}
The maps in the definition satisfy
\[
 (id\otimes\Phi)\Phi=(\Delta\otimes id)\Phi,\qquad
 (id\otimes\alpha)\Phi=\Delta\alpha.
\]
The only fixed functions are the scalars. The point $\xi$ belongs to $X$, and $\int_X$ is the unique invariant state.
\end{prop}
\begin{proof}
Both identities follow by multiplying matrices, with the factors in their indicated order. The character $\varepsilon\alpha$ evaluates the coordinates at $\xi$. For a fixed function, averaging $\Phi(f)=1\otimes f$ gives $f=\int_X f$. The second identity gives invariance of $h\alpha$ by applying $id\otimes h$. Conversely, if $\varphi$ is invariant, applying $h\otimes\varphi$ to $\Phi(f)$ gives both $\varphi(f)$ and $\int_X f$.
\end{proof}

Coassociativity here comes with the usual density condition for an action. Indeed each monomial belongs to a finite column transforming by a unitary tensor power of $u$ and $\bar u$. Multiplication by its adjoint on the left expresses $1$ tensored with any entry of that column as a linear combination of the transformed entries with coefficients on the first leg. The same argument shows that scalar fixed points suffice for the averaging condition, once the 2 maps exist. The average is fixed by coassociativity, and its value is obtained by evaluating at $\xi$.

\smallskip
\noindent\textbf{The algebra of an orbit.}
We next explain why we can do most of our work inside the quantum group. For numerical $\xi$ put
\[
 z_i=(u\xi)_i,\qquad B_\xi=\mathbb C\langle z_i,z_i^*\mid 1\leq i\leq N\rangle
 \ \subset\ Pol(G).
\]
Here and below brackets inside an existing algebra denote the generated unital algebra. The 2 sphere relations for $z$ follow from $u^*u=1$ and $u^t\bar u=1$. The second relation matters for genuinely complex coordinates.

\begin{thm}\label{polorbit}
The closure of $B_\xi$ in $C^u(G)$ gives an affine homogeneous space. For any affine homogeneous space for the same data the map
\[
 Pol(X)\to B_\xi,\qquad x_i\to z_i
\]
is an isomorphism preserving the action, the distinguished point and the integral.
\end{thm}
\begin{proof}
We have $\Delta(z_i)=\sum_j u_{ij}\otimes z_j$. Thus the inclusion and the restriction of $\Delta$ give the required maps on the closure, and the averaging property follows from Haar invariance.

For the converse, the map is onto. Take $f\in Pol(X)$ such that $\alpha(f)=0$. Write $\Phi(f)=\sum_{a=1}^m c_a\otimes f_a$ with the $c_a$ linearly independent in $Pol(G)$. By Gram-Schmidt for $\langle f,g\rangle=h(g^*f)$, linear on the left, we may take the $c_a$ orthonormal. We obtain
\[
 \sum_a f_a^*f_a=(h\otimes id)\Phi(f^*f)=h(\alpha(f)^*\alpha(f))1=0.
\]
All the $f_a$ vanish. Applying $\varepsilon\otimes id$ gives $f=0$. The asserted compatibilities now follow from the formulas on generators.
\end{proof}

This argument is useful in practice. Suppose we guess equations, check that they hold on $u\xi$, and show that the formal action descends and averages every monomial to a scalar. We have then proved that our equations give exactly the orbit at the polynomial level. We have also proved uniqueness of the moments. In particular, for the minimal and maximal spaces of \cite{weig} the polynomial algebras always agree. A possible difference can only concern their norms. We return to the choice of norm in Section~\ref{equations}.

\smallskip
\noindent\textbf{Several points at once.}
Given vectors $\xi^1,\ldots,\xi^m$, write $E$ for their complex linear span. We consider all the columns $u\xi^a$ simultaneously, writing $B_E$ for the algebra they generate with their adjoints. This depends only on $E$. The joint law, of course, remembers the chosen vectors.

This construction is included in our definition. In fact, if at least one vector is nonzero, use the direct sum of $m$ copies of $u$ and the point
\[
 \frac{1}{c}(\xi^1,\ldots,\xi^m),\qquad
 c^2=\sum_a\|\xi^a\|^2 .
\]
In particular, choosing the first $r$ basis vectors gives a frame with $Nr$ entries divided by $\sqrt r$. We will usually remove the normalization when displaying such a matrix.

One can also take a representation $w$ of $G$ whose entries do not generate $Pol(G)$. The orbit still makes sense in $Pol(G)$, and can equally well be computed in the Hopf $*$-subalgebra generated by $w$. We call the corresponding quantum group the effective image. When we take a stabilizer we will specify the acting group. Passing from one group to another can change the algebra of invariant functions available for comparison with the orbit.

For example, consider the action of $G$ on an ordered basis. The orbit algebra is all of $Pol(G)$. If instead we retain only the sum of the basis vectors, the permutation group has a one-point orbit. The difference between keeping a list of columns and adding them will occur repeatedly below.

\section{The stabilizer problem}\label{stabsec}

What happens if, instead of asking for the equations of the orbit, we first find the subgroup fixing the point? For a classical group we would consider the fibers of the map $g\to g\xi$. In fact 2 matrices give the same answer precisely when they differ, on the right, by an element of this subgroup. To see the difficulty in the quantum case, it is useful to start with the definition of the functions constant along these fibers.

\begin{defn}
The pointwise stabilizer $H_E\subset G$ of a subspace $E\subset\mathbb C^N$ is given by the quotient map $\rho:Pol(G)\to Pol(H_E)$ imposing $u\eta=\eta$ for $\eta\in E$. We put
\[
 A_E=Pol(G/H_E)=
 \{f\in Pol(G)\mid (id\otimes\rho)\Delta(f)=f\otimes1\}.
\]
For a single vector $\xi$ we write $H_\xi,A_\xi$, using $E=\mathbb C\xi$.
\end{defn}

It suffices to impose the equations on a basis. In a unitary basis adapted to $E$ the matrix becomes $1_{\dim E}\oplus v$, by unitarity, so we are indeed imposing subgroup relations. We use the quotient of $C^u(G)$, as in \cite{bss}. For the equivalence of the closed subgroup definitions in the compact case see Daws, Kasprzak, Skalski and So{\l}tan \cite{dkss}.

For $z=u\eta$ and $\eta\in E$ we have
\[
 (id\otimes\rho)\Delta(z_i)=\sum_j u_{ij}\otimes(\rho(u)\eta)_j=z_i\otimes1.
\]
Thus $B_E\subset A_E$. We will refer to the question of equality as the stabilizer problem. All comparisons take place inside the same $Pol(G)$. Even an abstract isomorphism of the 2 algebras would not settle the question about this inclusion.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
\node[FirstInk] (g) at (0,1.3) {$G$};
\node (h) at (-2.4,0) {$G/H_\xi$};
\node[SecondInk] (x) at (2.4,0) {$X_{G,\xi}$};
\draw[->] (g)--node[above left] {\small quotient} (h);
\draw[->] (g)--node[above right] {\small orbit} (x);
\draw[->,thick] (h)--node[below] {\small comparison} (x);
\begin{scope}[xshift=8cm]
\node[FirstInk] (p) at (0,1.3) {$Pol(G)$};
\node (a) at (-2.1,0) {$A_\xi$};
\node[SecondInk] (b) at (2.1,0) {$B_\xi$};
\draw[->] (a)--(p);
\draw[->] (b)--(p);
\draw[->,thick] (b)--node[below] {\small inclusion} (a);
\end{scope}
\end{tikzpicture}
\end{center}

We start with a useful way of counting functions. For any irreducible unitary representation $v$ on a space $V$, write $C_v$ for the span of its coefficients. If $w$ is a tensor word in $u,\bar u$, we put numerical vectors in its slots, from $E$ for $u$ and from $\bar E$ for $\bar u$. Let $K_v(E)$ be the span in $V$ of
\[
 T(\eta_1\otimes\ldots\otimes\eta_k),\qquad T\in Hom_G(w,v),
\]
with these choices, allowing the empty word. The vectors in this span are fixed by $H_E$. We use $Fix_H(v)$ to denote the fixed space after restriction to $H$.

\begin{prop}\label{multiplicity}
For each irreducible $v$ of dimension $n$ we have
\[
 \dim(B_E\cap C_v)=n\dim K_v(E),\qquad
 \dim(A_E\cap C_v)=n\dim Fix_{H_E}(v).
\]
In particular $B_E=A_E$ precisely when $K_v(E)=Fix_{H_E}(v)$ for every $v$.
\end{prop}
\begin{proof}
Averaging on the right over $H_E$ sends $v$ to $vP$, where $P$ projects onto $Fix_{H_E}(v)$. This gives the second formula by independence of the $n^2$ coefficients. For the first, the monomials spanning $B_E$ are entries of $w\eta$, where $\eta$ is one of the indicated tensors. Decompose $w$ by orthogonal isometric inclusions of irreducibles. Applying the adjoint of each inclusion gives a column in the corresponding irreducible, with input vector the image of $\eta$ under that adjoint. Conversely all these columns are in $B_E$. The adjoints belonging to copies of $v$ span $Hom_G(w,v)$. Apply the same independence argument and the direct sum assertion of Peter-Weyl.
\end{proof}

This gives a dimension test, sometimes involving all the irreducibles. We would like another test, directly on generators. There is a simple operation which explains most of the strict inclusions occurring in this paper. Given $v=u$ or $\bar u$, put
\[
 \Theta_v(f)=v(f1_N)v^*,\qquad
 \Theta_v(f)_{jl}=\sum_a v_{ja} f v_{la}^* .
\]
This is a unital $*$-homomorphism into matrices. For commuting functions its value is always $f1_N$. For noncommuting functions it can produce new entries.

\begin{thm}\label{cubictest}
The stabilizer algebra $A_E$ is the smallest unital $*$-subalgebra of $Pol(G)$ containing $B_E$ and stable under taking the entries of $\Theta_u$ and $\Theta_{\bar u}$. In particular
\[
 B_E=A_E\quad\Longleftrightarrow\quad
 \sum_a v_{ja}(u\eta)_i v_{la}^*\in B_E
 \quad(v=u,\bar u)
\]
for all $i,j,l$ and all $\eta$ in a basis of $E$.
\end{thm}
\begin{proof}
Write $\delta=(id\otimes\rho)\Delta$. If $\delta(f)=f\otimes1$, then
\[
 \delta(\Theta_v(f)_{jl})
 =\sum_{abc}v_{jb}f v_{lc}^*\otimes\rho(v_{ba}v_{ca}^*)
 =\Theta_v(f)_{jl}\otimes1
\]
by unitarity. Thus $A_E$ is stable.

Conversely, let $D$ be a stable algebra as in the statement. For tensor words $w,w'$ consider numerical matrices $T$ for which all entries of
\[
 w'(T\otimes1)w^*
\]
belong to $D$. These spaces contain the intertwiners of $G$. They contain as maps from the empty word to $u$ all vectors in $E$. They are closed under adjoints and compositions, since $w^*w=1$ at any intermediate word.

Tensoring an allowed map on the right by an identity gives the same matrix tensored with an identity, by cancellation of the innermost unitary. Tensoring on the left by the identity of a letter $v$ replaces each entry $f$ by the entries of $\Theta_v(f)$. Both operations are therefore allowed. As $T\otimes R=(T\otimes1)(1\otimes R)$, we have a tensor category, with the duality maps already coming from $G$.

By the Tannaka-Krein theorem of Woronowicz \cite{wor2}, adjoining the maps from the empty word given by $E$ to the intertwiners of $G$ generates the intertwiners of $H_E$ on tensor words. Indeed the additional intertwining equations are exactly $u\eta=\eta$ for $\eta\in E$. Consequently $w\zeta$ has entries in $D$ for every $H_E$-fixed vector $\zeta$ in every word. These entries span $A_E$, by right averaging the coefficients of the words. Finally stability of $B_E$ is tested on its generators because the 2 matrix maps are $*$-homomorphisms.
\end{proof}

We can also recognize the operation used in this proof. Write $\Delta(a)=\sum a_{(1)}\otimes a_{(2)}$. The adjoint action is given by
\[
 a\triangleright f=\sum a_{(1)}fS(a_{(2)}),\qquad
 v_{jl}\triangleright f=\sum_b v_{jb}fS(v_{bl})=\Theta_v(f)_{jl}.
\]
At the level of reduced $C^*$-algebras, Neshveyev and Yamashita \cite{ny} characterize the algebras of homogeneous quotients by invariance under left translation and this adjoint action. For earlier results under additional hypotheses see Tomatsu \cite{tom} and Salmi \cite{salmi}. Here the columns identify the subgroup as $H_E$, and it suffices to test the adjoint action on the generators on both sides. The elements to be tested have degree at most $3$ in the group coordinates. Expressing them in the orbit coordinates can require higher degrees.

For instance if $G$ is classical the test is automatic, proving equality for polynomial functions, including for a list of points. At the level of compact spaces the continuous bijection $G/H_\xi\to G\xi$ is a homeomorphism. The use of polynomials in the theorem avoids having to deduce an algebraic equality from uniform density.

\smallskip
\noindent\textbf{A discrete example.}
Take a discrete group $\Gamma=\langle g_1,\ldots,g_N\rangle$ and let $G=\widehat\Gamma$ with $u=diag(g_1,\ldots,g_N)$. In the group algebra the coproduct takes $g$ to $g\otimes g$, and $h$ extracts the coefficient of the identity. Let $I$ be the union of the supports of the vectors of $E$.

\begin{prop}
For a diagonal group dual we have the following formulas of \cite{bss},
\[
 B_E=\mathbb C[\Lambda],\qquad
 A_E=\mathbb C[\langle\!\langle\Lambda\rangle\!\rangle],\qquad
 \Lambda=\langle g_i\mid i\in I\rangle ,
\]
where the double brackets denote the normal closure in $\Gamma$. Thus equality holds exactly when $\Lambda$ is normal.
\end{prop}
\begin{proof}
A nonzero numerical coefficient of $g_i$ recovers $g_i$ in the orbit. To fix the vectors we must set each of these $g_i$ equal to $1$, producing the group quotient by the normal closure. A group element is right invariant exactly when its image in this quotient is $1$. Linear independence finishes the calculation.
\end{proof}

For the free group on $a,b$ and the point $e_1$, the orbit sees a single Haar unitary $a$. The element $bab^{-1}$ is in the quotient and outside the orbit algebra. In fact the conjugates $b^mab^{-m}$, $m\in\mathbb Z$, freely generate the kernel of the map onto $\langle b\rangle$ killing $a$. To see generation, keep track of the running exponent of $b$ as one reads a word. Freeness follows by collecting neighboring powers at the same exponent and using reduced words.

The diagonal entries of $\Theta_u(f)$ in this example are exactly the conjugates $g_j f g_j^{-1}$. This explains the appearance of normal closure in \cite{bss} and also suggests a method for more general groups. Restrict a proposed cubic expression to a diagonal subgroup. If its image is outside the restricted orbit algebra, it was already missing upstairs. There is no need to identify the restriction of the entire quotient.

\smallskip
\noindent\textbf{Restriction to a subgroup.}
The last argument raises a natural question. If the stabilizer problem has a positive answer, must this persist on restricting the action to a subgroup? For coordinate frames this is the restriction problem of \cite{bss}. The answer is yes. In fact there is a useful surjectivity statement for arbitrary subgroups.

\begin{thm}\label{restriction}
Let $H,K\subset G\subset U_N^+$ be closed quantum subgroups. Restriction $\rho_K$ maps
\[
 Pol(G/H)\ \to\ Pol(K/(K\cap H))
\]
onto the whole algebra on the right, where the intersection is defined by imposing both sets of relations.
\end{thm}
\begin{proof}
The inclusion of the image is immediate. Write $D$ for that image and denote tensor words of $G$ by $w,w'$, with restrictions $w_K,w'_K$. As in Theorem~\ref{cubictest}, take the numerical matrices $T$ for which
\[
 w'_K(T\otimes1)w_K^*
\]
has entries in $D$. This is a tensor category because $Pol(G/H)$ is stable under both matrix operations, by the unitarity calculation there, and restriction intertwines them. The category contains the arrows of $K$. It also contains every arrow of $H$, since for such an arrow $w'(T\otimes1)w^*$ is right $H$-invariant, by the intertwining equation on the last leg of the coproduct. These 2 categories generate the arrows of $K\cap H$ by Woronowicz duality. Applying the assertion to arrows out of the empty word gives all the fixed columns for this intersection. They span the required quotient.
\end{proof}

There is another proof using the correspondence of Chirvasitu \cite{chir}. Put $B=Pol(G/H)$ and $D=\rho_K(B)$. Write $B^+=B\cap\ker\varepsilon$ and similarly for $D$. With our choice of sides the correspondence gives
\[
 B^+ Pol(G)=\ker\rho_H,\qquad
 D^+ Pol(K)=\rho_K(\ker\rho_H).
\]
Indeed the second identity follows from the first by restriction. The ideal on the right is the kernel of restriction from $K$ to $K\cap H$. Applying the correspondence in reverse gives the assertion.

For orbits the conclusion has a particularly simple form.

\begin{cor}\label{descend}
If the orbit of a list of vectors under $G$ generates the functions on its stabilizer quotient, so does the orbit of the same list under any closed quantum subgroup $K\subset G$.
\end{cor}
\begin{proof}
The stabilizer in $K$ is $K\cap H_E$, and the orbit generators restrict to the corresponding generators. Apply Theorem~\ref{restriction}. Alternatively each successful cubic test restricts to the same test for $K$.
\end{proof}

The assertion also holds in the closed algebras inside the full quantum groups. Right averaging has dense polynomial image in the fixed algebra and the image of a $C^*$-homomorphism is closed. For rows apply the antipode, which exchanges the 2 quotient conventions and takes $u_{ij}$ to $u_{ji}^*$. This gives the stated application to \cite{bss}.

\section{Equations and tensor categories}\label{equations}

We now turn the orbit construction around. Given a group and a point, which equations do we write down? The classical prescription is to evaluate all invariant polynomials at the point. In our setting we can do this before making any choice of generators for the invariant theory. This will give a large, usually redundant, list of equations. Its advantage is that it is always complete.

A word $e=(e_1,\ldots,e_k)$ has letters in $\{1,*\}$. With a multi-index $i=(i_1,\ldots,i_k)$ we write
\[
 (x^e)_i=x_{i_1}^{e_1}\ldots x_{i_k}^{e_k},\qquad
 (u^e)_{ij}=u_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}.
\]
Thus $x^e$ is a column and $u^e$ is the corresponding tensor representation. In this notation $u^{(*)}$ is $\bar u$. For the empty word both expressions are $1$. Write $P_e$ for the orthogonal projection onto $Fix(u^e)$. We have
\[
 P_e=(id\otimes h)u^e,\qquad P_e u^e=u^e P_e=P_e\otimes1.
\]
Indeed invariance gives the last identities and the average is the identity on the fixed vectors. It is an orthogonal projection since the average of a unitary is contractive.

For the point $\xi_I$ the equations with $P_e$ below are those of the maximal space of \cite{weig,affine}. For columns we use the scalar product $\langle a,b\rangle=b^*a$.

\begin{thm}\label{invariants}
The universal equations for the affine orbit at $\xi$ on the free complex sphere are
\[
 P_e x^e=P_e\xi^e
\]
for all words $e$. Equivalently, for every $\eta\in Fix(u^e)$ one imposes
\[
 \sum_i\bar\eta_i(x^e)_i=\sum_i\bar\eta_i(\xi^e)_i .
\]
These equations give $B_\xi$ on polynomial functions and its closure in $C^u(G)$ on continuous functions.
\end{thm}
\begin{proof}
They hold for $z=u\xi$ since $z^e=u^e\xi^e$. The formal action sends the column $x^e$ to $u^e(1\otimes x^e)$, with the entries of $u^e$ in the first leg. Therefore it preserves the equations. It also preserves the sphere relations by the 2 unitarities. Averaging this action gives $P_e x^e=P_e\xi^e$ and hence gives scalars on every monomial. The polynomial assertion now follows from Theorem~\ref{polorbit}.

For the last assertion we use the extension result of \cite{inner} for invariant polynomial subalgebras of compact quantum groups of Kac type. Every representation by bounded operators of such a subalgebra extends to its closure in $C^u(G)$. Apply this to the inverse of the polynomial isomorphism, representing the universal algebra faithfully. It gives the inverse on the closures.
\end{proof}

The same proof works with any finite list of vectors. For a choice of labels $a_1,\ldots,a_k$, the column on the left has entries $x_{i_1a_1}^{e_1}\ldots x_{i_ka_k}^{e_k}$, and on the right one uses $\xi^{a_1},\ldots,\xi^{a_k}$ in the same slots. We omit the common normalization on both sides. The equations for the 2 opposite-color pairs already give the requisite bounds. This version will be particularly useful for frames.

\smallskip
\noindent\textbf{A word on completions.}
The last step above can be understood by finite matrices. We include the argument to explain exactly which norm is involved. We follow the proof of \cite{inner}. For expectations onto invariant subalgebras see also Chirvasitu \cite{chir}.

Let $\mathcal B\subset Pol(G)$ satisfy $\Delta(\mathcal B)\subset Pol(G)\otimes\mathcal B$, with $\mathcal B$ a unital $*$-subalgebra. Project orthogonally onto $\mathcal B$ using $h$ on polynomials. This operation $E$ is algebraic. Indeed slicing the first leg of the coproduct by coefficient functionals shows that $\mathcal B$ is a sum of column spaces in the irreducible coefficient spaces. Schur orthogonality shows that $E$ acts by right multiplication by a numerical projection on each irreducible matrix. Hence
\[
 \Delta E=(id\otimes E)\Delta,\qquad
 E=(id\otimes\omega)\Delta,\qquad \omega=\varepsilon E .
\]
Also $E$ preserves $*$ since $h$ is tracial.

For a finite direct sum $v$ of unitary representations consider matrices with double indices
\[
 T_{(ij)(kl)}=E(v_{ij}^*v_{kl}),\qquad
 D_{(aj)(bl)}=\omega(v_{aj}^*v_{bl}),\qquad
 W_{(ij)(ab)}=v_{ia}^*\delta_{jb}.
\]
We have $T=WDW^*$ with $D$ numerical Hermitian and $W$ unitary, using the Kac assumption. Consequently each spectral projection $Q$ of $T$ is a polynomial in $T$, by interpolation on the spectrum of $D$. In particular its entries belong to $\mathcal B$. If $TQ=\lambda Q$ and $Q\ne0$, orthogonality of $E$ gives
\[
 \lambda(Tr\otimes h)(Q)
 =(Tr\otimes h)(QT)
 =(Tr\otimes h)\big(Q[v_{ij}^*v_{kl}]\big)\geq0 .
\]
The last step uses positivity of the Gram matrix and traciality. Thus $\lambda\geq0$ by faithfulness. Interpolating the square root now factors $T$ as a square over $\mathcal B$ itself.

Every polynomial is a linear combination of entries of a single direct sum $v$. It follows that $E(f^*f)$ is a sum of squares in $\mathcal B$. A vector state of a representation of $\mathcal B$ therefore extends by $E$ to a positive functional on $Pol(G)$. Its cyclic representation is bounded on the generators by unitarity, so it extends to $C^u(G)$. Taking vector states gives the desired norm bound.

In the terminology of \cite{weig,ng} the projection equations give the maximal space, the fixed-vector equations give the intermediate one and the embedded orbit gives the minimal one. The first 2 lists are row combinations of each other, with complex conjugation as displayed above in the column convention. With the full target they all give the same space \cite{inner}. Passing to the norm seen by the integral is another operation. Even for a group dual, the full and reduced group norms can differ. We will not need to compare them.

\smallskip
\noindent\textbf{Which tensors are intertwiners?}
Moving input legs to the output side by duality puts the invariant equations in a familiar matrix form. If $T\in Hom_G(u^f,u^e)$ then
\[
 \sum_{ij}\bar T_{ij}(x^e)_i(x^f)_j^*
 =\sum_{ij}\bar T_{ij}(\xi^e)_i(\xi^f)_j^* .
\]
In fact $u^e T(u^f)^*=T$ says exactly that the vector with entries $T_{ij}$ is fixed for the concatenation of $e$ with the reversed, color-switched word $f$, reversing the $j$ indices too. The displayed equation follows by taking the scalar product with that vector. The bar on $T$ disappears for real partition matrices. For general complex intertwiners one can equivalently use the conjugate category as the coefficient matrices of the equations.

Here is the positive part of the Tannakian prescription in \cite{affine}. Start with a concrete rigid tensor $*$-category on the colored powers of $\mathbb C^N$, with the ordinary dualities and with the usual completion under sums and subobjects. Use all its arrows in these equations. By Woronowicz duality the category comes from a compact matrix quantum group $G\subset U_N^+$. The equations with empty input already give its orbit, by Theorem~\ref{invariants}, and the other equations hold on it. Conversely every affine orbit is obtained in this fashion.

It is tempting to recover a category simply by taking all the matrices satisfying the displayed equations. For clarity write $F_{X,\xi}(f,e)$ for that linear space, whether or not its members come from a group. With $\xi=\xi_I$ this is the saturation question of \cite{affine}, up to our conjugation of coefficients. The following obstruction from \cite{inner} applies even without homogeneity.

\begin{thm}\label{collapse}
Suppose $N\geq2$ and $\xi\in X\subset S^{N-1}_{\mathbb C,+}$. If the spaces $F_{X,\xi}$ are closed under composition, then $x_i=\xi_i1$ for every $i$. Thus the only saturated space in this sense is the point.
\end{thm}
\begin{proof}
Let $R=\sum_i e_i\otimes e_i$ and put $r=R\otimes e_1-e_1\otimes R$. This is a nonzero vector, with $\|r\|^2=2(N-1)$. For the word $e=(1,*,1)$ its polynomial is
\[
 r^*x^e=\left(\sum_i x_ix_i^*\right)x_1-x_1\left(\sum_i x_i^*x_i\right)=0 .
\]
Thus $r$ is allowed from the empty word to $e$. For each $j$ the matrix $e_j r^*$ is allowed from $e$ to the one-letter word $(1)$, since its polynomial is $x_j(r^*x^e)^*=0$ and the same vanishing holds at $\xi$. Their composite is $\|r\|^2 e_j$. Its equation is precisely $x_j=\xi_j1$. At this point all matrices are allowed.
\end{proof}

In dimension $1$ the obstruction vanishes. For example, on an orbit $\xi\mathbb Z_s$ on the circle, a scalar arrow is unrestricted precisely when the signed lengths of the 2 words agree modulo $s$, and is zero otherwise. The category property holds in this case.

In this computation the tensor $r$ gives a relation because the 2 sphere equations give the same answer when multiplied by $x_1$ on the appropriate sides. The action must preserve the space of relations. It need not fix each tensor in this space individually. This observation leads to a useful replacement for saturation.

\begin{prop}\label{kerneltest}
For a finite list $D$ of words put $X_D=\bigoplus_{e\in D}x^e$ and $L_D=\{c\mid c^*X_D=0\}$. A compact matrix quantum group $K\subset U_N^+$ with fundamental matrix $v$ acts affinely on the polynomial orbit if and only if
\[
 \left(\bigoplus_{e\in D}v^e\right)P_{L_D}
 =P_{L_D}\left(\bigoplus_{e\in D}v^e\right)
\]
for every such list, where $P_{L_D}$ is the numerical orthogonal projection onto $L_D$.
\end{prop}
\begin{proof}
Put $V=\bigoplus v^e$. The coefficients of $X_D$ in a basis adapted to $L_D^\perp$ vanish on $L_D$ and are linearly independent on its complement. Preservation of the relations says precisely $P_{L_D}V(1-P_{L_D})=0$. The inverse corepresentation matrix has the same zero block by the antipode, and it equals $V^*$. This gives the other block. Conversely the commutations preserve every relation since an arbitrary polynomial uses only finitely many words. The resulting coaction extends to the universal presentation by its universal property.
\end{proof}

Keeping the empty word allows a constant term, and keeping different lengths together is essential. For example the sphere equation relates length $2$ to length $0$. The criterion determines the largest group acting on the geometry \cite{inner}. Identification of a particular group from its orbit is a different question. For $r<N$, the first $r$ columns of $SU_N$ and $U_N$ have the same joint law. A completion of the frame can be adjusted to determinant one by changing the last column, and the invariant probability on this transitive space is unique. The determinant itself separates the laws when all columns are retained.

\section{Integration and polynomial relations}\label{integrate}

In the preceding discussion we used the projection onto the fixed vectors to write down equations. We can use the very same matrix to integrate. This is quite convenient in examples. The coordinates live in an algebra in which we may have no efficient way of simplifying a word. The procedure for computing a moment only involves a matrix of numbers.

\begin{thm}\label{projectionlaw}
For an affine orbit at $\xi$ the full column of moments in the word $e$ is
\[
 \int_X x^e=P_e\xi^e .
\]
If $V$ is the numerical matrix with columns a spanning family $(\eta_a)$ of $Fix(u^e)$ and $W=(V^*V)^\dagger$, we have
\[
 \int_X(x^e)_i=\sum_{ab}(\eta_a)_i W_{ab}
                  \langle \xi^e,\eta_b\rangle ,
\]
where the scalar product is linear on the left and the dagger is the Moore-Penrose inverse.
\end{thm}
\begin{proof}
Integrate the entries of $u^e\xi^e$. The projection onto the range of $V$ is $V(V^*V)^\dagger V^*$, as one sees by choosing singular vector bases. A positive eigenvalue of the Gram matrix is inverted and a zero eigenvalue stays zero. Substitution proves the formula, also with an empty sum if there are no fixed vectors.
\end{proof}

This is the homogeneous space Weingarten formula of \cite{weig}, in a form which also works for redundant families. The underlying group calculation goes back to Weingarten \cite{wei}, Collins and \'Sniady \cite{csn} and the quantum group computations in \cite{bc}. For the special point $\xi_I$ the last factor becomes
\[
 \langle \xi_I^e,\eta_b\rangle
 =|I|^{-k/2}\sum_{j\in I^k}(\bar\eta_b)_j.
\]
Thus all the dependence on the chosen subset comes at the very end. For a list of input vectors and a word in their coordinates one puts the corresponding numerical tensor in place of $\xi^e$.

\smallskip
\noindent\textbf{A calculation in degree 4.}
Take for the moment the ordinary orthogonal group with $N\geq2$. The 3 fixed tensors in degree $4$ given by pairings have coefficients
\[
 d_1(i)=\delta_{i_1i_2}\delta_{i_3i_4},\quad
 d_2(i)=\delta_{i_1i_3}\delta_{i_2i_4},\quad
 d_3(i)=\delta_{i_1i_4}\delta_{i_2i_3}.
\]
To see that they span, the diagonal signs force every index to occur an even number of times. Permutations leave at most 4 coefficients, one for each of the 3 exact pair patterns and one for the constant pattern. Rotating $e_1$ to $(e_1+e_2)/\sqrt2$ gives the constant coefficient as the sum of the other 3. This proves the assertion. The Gram matrix and its inverse are
\[
 G=N\begin{pmatrix}N&1&1\\1&N&1\\1&1&N\end{pmatrix},\qquad
 W=\frac{1}{N(N-1)(N+2)}
 \begin{pmatrix}N+1&-1&-1\\-1&N+1&-1\\-1&-1&N+1\end{pmatrix}.
\]
For a real unit vector each of the 3 contractions is $1$. Thus
\[
 \int_X x_{i_1}x_{i_2}x_{i_3}x_{i_4}
 =\frac{d_1(i)+d_2(i)+d_3(i)}{N(N+2)}.
\]
We recover the ratio $3$ between the fourth moment of a coordinate and the mixed square moment of 2 different coordinates.

Here is how to read the calculation for the word $(1,1,*,*)$. Join the positions whose indices are equated. Each string contracts the corresponding entries of $\xi$ or $\bar\xi$. With $q=\sum_j\xi_j^2$, the $3$ contractions are
\begin{center}
\begin{tikzpicture}[x=8mm,y=8mm,thick]
\foreach \x/\lab/\fac in {0/1/{|q|^2},6/2/1,12/3/1}{
 \foreach \i/\e in {0/1,1/1,2/*,3/*}{
   \fill (\x+\i,0) circle (1.7pt);
   \node at (\x+\i,-.38) {$\e$};}
 \node at (\x+1.5,-1) {$d_{\lab}\ \to\ \fac$};}
\draw[FirstInk] (0,0) arc(180:0:.5);
\draw[SecondInk] (2,0) arc(180:0:.5);
\draw[FirstInk] (6,0) arc(180:0:1);
\draw[SecondInk,preaction={draw=white,line width=3pt}] (7,0) arc(180:0:1);
\draw[FirstInk] (12,0) arc(180:0:1.5);
\draw[SecondInk] (13,0) arc(180:0:.5);
\end{tikzpicture}
\end{center}
For example, the first pairing equates the first 2 indices and the last 2 indices. We get $q\bar q$. Each of the other pairings gives the square of $\sum_i|\xi_i|^2$, hence $1$. Thus, even with a real group, a complex initial point can change the integral. The change is particularly easy to see for a single coordinate.
\[
 \int_X x_1^2(x_1^*)^2=\frac{2+|q|^2}{N(N+2)}.
\]
Indeed all 3 output coefficients are $1$, and the row sums of $W$ are $1/(N(N+2))$. For the point $(e_1+ie_2)/\sqrt2$ we have $q=0$, so one of the contractions has disappeared. There is a second way of losing a contraction, by changing the group.

For $O_N^+$ only the first and last tensors survive, as we recall below. The inverse Gram matrix changes to
\[
 \frac1{N(N^2-1)}
 \begin{pmatrix}N&-1\\-1&N\end{pmatrix}.
\]
On a real orbit we find the value $2/(N(N+1))$ for $\int_X x_1^4$. But there is more information than this change of coefficient. In a word with indices $1,2,1,2$ both surviving coefficients vanish, whereas in the order $1,1,2,2$ one contributes. The integral is tracial and distinguishes these 2 orders.

\smallskip
\noindent\textbf{Recovering equations from integrals.}
Often the list of all invariant equations is much too large. For instance we might want to decide if there is any quadratic relation in addition to the sphere equations. We can determine every relation in a given finite space by a single positive matrix.

\begin{prop}\label{momenttest}
Let $f_1,\ldots,f_m$ be polynomials evaluated on the orbit, with the constant allowed. For the Gram matrix $D_{ij}=\langle f_j,f_i\rangle=\int_X f_i^* f_j$ we have
\[
 \ker D=\left\{c\in\mathbb C^m\ \middle|\ \sum_j c_j f_j=0\right\}.
\]
In particular its rank is the dimension of their span.
\end{prop}
\begin{proof}
The quadratic form of $D$ is the integral of $f^*f$ with $f=\sum c_j f_j$. The integral is faithful on polynomials by Theorem~\ref{polorbit} and faithfulness on $Pol(G)$.
\end{proof}

Here is an example in which we can do the whole calculation with the preceding moments of order $4$. Take a real unit vector and put $f_1=x_1x_2$, $f_2=x_2x_1$, with $N\geq2$. For the classical and free orthogonal groups we find respectively
\[
 D=\frac{1}{N(N+2)}
 \begin{pmatrix}1&1\\1&1\end{pmatrix},
 \qquad
 D^+=\frac{1}{N(N+1)}
 \begin{pmatrix}1&0\\0&1\end{pmatrix}.
\]
Indeed the diagonal entries use the index patterns $2112$ and $1221$. These correspond to the last pairing in our picture. The off-diagonal entries use $2121$ and $1212$, corresponding to the crossing. Thus we recover commutativity from the kernel of $D$, and linear independence from the kernel of $D^+$. In particular the calculation gives the exact size of the commutator in the free case.
\[
 \int_X (x_1x_2-x_2x_1)^*(x_1x_2-x_2x_1)=\frac{2}{N(N+1)}.
\]

For a complex example consider $z=\sum_i x_i^2$. We want to know whether $z$ is constant, without knowing its value in advance. With $f_1=1$, $f_2=z$, the determinant of our matrix is
\[
 \int_X z^*z-\left|\int_X z\right|^2.
\]
For an orthogonal matrix acting on a complex vector we get zero, since $z=\sum_i\xi_i^2$. For the first column of $U_N^+$ we get $1/N$. Indeed the first moment of $z$ vanishes by scalar rotations, and only the nested pairing is allowed for the colors $(*,*,1,1)$. Its Gram matrix is $(N^2)$, so that
\[
 \int_X (x_i^*)^2 x_j^2=\frac{\delta_{ij}}{N^2}.
\]
Summing over $i,j$ gives the assertion. The use of polynomials of different degrees, here $0$ and $2$, allows us to find an inhomogeneous equation.

Returning to the stabilizer problem, consider the question of expressing a particular entry of $\Theta_u(x_i)$ by orbit monomials of degree at most $d$. Include all such monomials in the list and adjoin the proposed entry as the last member, doing the integration in $G$. The answer is yes precisely when this last step leaves the rank unchanged. The method is a finite calculation for a proposed bound $d$. A rank increase alone gives no information about larger degrees.

We can also recover the distribution of a new linear coordinate without expanding the whole tensor in the standard basis. If $y=\sum_i\bar\zeta_i x_i$, then
\[
 \int_X y^{e_1}\ldots y^{e_k}=\langle P_e\xi^e,\zeta^e\rangle .
\]
This gives a symmetry between the point and the observable, up to complex conjugation. In particular with $\zeta=\xi$ the answer is the squared length of an orthogonal projection. It lies in $[0,1]$ for every word, including words which are not squares in the abstract algebra.

\smallskip
\noindent\textbf{Products.}
There is a useful version in which the initial point is a tensor. Take $d$ groups with matrices $u^{(a)}$ of sizes $N_a$. Use the tensor product representation on the product group, so that
\[
 w_{ij}=u^{(1)}_{i_1j_1}\otimes\ldots\otimes u^{(d)}_{i_dj_d}.
\]
A reordering of numerical tensor legs identifies the projection for a word of $w$ with the tensor product of the $d$ projections for the same word. This follows by integrating separately in the $d$ factors. The reordering only groups together the slots belonging to each factor. It never exchanges entries of a single quantum matrix.

For instance let $d=2$, and write an input vector as a matrix $D=(D_{ab})$ with $\sum|D_{ab}|^2=1$. At degree $2$ with opposite colors, assume both factors have only the usual fixed line, spanned by $\sum e_i\otimes e_i$. We get
\[
 h(z_{ij}z_{kl}^*)=\frac{\delta_{ik}\delta_{jl}}{N_1N_2}
 \sum_{ab}|D_{ab}|^2
 =\frac{\delta_{ik}\delta_{jl}}{N_1N_2}.
\]
Thus every input gives the same covariance. Higher moments can remember the singular values of $D$, as we will see in Section~\ref{sec:limits}.

There is also a simple general rule for the diagonal tensor point
\[
 \xi=\frac1{\sqrt L}\sum_{r=1}^L e_r\otimes\ldots\otimes e_r,
 \qquad L\leq\min_a N_a.
\]
Suppose the fixed vectors used in each factor require equality of the indices along blocks of a partition $\pi_a$ of the positions, with no inequality between blocks. The contraction against $\xi^e$ then gives
\[
 L^{|\pi_1\vee\ldots\vee\pi_d|-k/2}.
\]
Indeed the summation indices $r_1,\ldots,r_k$ must satisfy all the equalities at once. They are free on the blocks of the equivalence relation generated by them, denoted by the join. Here $|\pi|$ denotes the number of blocks. This is the product rule of \cite{weig}. We next describe the groups for which such tensors suffice, and the additional condition which permits us to vary the number of columns.

\section{Uniform easy quantum groups}\label{easyfamilies}

If we know the stabilizer of the first basis vector, we can try to compute the stabilizer of the first $2$ basis vectors, and so on. With $O_N$ we simply decrease $N$ by one at each step. For a family of quantum groups, what is the condition for the same procedure to work?

There is a particularly good answer for the easy quantum groups of \cite{bs} and of Tarrago and Weber \cite{twq}. We recall the dictionary, using one row of points, as in \cite{easycat}. The points come with colors $e=(e_1,\ldots,e_k)$ in $\{1,*\}$, indicating the use of $u$ or $\bar u$. For a partition $\pi$ of these points put
\[
 \delta_\pi(i)={\bf 1}_{\pi\leq\ker i},\qquad
 \xi_\pi=\sum_{i_1\ldots i_k}\delta_\pi(i)
                  e_{i_1}\otimes\ldots\otimes e_{i_k}.
\]
Here the vectors on the right are the standard basis vectors. We require equal indices along each block, with different blocks allowed to have equal indices too. Thus there is one free summation per block. For instance the following $3$ pictures have the same colors.
\begin{center}
\begin{tikzpicture}[x=8mm,y=6.5mm,line width=.9pt]
\foreach \x in {0,6,12}{
 \foreach \i/\e in {0/1,1/1,2/*,3/*}{
 \node at (\x+\i,-.44) {$\e$};}}
\draw[FirstInk] (0,0) arc(180:0:1);
\draw[SecondInk] (1,0) arc(180:0:1);
\draw[FirstInk] (6,0) arc(180:0:1.5);
\draw[SecondInk] (7,0) arc(180:0:.5);
\draw[FirstInk] (12,0)--(12,.85)--(15,.85)--(15,0)
 (13,0)--(13,.85) (14,0)--(14,.85);
\foreach \i in {0,2,6,9,12,13,14,15} \fill[FirstInk] (\i,0) circle(2pt);
\foreach \i in {1,3,7,8} \fill[SecondInk] (\i,0) circle(2pt);
\node at (1.5,-1.16) {$(i,j,i,j)$};
\node at (7.5,-1.16) {$(i,j,j,i)$};
\node at (13.5,-1.16) {$(i,i,i,i)$};
\end{tikzpicture}
\end{center}
In the first picture the strings cross without joining. In the last picture all $4$ points belong to one block. The ink distinguishes the blocks, and the symbols below the points give the colors.

\begin{defn}
A family $S_N\subset G_N\subset U_N^+$ is easy if we have
\[
 Fix(u^e)=span\{\xi_\pi\mid\pi\in D(e)\}
\]
for a single category of colored partitions $D$, in all dimensions $N$. It is uniform if
\[
 G_{N+1}\cap U_N^+=G_N
\]
for every $N\geq 1$, using the embedding which fixes the last coordinate.
\end{defn}

The permutation case starts with the magic matrices of Wang \cite{wang}. A matrix is magic when its entries are projections and each row and column sums to $1$. Projections summing to $1$ are mutually orthogonal, as we see by multiplying on both sides by one of them and using positivity.

 A category contains the opposite-color pairs and allows juxtaposition, rotation, reflection with change of colors, and capping 2 neighboring points of opposite colors. In a cap we identify the indices and sum over their common value. This joins the 2 blocks if they were different, and a closed component contributes a factor $N$. To pass to a picture with upper points we move points around an end, changing their colors. These operations implement the tensor category operations.

By Tannaka duality, we can define the family by requiring the vectors of a generating list of partitions to be fixed. In coordinates these equations are
\[
 \sum_j\delta_\pi(j)u_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}
   =\delta_\pi(i)1 .
\]
For a singleton we get $\sum_j u_{ij}=1$. For a pair of colors $1,*$ we get $\sum_j u_{ij}u_{lj}^*=\delta_{il}1$. A pair of colors $1,1$ gives $uu^t=1$, hence reality, since $u^t=u^*$.

For integration, the inner product of 2 partition vectors counts the assignments constant on both partitions. The projection formula therefore uses the Gram matrix
\[
 Gr_N(\pi,\sigma)=N^{|\pi\vee\sigma|},
\]
where the join is in the lattice of all partitions, even for noncrossing diagrams. For the $3$ pictures above, taken together, this is
\[
 \begin{pmatrix}N^2&N&N\\N&N^2&N\\N&N&N\end{pmatrix}.
\]
In sufficiently large dimension we have independence. Indeed for $N\geq k$ every equality pattern $\ker i$ occurs. Evaluating all partition vectors on these patterns gives the incidence matrix of refinement, triangular with diagonal one. Thus we can recognize the category by testing the fixed vector equations in large dimensions.

\medskip
\noindent\textbf{Removing blocks.}
The following criterion goes back to \cite{bss}, where uniformity was called multiplicativity. See also \cite{liber,uniform} and, for block stability in the noncrossing case, Freslon and Skalski \cite{fsk}.

\begin{prop}\label{blockdeletion}
An easy family is uniform precisely when erasing any whole block of any partition in $D$ gives a partition in $D$. For a generating list it suffices to check all restrictions of its members to subsets of their blocks.
\end{prop}
\begin{proof}
Substitute $diag(u,1)$ for the fundamental matrix of size $N+1$. At an output $N+1$ the input must be $N+1$, and at an old output the input must be old. If a block meets both parts, the equation is $0=0$. Otherwise we obtain the equation of the partition on the old blocks. Every restriction occurs, since we can use $N+1$ on all the discarded blocks. The full partition occurs too.

Thus closure under restrictions gives precisely $G_N$, even when we start with the generating list. Conversely, under uniformity each restricted vector is fixed in every dimension. Independence in large dimension puts the restriction in the category. Finally we can erase the unwanted blocks one at a time.
\end{proof}

For example, the half-commutation $xyz=zyx$ on entries of an orthogonal matrix corresponds to $abcabc$, with letters naming the blocks. Erasing $c$ leaves $abab$, which gives the flip on moving $2$ legs upstairs. In matrix terms, on fixing a coordinate we can set $y=1$. We obtain $O_N$ from $O_{N+1}^*$, so half-liberation is lost in one step.

For a uniform family, conjugation by permutation matrices and iteration give
\[
 Stab_{G_N}(e_1,\ldots,e_r)=G_{N-r},\qquad 1\leq r<N .
\]
This determines the subgroup for the ordered frame. The question of generating the whole quotient by the first $r$ columns still remains.

\medskip
\noindent\textbf{The list.}
Write $B_N,C_N$ for the stabilizers of the all-ones vector in $O_N,U_N$, and $B_N^+,C_N^+$ for their free counterparts. For the monomial groups we use
\[
 H_N^s=\mathbb Z_s^N\rtimes S_N,\qquad
 H_N^1=S_N,\quad H_N^2=H_N,\quad H_N^\infty=K_N,
\]
with $\mathbb Z_\infty=\mathbb T$ in the matrix group formula. The charge of a block counts its points of color $1$ minus those of color $*$. A block is balanced when its charge vanishes. We call a category free if it has no crossings.

Here is the part of the classification of \cite{uniform} we shall use. We give the classical version, obtained by imposing commutativity, and the free possibilities over it. In the first $5$ lines these are all the possibilities, including the classical ones. The last column specifies the blocks allowed in a noncrossing partition.
\begin{center}
\begin{tabular}{|l|l|l|}
\hline
\textcolor{FirstInk}{Classical}&\textcolor{FirstInk}{Free}&\textcolor{FirstInk}{Block condition}\\\hline
$O_N$ & $O_N^+$ & Pairs\\\hline
$U_N$ & $U_N^+$ & Opposite-color pairs\\\hline
$B_N$ & $B_N^+$ & Singletons and pairs\\\hline
$C_N$ & $C_N^+$ & Singletons and opposite-color pairs\\\hline
$S_N$ & $S_N^+$ & Arbitrary blocks\\\hline
$H_N^s$ \ $(2\leq s<\infty)$ & $H_N^{s+}$ & Charge divisible by $s$\\\hline
$K_N$ & $K_N^+$ & Balanced blocks\\\hline
$K_N$ & $K_N^{++}$ & Even blocks with alternating colors\\\hline
\end{tabular}
\end{center}
For the classical column we allow crossings and use balance for $K_N$. The free reflection groups $H_N^{s+}$, including the version $K_N^+$ with arbitrary phases and normal entries, were introduced in \cite{freeb}. The list concerns families, with classical versions distinguished for $N\geq 3$. Coincidences in small dimensions are allowed.

Let us explain the division in the table. If there are only singletons and pairs, deletion isolates each kind of block. From these blocks we get all the corresponding noncrossing diagrams by inserting interval blocks. If a crossing occurs, we can isolate the crossing of $2$ pairs. In the complex case we can cyclically rotate their colors to $1,1,*,*$, and obtain the flip. In the real case the colors are immaterial. This accounts for the first $4$ lines.

A block with at least $3$ legs has a quite different effect. Isolate it and keep $2$ consecutive legs downstairs, moving the others upstairs. The resulting map $T$ takes $e_i^{\otimes m}$ to $e_i\otimes e_i$, where $m\geq 1$, and kills nonconstant basis tensors. Thus $TT^*$ is the diagonal projection on $2$ legs. Rotating back gives a $4$-block with colors $1,*,1,*$ or $1,1,*,*$ up to cyclic order. Moving one leg upstairs now gives, on constant outputs,
\[
 xx^*x=x\qquad\text{or}\qquad x^2x^*=x
\]
for each entry $x$. In the second case put $p=xx^*,q=x^*x$. We have $qp=pq=q$, hence $q=pqp\leq p^2\leq p$. Both $p$ and $q$ sum to one along each row, so $p=q=p^2$. Thus all entries are partial isometries, normal as soon as one isolated block has equal consecutive colors in its cyclic order.

The classical matrices are now monomial, and each individual block of charge $m$ requires $z^m=1$ of each phase. Conversely these equations suffice, by multiplying over the blocks. The charges generate $s\mathbb Z$, with $s=\infty$ for the zero subgroup. For finite $s$ we can obtain a row of charge $s$ by juxtaposition and reflection with color change. Capping neighboring opposite colors leaves $s$ positive legs, necessarily in one block by divisibility. At $s=1$ we get the singleton, allowing removal of individual legs. This gives reality from the large block and projections from the row sums, hence a magic matrix. Any crossing then gives the flip. This accounts for the permutation line.

At $2\leq s<\infty$ we have normality, by reality at $2$ and the positive block otherwise. Inside $U_N^+$ the presentations of the last $3$ free groups are therefore particularly simple.
\[
 \begin{array}{cl}
 H_N^{s+} & x\text{ a normal partial isometry},\quad x^s=xx^*,\\
 K_N^+ & x\text{ a normal partial isometry},\\
 K_N^{++} & x\text{ a partial isometry}.
 \end{array}
\]
Here $x$ runs through all the entries. Indeed their range projections and their initial projections separately form magic matrices, by the unitarity equations. In the normal case multiplying the positive block equation $\sum_j u_{ij}^s=1$ by a row support isolates the prescribed power. Conversely each allowed block gives a fixed vector. In one column a change of output index makes the product zero by orthogonality, using alternation in the last case. On constant outputs the product is a support projection, and these sum to one. Inserting interval blocks gives the stated noncrossing rules.

\medskip
\noindent\textbf{Between the endpoints.}
The remaining families occur in the intervals
\[
 H_N^s\subset G_N\subset H_N^{s+}\quad(2\leq s<\infty),\qquad
 K_N\subset G_N\subset K_N^{++}.
\]
These intervals can contain many uniform families. For the orthogonal classification see Weber \cite{web} and Raum and Weber \cite{rw}. For reflection groups see \cite{full,bv}. We recall how the parameters of \cite{finalpush,uniform} enter the geometry. Put
\[
 p_{ij}=u_{ij}u_{ij}^*,\qquad q_{ij}=u_{ij}^*u_{ij},\qquad
 v_i=\sum_j u_{ij}.
\]
Orthogonality along rows shows that each $v_i$ is unitary and $u_{ij}=p_{ij}v_i=v_iq_{ij}$. Thus the orbit of the flat unit vector has coordinates $v_i/\sqrt N$, whereas an individual column sees the supports as well.

Use a countable alphabet, assign a row $i_a$ to each letter $a$, and write $v_g$ for a word evaluated at $a\to v_{i_a}$. The classification records the words $g$ passing each of the following tests in every dimension, with arbitrary assignments and columns.
\[
 \begin{array}{cl}
 M & v_g=1,\\
 H_a & [p_{i_a j},v_g]=0,\\
 E_{ab} & [p_{i_a j},v_g p_{i_b l}v_g^*]=0 .
 \end{array}
\]
These $3$ sets of relations present the family inside the appropriate upper endpoint. In particular we need to know which translates of the supports commute, besides knowing the relations on the orbit of the flat vector. For the admissible triples and their parametrization by paths see \cite{uniform}. In the general classification of \cite{finalpush} the corresponding condition of uniformity amounts to stability under erasing any letter, except a marked letter $a$ or $b$ in the last $2$ tests.

For instance, with central supports we can take for $M$ any normal subgroup of the free product of countably many cyclic groups of order $s$, contained in its commutator subgroup and stable under relabeling and deletion. At infinity use infinite cyclic groups. The other $2$ tests then hold for every word. At the opposite extreme, starting from $H_N^{s+}$ we can impose
\[
 [p_{ij},Vp_{kl}V^*]=0,\qquad
 V=v_{i_1}^{m_1}\ldots v_{i_t}^{m_t}.
\]
Here the allowed words of nonzero residues are closed under deletion, reversal with negation and addition of neighbors, dropping zero sums. The empty set imposes nothing, while the set consisting of the empty word makes the $p_{ij}$ commute with each other. At prime order these 2 constructions exhaust the list \cite{uniform}. At composite order there are intermediate possibilities too.

For nonnormal entries the parameter is a set of sign strings of length at least $2$, closed under reversal with change of signs and taking subsequences of length at least $2$. Given such a string, write $X$ using distinct letters with the indicated signs. Require the partition $XX^*XX^*$, with $X^*$ the reversed string of letters with opposite signs. The same letter names the same block in all $4$ copies. Thus deletion of a block erases the corresponding sign. For example $X=a^{-1}b$ gives commutation within $p$, and $X=ab^{-1}$ gives commutation within $q$.

\medskip
\noindent\textbf{A diagonal test.}
We extract a consequence useful for the stabilizer problem. Set the off-diagonal coordinates equal to zero and write $g_1,\ldots,g_N$ for the surviving diagonal entries, generating a discrete group $\Gamma_N$. The relations on this group are particularly transparent. Read a partition from left to right with one letter per block, using the inverse for a star. Every such word must read one, for all assignments of letters to the generators. This follows at once by substitution in the fixed vector equations.

Consider a cyclic gap between successive visits to a block $a$. For any other block $b$ count its charge strictly inside this gap. These integers control the following alternative.

\begin{lem}\label{gapinteger}
Consider a uniform easy family with classical version $H_N^s$, $2\leq s\leq\infty$. If the range projections are not central as a family, there is an integer $d\geq 2$, dividing $s$ at finite order, such that every individual gap charge is divisible by $d$. In the nonnormal case all these charges vanish as integers.
\end{lem}
\begin{proof}
We recall the gap calculation behind \cite{uniform}. Erase all blocks except $a,b$ and assign them rows $i,k$. In the fixed vector equation move every row unitary to the right of all supports. Each support is now conjugated by the preceding product of unitaries. The result has the form
\[
 \left(\sum_{jl}R_{1\,d_1}\ldots R_{m\,d_m}\right)V=1,
 \qquad d_t=\begin{cases}j&\text{at }a,\\l&\text{at }b,\end{cases}
\]
where $V$ is unitary and each $(R_{td})_d$ is a partition of unity by projections. Unitarity of the sum forces repeated visits to have identical projections, and crossing blocks to have commuting projections.

To see this, apply the adjoint of the sum to a vector, visiting the positions in order. At a first visit split the vector by the projections, remembering the index. This preserves the sum of squared norms. At a revisit apply the projection with the remembered index. At a last visit sum out that index, preserving the sum of squared norms by orthogonality. Since there is no loss overall, every revisit must fix its input. Start the cyclic reading at any occurrence of $a$. At the next $a$, summing over the other index gives $Q_jP_j=P_j$ for the new and old projections. Summing the inequalities $P_j\leq Q_j$ gives equality. If $b$ opened in between and remains open, keeping its index instead gives $P_jR_lP_j=R_lP_j$, hence commutation.

In the nonnormal case all blocks alternate by the large block calculation. A nonzero charge of $b$ in a gap at $a$ would be $\pm 1$. Assign the same row $i$ to both letters. Write a positive entry as $p_{ij}v_i$ and a negative one as $v_i^*p_{ij}$. Between the support at the first $a$ and that at the next $a$, the endpoint unitaries cancel in the exponent count, since the signs are opposite. Agreement at the 2 visits gives $[p_{ij},v_i^{\pm 1}]=0$. This forces normality throughout, a contradiction.

For normal entries a gap charge $m$ gives $[p_{ij},v_k^m]=0$, since $v_i$ commutes with its own supports. Take the greatest common divisor of all the gap charges, adjoining $s$ at finite order. If it is zero take $d=2$. If it is at least $2$ take it for $d$. If it is one, all row unitaries commute with all supports, using $v_k^s=1$ at finite order. Some gap charge is nonzero modulo $s$ (nonzero at infinity), so there is a crossing, the contributing block having total charge zero modulo $s$. The crossing calculation now gives commutation of all supports. Hence every support is central.
\end{proof}

We can now detect classicality by looking at just $2$ diagonal coordinates. The permutation case $s=1$ has to be left out, since even $S_N^+$ has trivial diagonal group.

\begin{thm}\label{diagonaltest}
For a uniform easy family with classical version $H_N^s$, $2\leq s\leq\infty$, either the whole family is classical, or
\[
 g_i g_j\ne g_j g_i\quad\text{in }\Gamma_N
\]
for all $N\geq 2$ and all $i\ne j$.
\end{thm}
\begin{proof}
For noncentral supports take $d$ from Lemma~\ref{gapinteger}. The diagonal group maps onto the free product of $N$ copies of $\mathbb Z_d$, with the indicated generators. Indeed every defining word cancels there. Split it at the occurrences of its first letter. In each intervening gap every letter has total charge zero modulo $d$. The same is true of the suffix by subtraction from the total charges. The internal gaps in these shorter words still have the required property. Induction on the length cancels each piece, leaving only the first letter with total exponent zero modulo $d$. Distinct generators of the free product do not commute.

For central supports the row sums satisfy the diagonal relations. Indeed, on outputs constant on blocks, moving the unitaries to the right now leaves ordinary commuting row projections on the left. Their sum over one column per block is one. If $g_1,g_2$ commute in $\Gamma_2$, their images under every assignment to $2$ row sums commute in every dimension. Thus all $u_{ij}=p_{ij}v_i$ commute. Conversely any given pair of distinct diagonal generators maps to the $2$ generators of $\Gamma_2$ by setting all others equal to one, by uniformity. This proves the assertion.
\end{proof}

\section{Frames and their quotients}\label{frames}

Let $E_r=span(e_1,\ldots,e_r)$ and let $Y=(u_{ia})_{a\leq r}$ be the first $r$ columns. In a uniform family the stabilizer is $G_{N-r}$. There are now 3 algebras one might want to compute. In the order in which the functions map, they are
\[
 \text{universal frame algebra}\ \to\
 C^*(u_{ia}\mid a\leq r)\ \subset\
 C(G_N/G_{N-r}).
\]
Here the middle algebra is taken in $C^u(G_N)$, and the last algebra denotes the right fixed points there. The first map asks if some proposed equations suffice. The second asks if the coordinates generate all invariants. These are the 2 row problems of \cite{bss}. Skalski \cite{sklect} revisits $O_N^+,S_N^+$, including the agreement of the reduced universal and row algebras. For columns defined by partitions and the problem of recovering the group see Jung and Weber \cite{jw}.

\smallskip
\noindent\textbf{The second map.}
We start with this one, since it is independent of the choice of a presentation. Write $B_r,A_r$ for the corresponding polynomial algebras $B_{E_r},A_{E_r}$. For $r=0,N$ we have equality, with the scalars and the whole group algebra respectively.

\begin{thm}\label{frametest}
For a uniform easy family and $1\leq r<N$ the answer to the stabilizer problem is given by the following table.
\begin{center}
\begin{tabular}{|l|l|}
\hline
\textcolor{FirstInk}{Family}&\textcolor{FirstInk}{When $B_r=A_r$}\\\hline
Classical & Always\\\hline
$O_N^+,U_N^+$ & Never\\\hline
$B_N^+,C_N^+$ & $r=N-1$\\\hline
$S_N^+$ & $N\leq3$ or $r=N-1$\\\hline
Nonclassical uniform reflection families, $s\geq2$ & Never\\\hline
\end{tabular}
\end{center}
The last line includes $s=\infty$ and all intermediate families in the reflection intervals of Section~\ref{easyfamilies}.
\end{thm}
\begin{proof}
The classical case follows from Theorem~\ref{cubictest}. For the orthogonal and unitary free groups, put the matrix equal to $diag(g_1,\ldots,g_N)$ with free involutions or free unitaries, respectively. For the last line use the diagonal group of Theorem~\ref{diagonaltest}. In each case distinct generators do not commute, and deletion of any one generator, sending it to the identity, gives an endomorphism. Indeed the remaining generators satisfy the relations of the smaller diagonal group by relabeling, and we can insert the identity by uniformity.

For $i\leq r<j$ form
\[
 F_{ji}=\sum_a u_{ja}u_{ii}u_{ja}^* .
\]
This belongs to $A_r$ by Theorem~\ref{cubictest}. Its diagonal image is $g_jg_i g_j^{-1}$. If this belonged to the subgroup generated by $g_1,\ldots,g_r$, deleting $g_j$ would leave it unchanged and would also give $g_i$. This contradicts noncommutation. Linear independence in the group algebra proves strictness.

For $B_N^+,C_N^+$ split off the constant unit vector. The remaining matrix is exactly $O_{N-1}^+$ or $U_{N-1}^+$, in a real orthonormal basis of the complement. The projections of $e_1,\ldots,e_r$ on that complement are independent, since no nonzero linear combination is constant before projecting. By a real change of basis and invertible linear combinations, these give the first $r$ columns of the smaller matrix. Thus only the full frame of size $N-1$ gives equality.

It remains to consider $S_N^+$. For $N\leq3$ it is classical, and the missing last column when $r=N-1$ is recovered by the row sums. Otherwise choose $j,k>r$ distinct, and $i\leq r$. Choose a fourth index $l$, with no condition on its membership in the frame. Put in the matrix 2 magic blocks
\[
 \begin{pmatrix}p&1-p\\1-p&p\end{pmatrix}_{il},\qquad
 \begin{pmatrix}q&1-q\\1-q&q\end{pmatrix}_{jk},
 \qquad p=\frac{1+g}{2},\quad q=\frac{1+t}{2},
\]
and the identity elsewhere. Here $g,t$ are the generators of $\mathbb Z_2*\mathbb Z_2$. The frame sees only $p$. But applying the $j$-th diagonal entry of $\Theta_u$ to $2u_{ii}-1$ gives in this model
\[
 qgq+(1-q)g(1-q)=\frac{g+tgt}{2},
\]
outside the span of $1,g$. This proves the last required strictness.
\end{proof}

The real free cases for $N\geq4$ and $N-r\geq2$ are the strict inclusions of \cite{bss}. The classification input is particularly useful in the last line of the table. The relations of individual intermediate quantum groups can be quite complicated, even with the diagonal group prescribed. The same polynomial witnesses work throughout the list.

The polynomial comparison gives the same answer for the displayed inclusion of closed algebras. Right averaging over the subgroup sends the dense algebra of polynomials onto $A_r$ and is continuous. Conversely if a polynomial in $A_r$ is a norm limit of elements of $B_r$, it is also a limit in the Haar scalar product. Orthogonal projection onto the finitely many irreducible coefficient spaces it uses preserves $B_r$, by the proof of Proposition~\ref{multiplicity}. The projected subspace is finite dimensional and closed, giving membership in $B_r$.

\begin{prop}\label{framedegree}
In all strict cases of Theorem~\ref{frametest} the first missing degree, in the entries of $u$ and their adjoints, is $3$. In the free orthogonal, free unitary and nonclassical reflection cases, the $r(N-r)$ polynomials $F_{ji}$ above are linearly independent modulo $B_r$.
\end{prop}
\begin{proof}
Right averaging computes all invariants of degree at most $2$. For the orthogonal, unitary and reflection cases one can first bound their space using the ordinary subgroup on the complement. Independent signs or phases show there is no fixed vector on the complement. A fixed tensor of degree $2$ there is a multiple of the diagonal sum, with opposite colors required if the phases have order greater than $2$. Indeed the phases force equal indices and permutations make the coefficients equal. For the corresponding contraction we have, for example,
\[
 \sum_{a>r}u_{ia}u_{ja}^*=\delta_{ij}-\sum_{a\leq r}u_{ia}u_{ja}^* .
\]
The other order uses $\bar u$, and at order $2$ the entries are self-adjoint. For permutations there is also the fixed sum, recovered by subtracting the first $r$ entries from the row sum. The second tensors are spanned by the diagonal sum and the tensor square of this fixed sum. The bistochastic cases reduce by the previous basis change. This proves the lower bound.

For independence, different $i$ are separated by the ordinary diagonal group. For the same $i$, deleting one of 2 different conjugating generators distinguishes the conjugates by noncommutation. Thus the group elements are distinct and outside the subgroup for the frame. The preceding proof supplies a cubic witness also for permutations and, after linear substitution, for the bistochastic groups.
\end{proof}

\smallskip
\noindent\textbf{The first map.}
For $O_N^+,S_N^+,H_N^+,B_N^+$ we start with the orthogonal, magic, cubic and stochastic isometries of \cite{bss}, respectively, transposing the matrices to use columns. We can treat the complex series at the same time. We state the relations with entries $y_{ia}$ of an $N\times r$ matrix $Y$. By a biisometry here we mean
\[
 Y^*Y=Y^t\bar Y=1_r .
\]
A support matrix below has projection entries, each column is a partition of unity, and the entries in each row are pairwise orthogonal. A row is allowed to have sum smaller than $1$.

For example, suppose that $r=N-1$ and that $Y$ is a support matrix. We can complete it to a magic matrix in just one way, by putting
\[
 y_{iN}=1-\sum_{a=1}^{N-1}y_{ia}.
\]
Indeed these differences are projections, by row orthogonality. They sum to $N-(N-1)=1$ by the column equations, so they are mutually orthogonal as well. With several columns missing the same calculation gives only their sum. For instance, if $N=4$ and $r=2$, each difference must be split into 2 orthogonal projections in such a way that each of the 2 new columns sums to $1$.

\begin{thm}\label{freeframes}
Inside $C^u(G_N)$, the first $r$ columns of each of the following free groups have the universal presentation in the corresponding line.
\begin{center}
\begin{tabular}{|l|p{10.6cm}|}
\hline
\textcolor{FirstInk}{Group}&\textcolor{FirstInk}{Equations on the frame}\\\hline
$O_N^+,U_N^+$ & Real isometry, respectively biisometry.\\\hline
$B_N^+,C_N^+$ & As above, with each column sum equal to $1$.\\\hline
$S_N^+$ & The matrix itself is a support matrix.\\\hline
$H_N^{s+},K_N^+$ & Normal partial isometries with a support matrix $(y_{ia}y_{ia}^*)$, and $y_{ia}^s=y_{ia}y_{ia}^*$ at finite $s\geq2$.\\\hline
$K_N^{++}$ & Each entry is a partial isometry. Both $(y_{ia}y_{ia}^*)$ and $(y_{ia}^*y_{ia})$ are support matrices.\\\hline
\end{tabular}
\end{center}
In the first $2$ lines real means entrywise self-adjoint, and the column labels range from $1$ to $r$, with $1\leq r\leq N$.
\end{thm}
\begin{proof}
All the relations hold on the columns. For sufficiency, by Theorem~\ref{invariants} we need only verify, for all $\pi\in D(e)$ and $a_1,\ldots,a_k\leq r$, that
\[
 \sum_i\delta_\pi(i)y_{i_1a_1}^{e_1}\ldots y_{i_ka_k}^{e_k}
   =\delta_\pi(a)1 .
\]
A noncrossing partition has an interval block. Contract this block first. A singleton gives the column sum, and a pair in the first 2 lines gives an entry of $Y^*Y$ or $Y^t\bar Y$, according to its colors. For magic entries the product on one row vanishes as soon as the column changes, and otherwise sums to $1$ over the row index.

For normal partial isometries the same vanishing follows from orthogonal supports. With constant column label the charge condition reduces the product to its support, again summing to $1$. For the last line the alternation of adjoints is essential. For distinct columns $a,b$ the products $y_{ia}y_{ib}^*$ and $y_{ia}^*y_{ib}$ vanish by orthogonality of initial and range supports respectively. With a single column label the even alternating product is one of the 2 supports. This proves the required contraction in all cases. Removing the interval and iterating gives exactly the right hand side. No division by a Gram determinant is needed.
\end{proof}

For the original row question of \cite{bss} transpose the rectangular matrix. In the 4 real free cases transposition of the full fundamental matrix respects the universal group relations and gives an involutive algebra automorphism. It need not preserve the order of the coproduct legs. In the cubic case, orthogonality of distinct entries in one column and the sum of their squares give $y_{ia}^3=y_{ia}$ by multiplication. The squares are projections and their sum on each row is at most $1$ by $YY^*\leq1$, giving row orthogonality as well. Thus the presentations agree with those of the matrix problem.

Thus the question in \cite{bss} about the kernel of the map $C_+\to C_\times$ has the same answer for all $4$ real series. The map is always an isomorphism. In the permutation case this was proved in \cite{bss} for $r=0,1,N-1,N$. The first remaining size was a magic isometry with $2$ rows and $4$ columns.

Every representation of the frame is realized on a reducing subspace for the chosen entries of a representation of the full matrix. Indeed a cyclic vector state extends to the larger algebra, and the cyclic subspace for the frame in its GNS representation reproduces the given cyclic representation. Take direct sums for a general representation.

The completion problem is different. Given a magic isometry over a $C^*$-algebra $A$, can we add rows to it after embedding $A$ into some $C^*$-algebra $B$? For $2\times4$ magic isometries Sch\"afer \cite{schafer} proves that one can always do this. Completing the matrix with entries in $A$ itself would be a further requirement.

For comparison, start with a square submagic matrix $P$ of size $n$, meaning that its entries are projections, orthogonal along rows and columns. We can complete it in the same algebra if we allow ourselves to double the size. Indeed, put
\[
 R_{ii}=1-\sum_jP_{ij},\qquad C_{jj}=1-\sum_iP_{ij}.
\]
With $R,C$ diagonal, the matrix $\left(\begin{smallmatrix}P&R\\ C&P^t\end{smallmatrix}\right)$ is magic. Each of its rows and columns consists, up to zeroes and order, of a row or column of $P$ and its missing projection. For $n=2$ this gives the completion in \cite{bsk}, where one also sees why size $3$ need not suffice.

Another possibility, suggested in \cite{bss}, is to impose an order on the frame. For $S_N^+$ impose $y_{ia}y_{jb}=0$ for $a<b$ and $i\geq j$. We obtain the quantum increasing sequences of Curran \cite{curr}, who gives an explicit completion inside the same algebra. Skalski and So{\l}tan \cite{skso} compute
\[
 C(I_{2,4})=(\mathbb C^2*\mathbb C^2)\oplus\mathbb C^2
\]
and ask which quantum subgroup the completed matrices generate. J\'oziak proved that the smallest quantum subgroup through which the completion factors is $S_N^+$, first for $r=2,N=4$ \cite{jozhopf} and then for all $2\leq r\leq N-2$ \cite{joz}.

At the square endpoint the isometry condition also deserves attention. For a square biisometry we have $1-YY^*\geq0$. The sum of its diagonal entries is zero by $Y^t\bar Y=1$, and so each is zero. A positive matrix with zero diagonal vanishes, by taking a square root. Applying the same argument to $\bar Y$ proves biunitarity. At the square endpoint we thus recover all $4$ quantum groups of \cite{bss}.

\smallskip
\noindent\textbf{From frames to subspaces.}
There is a useful consequence of the proof for arbitrary $E$. In the unitary case only $r=\dim_{\mathbb C}E$ matters. In the orthogonal case one must take
\[
 r=\dim_{\mathbb R}span_{\mathbb R}\{Re\,\eta,Im\,\eta\mid\eta\in E\}.
\]
Indeed the entries of $u$ are self-adjoint, and taking real and imaginary parts of $u\eta$ gives the columns for these real vectors. The same argument applies to the stabilizer. In both cases an ordinary change of orthonormal basis reduces the problem to Theorem~\ref{frametest}. For a bistochastic group project off the constant direction first, and do the calculation in dimension $N-1$. Thus for these free series equality holds just for effective rank zero or full effective rank.

On the permutation and reflection side, the position of $E$ with respect to the coordinate axes becomes essential. We will deal with this after looking more closely at the first examples of the rank calculation.

\section{Spheres and quadratic sections}\label{spheres}

The first column of an orthogonal matrix gives a point of the real sphere. For the complex sphere there are $2$ natural things to do. We can replace the orthogonal group by the unitary group, or we can keep the orthogonal group and apply it to a complex vector. The difference is already visible for the vector
\[
 \xi=\frac{1}{\sqrt{2}}(1,i,0,\ldots,0)^t .
\]
Indeed, from $x=u\xi$ with $u$ orthogonal we recover the first $2$ columns of $u$, by taking real and imaginary parts. Also $\sum_i x_i^2=0$. We will see what happens to this relation upon passing to projective coordinates.

\smallskip
\noindent\textbf{The basic spheres.}
We recall the conventions of \cite{sphere,bgo}. The equations of the free real and complex spheres are respectively
\[
 \begin{aligned}
 S^{N-1}_{\mathbb R,+}&:\qquad x_i=x_i^*,\qquad \sum_i x_i^2=1,\\
 S^{N-1}_{\mathbb C,+}&:\qquad \sum_i x_i^*x_i=\sum_i x_ix_i^*=1.
 \end{aligned}
\]
As usual these equations define universal $C^*$-algebras, in which we take the $*$-algebras of polynomials in the coordinates. Imposing commutativity gives the $2$ classical spheres. We recall the first column description of \cite{sphere,ng,bgo}. We first work with polynomials and then discuss the universal norm on the projective coordinates.

\begin{prop}\label{spherecolumn}
The first columns of $O_N,O_N^+,U_N,U_N^+$ give respectively the classical and free real spheres and the classical and free complex spheres. Any real unit vector in the first $2$ cases, and any complex unit vector in the last $2$ cases, gives the same joint law as the first column of the respective group. The stabilizers are the corresponding groups in dimension $N-1$, up to a change of basis.
\end{prop}

\begin{proof}
A real or complex orthonormal basis beginning with the given vector gives the required change of basis. Right translation by the associated classical point preserves Haar integration. Fixing the first basis vector leaves the lower block arbitrary, of the indicated type. Classically this proves the result by completion of a column.

For the free cases write $\Phi(x_i)=\sum_j u_{ij}\otimes x_j$ on the algebra given by the equations. Orthogonality or biunitarity gives the action. To average a product of coordinates, we use the fixed vectors, indexed by noncrossing pairings, with opposite colors paired in the unitary case. Contracting against any such pairing gives $1$. Indeed an innermost pair gives a sum of squares in the real case, and one of the $2$ sums in the complex case. Remove the pair and continue. Thus $(h\otimes id)\Phi$ takes scalar values. Evaluation at the first basis vector identifies this scalar with the moment of the first column.

We have verified the averaging hypothesis of Theorem~\ref{polorbit}, which gives the claimed presentations.
\end{proof}

The proof explains the role of the $2$ equations on the free complex sphere. For instance in the word $1*1*$, removing the middle pair and then the outer pair uses the $2$ equations in succession.

\smallskip
\noindent\textbf{Complex points and real rotations.}
For a complex unit vector $\xi=a+ib$ let
\[
 q=\sum_j \xi_j^2,\qquad
 \begin{pmatrix}
  \|a\|^2 & \langle a,b\rangle\\
  \langle b,a\rangle & \|b\|^2
 \end{pmatrix}
 =
 \frac12\begin{pmatrix}
 1+Re\,q & Im\,q\\
 Im\,q & 1-Re\,q
 \end{pmatrix}.
\]
The eigenvalues are $(1\pm |q|)/2$. For $N\geq 2$ all points of the closed unit disk occur. We denote by $Q_q$ and $Q_q^+$ the sections of the classical and free complex spheres by the equation $\sum_i x_i^2=q$.

\begin{thm}\label{diskorbit}
For $G=O_N,O_N^+$ with $N\geq 2$, the orbit of $\xi$ is respectively $Q_q,Q_q^+$. The images of $2$ unit vectors have the same joint $*$-law under a given $G$ precisely when their parameters $q$ agree. The number of real columns recovered from $x$ is
\[
 r=\dim_{\mathbb R} span\{a,b\}=
 \begin{cases}
  1 & (|q|=1),\\
  2 & (|q|<1).
 \end{cases}
\]
In suitable real coordinates $B_\xi$ is the algebra of the first $r$ columns and $H_\xi$ is the lower copy of $O_{N-r}$ or $O_{N-r}^+$, with the trivial group in dimension zero.
\end{thm}

\begin{proof}
Equal Gram matrices give an isometry of the spans, hence an orthogonal transformation of $\mathbb R^N$. This proves transitivity on each classical section and equality of the laws, by right translation also in the free case. The relation $\sum_i x_i^2=q$ holds by orthogonality and recovers $q$ from the law.

For the free assertion the action on the section is well defined by the same orthogonality calculation. We repeat the averaging proof above. The $4$ possible contractions in order $11,1*,*1,**$ are now
\[
 q,\qquad 1,\qquad 1,\qquad \bar q .
\]
All are scalars, and the proof applies with evaluation at $\xi$. This proves the claimed presentation.

Finally choose $\lambda\in\mathbb T$ with $\lambda^2|q|=q$. After a real change of basis we have
\[
 x_i=\lambda\left(\sqrt{\frac{1+|q|}{2}}\,u_{i1}
            +i\sqrt{\frac{1-|q|}{2}}\,u_{i2}\right).
\]
The real and imaginary parts of $\bar\lambda x_i$ give the claimed columns, with their scalar factors. Fixing $\xi$ fixes $a$ and $b$ separately, proving the assertion on $H_\xi$.
\end{proof}

Here is the geometry of the parameter. The diagram at right records the lengths of the real and imaginary parts after removing the phase $\lambda$.

\begin{center}
\begin{tikzpicture}[font=\small]
 \fill[FirstInk!7] (0,0) circle (1.45);
 \draw[black!62,->] (-1.78,0)--(1.95,0) node[right] {$Re\,q$};
 \draw[black!62,->] (0,-1.62)--(0,1.8) node[above] {$Im\,q$};
 \draw[SecondInk,line width=1.1pt] (0,0) circle (1.45);
 \draw[FirstInk,very thick,->] (0,0)--(.72,.49) node[right] {$q$};
 \fill[FirstInk] (0,0) circle (1.7pt);
 \node[FirstInk] at (0,-.7) {$2$ columns};
 \draw[SecondInk] (-1.03,1.03)--(-1.48,1.48) node[above] {$1$ column};
 \begin{scope}[shift={(4.3,-1.15)},x=4.4cm,y=2.65cm]
 \draw[black!62,->] (0,0)--(1.12,0) node[right] {$|q|$};
 \draw[black!62,->] (0,0)--(0,1.14);
 \draw[gray!45,dashed] (0,1)--(1,1)--(1,0);
 \draw[FirstInk,very thick,domain=0:1,samples=60] plot (\x,{sqrt((1+\x)/2)});
 \draw[SecondInk,very thick,domain=0:1,samples=60] plot ({1-\x*\x},{\x/sqrt(2)});
 \node[FirstInk] at (.5,1.125) {real part};
 \node[SecondInk] at (.48,.27) {imaginary part};
 \node[left] at (0,.707) {$1/\sqrt{2}$};
 \node[left] at (0,1) {$1$};
 \node[below] at (0,0) {$0$};
 \node[below] at (1,0) {$1$};
 \end{scope}
\end{tikzpicture}
\end{center}

In particular the whole open disk describes different placements of the same $2$-column algebra. For example $Q_0^+$ has a presentation in terms of self-adjoint columns $y,z$, with $x=(y+iz)/\sqrt{2}$. The equations are
\[
 \sum_i y_i^2=\sum_i z_i^2=1,\qquad
 \sum_i y_iz_i=\sum_i z_iy_i=0.
\]
Indeed the real and imaginary parts of $\sum_i x_i^2=0$ give equality of the sums of squares and the vanishing of the sum of anticommutators. The $2$ sphere equations give the sum of the squares and the vanishing of the sum of commutators.

\smallskip
\noindent\textbf{What projective coordinates remember.}
Put $p_{ij}=x_ix_j^*$. Classically we have
\[
 \sum_{ij}p_{ij}^2=|q|^2 .
\]
Thus sections of different radii have disjoint projective images. Conversely, changing the phase of $x$ multiplies $q$ by the square of this phase, and leaves $p$ unchanged. So the classical projective images are indexed exactly by the radius. In the free case the answer changes. The free projective space $P^{N-1}_+$ was introduced in \cite{bme}. The comparison with the projective version of the free real sphere in \cite{bme} gives equality after the GNS construction for the uniform integral. For the corresponding result for both free spheres see \cite{ng}. We give the identification for the full algebras and for all the sections at once.

\begin{thm}\label{projectivedisk}
For $N\geq 2$ all the $Q_q^+$, $|q|\leq 1$, have the same alternating joint moments as $S^{N-1}_{\mathbb C,+}$. On every section the projective coordinates $p_{ij}=x_ix_j^*$ generate the full algebra $C(P^{N-1}_+)$ of the free projective space, with the same integration functional.
\end{thm}

\begin{proof}
In a noncrossing pairing the interval strictly inside any pair must itself be paired. Thus each pair joins an odd point to an even point. With alternating colors this gives exactly the unitary pairings. Their Gram matrices are unchanged, and each contraction at $\xi$ gives $1$. The orthogonal and unitary moment formulas therefore agree, including at a singular Gram matrix by using the orthogonal projection. Products of the $p_{ij}$ give alternating words, and $p_{ij}^*=p_{ji}$. Faithfulness on the polynomial algebras inside the quantum groups now gives the assertion about relations.

To check the presentation, recall that $P^{N-1}_+$ is given by $p=p^*=p^2$ and $Tr(p)=1$. These equations hold for $p=xx^*$ on the free complex sphere. Conversely, take a faithful representation of the universal algebra on a separable Hilbert space, and let $\mathcal H$ be the sum of countably many copies. View $p$ as a projection on $\mathcal H^N$. Then $\mathcal H$ and the range of $p$ are both infinite dimensional and separable. Take an isometry $x:\mathcal H\to\mathcal H^N$ onto this range. Its entries satisfy
\[
 \sum_i x_i^*x_i=x^*x=1,\qquad
 \sum_i x_ix_i^*=Tr(p)=1.
\]
Since $xx^*=p$, this proves the universal assertion on the free complex sphere. On each section the projective polynomial algebra lies inside $Pol(O_N^+)$ and is invariant under left translation. Indeed
\[
 \Delta(p_{ij})=\sum_{ab}u_{ia}u_{jb}\otimes p_{ab}.
\]
Thus the argument of Section~\ref{equations} gives the universal norm on the very same polynomial algebra. This proves the assertion for all the sections.
\end{proof}

The same argument answers the question in \cite{italian} about the full algebra of a free flag manifold. Write $N=d_1+\ldots+d_k$ and divide $\{1,\ldots,N\}$ into consecutive intervals $I_s$ of lengths $d_s$. The flag coordinates are mutually orthogonal projections $q^s$ with sum $1_N$ and $Tr(q^s)=d_s$. In the column convention the orbit map is
\[
 C(Fl_d^+)\to C^u(O_N^+),\qquad q^s_{ij}\to\sum_{a\in I_s}u_{ia}u_{ja}.
\]
This map is injective on polynomials by \cite{italian}, after transposing the fundamental matrix of $O_N^+$. The preceding coproduct formula holds for each $q^s$, so the polynomial image is invariant under left translation. The extension result of \cite{inner} gives injectivity on the full algebra as well.

For a numerical comparison take $q=0$. We have $h(x_ix_j)=0$ and $h(x_ix_j^*)=\delta_{ij}/N$, exactly as on the complex sphere. Already in degree $4$ the order of the stars matters. For general $q$ the formulas are as follows.

\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{|l|c|c|}
\hline
\textcolor{FirstInk}{Space}&\textcolor{FirstInk}{$h(x_i^2(x_i^*)^2)$}&\textcolor{FirstInk}{$h(x_ix_i^*x_ix_i^*)$}\\\hline
$Q_q$ & $(2+|q|^2)/(N(N+2))$ & $(2+|q|^2)/(N(N+2))$\\\hline
$S^{N-1}_{\mathbb C}$ & $2/(N(N+1))$ & $2/(N(N+1))$\\\hline
$Q_q^+$ & $(1+|q|^2)/(N(N+1))$ & $2/(N(N+1))$\\\hline
$S^{N-1}_{\mathbb C,+}$ & $1/N^2$ & $2/(N(N+1))$\\\hline
\end{tabular}
\end{center}

Indeed, for $d$ allowed pairings the Gram matrix has diagonal $N^2$ and off-diagonal $N$. The output indices are all equal, so we simply sum the contractions and divide by $N^2+(d-1)N$. For $11**$ the crossing contributes $1$ when allowed, and the pairing $(12)(34)$ contributes $|q|^2$ in the orthogonal cases. For $1*1*$ only the crossing can carry $|q|^2$.

\smallskip
\noindent\textbf{The projective stabilizer.}
The agreement of the free projective laws raises an interesting question about stabilizers. We use the full acting group, and write $K_\xi$ for the stabilizer of $\xi\xi^*$ under conjugation.

\begin{prop}\label{diskstabilizer}
For $N\geq2$ and $O_N$ we have, in suitable real coordinates,
\[
 K_\xi=
 \begin{cases}
 \mathbb Z_2\times O_{N-1} & (|q|=1),\\
 \mathbb Z_2\times O_{N-2} & (0<|q|<1),\\
 SO_2\times O_{N-2} & (q=0).
 \end{cases}
\]
In the middle line the same sign acts on both real directions. For $O_N^+$ the first block stays classical, the complementary group becomes free, and we take Wang's free product \cite{wangfree} of the $2$ compact quantum groups. For $N\geq 3$ the algebra generated by $p$ is strictly smaller than $Pol(O_N^+/K_\xi)$ for every $q$.
\end{prop}

\begin{proof}
Fixing $\xi\xi^*$ means commuting with this projection, or equivalently $u\xi=\xi t$ for a unitary $t$. Indeed $t=\xi^*u\xi$ is the restriction to the range, and conversely $\xi tt^*\xi^*=\xi\xi^*$. Orthogonality gives $qt^2=q$. Thus for $q\ne 0$ the element $t$ is a sign, acting on the entire real span. For $q=0$ the vectors $\xi,\bar\xi$ are orthonormal, with eigenvalues $t,t^*$. In real coordinates their block is
\[
 \begin{pmatrix} Re\,t & Im\,t\\ -Im\,t & Re\,t\end{pmatrix}.
\]
Any unitary $t$ works. The complementary block is unrestricted, and in the free case the defining equations impose no commutations between blocks.

For strictness choose a real orthogonal matrix $R$ such that $c=R\xi$ has exactly $2$ nonzero entries, at $1,2$. When the real span is a line, rotate that line inside the plane. When it is a plane, either orthonormal basis vector has a nonzero coefficient. Map $u$ to $diag(g_1,\ldots,g_N)R$, where the $g_i$ are free involutions in the group algebra of $N$ freely joined copies of $\mathbb Z_2$. The image of the projective algebra is generated by $g_1g_2$ and its inverse. On the other hand
\[
 \sum_k u_{3k}p_{12}u_{3k}\ \to\
 c_1\bar c_2\, g_3g_1g_2g_3 .
\]
The element on the left is right invariant by orthogonality and right invariance of $p_{12}$. The reduced word on the right lies outside the indicated cyclic subgroup, proving strictness.
\end{proof}

\smallskip
\noindent\textbf{The exceptional dimension.}
In dimension $2$ the word argument runs out of letters. We can settle this case by counting fixed vectors.

\begin{prop}\label{projectiveplane}
For $G=O_2^+$, the projective coordinates generate $Pol(G/K_\xi)$ precisely at the center and on the boundary of the disk.
\end{prop}
\begin{proof}
Write $D_q$ for the projective algebra inside $Pol(G)$. For $v=u^{\otimes k}$ count the independent numerical vectors $z$ with all entries of $vz$ in $D_q$. Equivalently we count columns $b$ over $D_q$ satisfying
\[
 \Delta(b_i)=\sum_j v_{ij}\otimes b_j .
\]
Indeed $z_j=\varepsilon(b_j)$ recovers $z$. This count is independent of $q$ by Theorem~\ref{projectivedisk}, since the isomorphism identifying the $p_{ij}$ also preserves the left action $p\to upu^*$, with $p$ in the second tensor leg.

For the full quotient we count the $K_\xi$-fixed vectors of $v$. Odd degrees give zero since $-1$ belongs to the stabilizer. In degree $2m$ and for $q=0$ we have $\binom{2m}{m}$ fixed vectors in a basis of rotation eigenvectors, by balancing the $2$ signs. For $|q|=1$ the same count holds. Indeed $u$ restricts to a diagonal matrix of $2$ free involutions. The words of length $2m$ reducing to the identity are the return walks on the integer line, the Cayley graph of $\mathbb Z_2*\mathbb Z_2$.

To attain this count in $D_1$ take $\xi=e_1$. Start with an even number of copies of $e_1$, possibly zero. The entries of its tensor orbit are products of $p_{ij}=u_{i1}u_{j1}$. Insert adjacent pairs
\[
 e_1\otimes e_1+e_2\otimes e_2=s\otimes t+t\otimes s,\qquad
 s=(e_1+i e_2)/\sqrt2,\quad t=\bar s ,
\]
at arbitrary stages until the length is $2m$. Each insertion intertwines the tensor powers, so the resulting vectors qualify. With $s>t$ in lexicographic order, and $e_1=(s+t)/\sqrt{2}$, their leading words include every word having at least as many $s$ as $t$ in each prefix. Indeed remove successive adjacent $st$ until only $s$ remain, and reverse this procedure. By reflection at the first failing prefix the number of such words is
\[
 \sum_{j=0}^m\left(\binom{2m}{j}-\binom{2m}{j-1}\right)=\binom{2m}{m},
\]
with a zero term at index $-1$. Distinct leading words give independence. This proves equality at both endpoint radii, since coefficients of tensor powers span $Pol(G)$ and right averaging projects their columns onto the fixed vectors. At intermediate radii the scalar sign fixes all $4$ vectors of a tensor square basis, whereas $D_q$ accounts for only $2$.
\end{proof}

\smallskip
\noindent\textbf{Latitudes.}
We finish with the bistochastic groups $B_N,C_N$ and their free versions. The extra fixed direction produces a second parameter. Write
\[
 e=N^{-1/2}(1,\ldots,1)^t,\qquad
 t=e^*\xi,\qquad \rho=\sqrt{1-|t|^2}.
\]
Choose a real isometry $V:\mathbb R^{N-1}\to e^\perp$, extended complex linearly. In the basis $(e,V)$ the fundamental matrix is $1\oplus v$, where $v$ is respectively orthogonal or unitary, classical or free. This follows by fixing $e$ and applying the matrix relations to the remaining block.

\begin{prop}\label{latitudes}
If $\rho=0$ the orbit is a point. Otherwise the orbit and its law are obtained by the affine substitution
\[
 x=t e+\rho V y,\qquad y=v\eta,\qquad \eta=\rho^{-1} V^*\xi .
\]
For $C_N,C_N^+$ the vector $y$ gives the complex sphere in dimension $N-1$. For $B_N,B_N^+$ it gives the quadratic section with parameter $(q-t^2)/\rho^2$ in that dimension. The stabilizers are those of $\eta$ in the corresponding smaller groups.
\end{prop}

\begin{proof}
The formula follows by block multiplication, and $y=\rho^{-1}V^*x$ recovers the smaller orbit. Since $V$ is real, $\sum_i \xi_i^2=t^2+\rho^2\sum_j\eta_j^2$. Apply the preceding results, observing that in dimension $1$ only the boundary case of the orthogonal calculation occurs.
\end{proof}

For the original vectors $\xi_I$ we get $t=\sqrt{|I|/N}$. A proper nonempty $I$ therefore gives a real or complex sphere of radius $\sqrt{1-|I|/N}$, according to the group, with center $t e$. The full set gives the pole. For instance the smaller sphere has mean zero and covariance $1/(N-1)$ times the identity, by sign changes and permutations. Thus for $N\geq2$ we have
\[
 h(x_i)=\frac{\sqrt{|I|}}{N},\qquad
 h\big((x_i-h(x_i))(x_j-h(x_j))^*\big)=
 \frac{1-|I|/N}{N-1}\left(\delta_{ij}-\frac{1}{N}\right).
\]
The size of $I$, invisible on the basic spheres, can now be read from the first moments alone.

\section{Permutation and reflection orbits}\label{monomial}

For a permutation matrix the orbit of a vector consists of all rearrangements of its entries. If we allow phases as well, a coordinate can be moved and multiplied by a phase. This gives another way of looking at the stabilizer problem. Which entries can be distinguished from the others by inspection of their values? We will see that almost the same elementary data suffice for every uniform easy family that remains on our list.

For $1\leq s\leq\infty$ put $\mu_s=\{z\in\mathbb T\mid z^s=1\}$ at finite order and $\mu_\infty=\mathbb T$. We take $G_N$ with classical version $H_N^s$, including the permutation groups at $s=1$. The equivalence classes of a vector are given by
\[
 j\sim k\quad\Longleftrightarrow\quad
 \xi_j\in\mu_s\xi_k .
\]
Thus we use the values of $\xi_j^s$ at finite order and the moduli $|\xi_j|$ at infinity. Write $Z$ for the zero class, possibly empty. In each nonzero class $C$ choose a representative value $c_C$. By multiplying on the right by a classical diagonal matrix we may suppose that $\xi_j=c_C$ for all $j\in C$. Indeed the corresponding translation is an algebra automorphism taking one orbit algebra to the other, and conjugation transports the stabilizers. At finite order this normalization does not change the $s$-th powers.

\smallskip
\noindent\textbf{Reading the labels.}
Use the range and initial projections $p_{ij},q_{ij}$ and the row unitaries $v_i$ of Section~\ref{easyfamilies}. For permutations take $p=q=u$ and $v_i=1$. Put
\[
 P_{iC}=\sum_{j\in C}p_{ij},\qquad y_{iC}=\sum_{j\in C}u_{ij}=P_{iC}v_i .
\]
A sum over the empty class is zero. We use $x=u\xi$ inside the group.

\begin{prop}\label{readclasses}
In the normalized coordinates the orbit algebra contains all $P_{iC}$, including $P_{iZ}$, and is generated by the $y_{iC}$ for the nonzero classes. The stabilizer is obtained by requiring the matrix to preserve the classes, with a magic block on each nonzero class and its original relations on the whole matrix. In particular with full support the stabilizer has magic entries, and all $v_i$ belong to $B_\xi$.
\end{prop}
\begin{proof}
We have the spectral decompositions
\[
 x_i^s=\sum_{C\ne Z}c_C^s P_{iC}\quad(s<\infty),\qquad
 x_ix_i^*=\sum_{C\ne Z}|c_C|^2P_{iC}\quad(s=\infty).
\]
In the first case use normality, orthogonality in a row and $u_{ij}^s=p_{ij}$. In the second case use $x_i=(\sum_C c_C P_{iC})v_i$, which works also for nonnormal entries. The coefficients in the appropriate formula, including zero when present, are distinct. Polynomial interpolation recovers the projections. Now $y_{iC}=c_C^{-1}P_{iC}x_i$ for nonzero classes and $x_i=\sum c_C y_{iC}$.

On setting $x_i=\xi_i$ the projections $P_{iC}$ become the membership indicators of the classes. Hence entries across classes vanish. In a nonzero class the row sum becomes $1$ and $u_{ij}=p_{ij}$ on that row. Conversely these equations fix $\xi$. With full support summing $y_{iC}$ over the classes recovers $v_i$ in the orbit.
\end{proof}

Keeping the original relations in the assertion matters. Depending on the family there can be commutations between different blocks. At a free permutation endpoint the block algebras form a free product. At the classical endpoint we have an ordinary direct product of groups.

For $\xi=\xi_I$ the nonzero part of the list consists of one class. For example, with $G_N=S_N^+$ we obtain
\[
 p_i=\sqrt{|I|}\,x_i=\sum_{j\in I}u_{ij},\qquad
 p_i^2=p_i=p_i^*,\qquad\sum_i p_i=|I|.
\]
These are the most immediate equations of the orbit. Already when $|I|=1$ the orbit has only $N$ points, while its stabilizer quotient can contain infinitely many independent functions.

\smallskip
\noindent\textbf{Permutations.}
We start with a problem having no phases. For $S_N$ all orbits are quotients. The free answer has one exceptional pattern, represented by 2 pairs of equal coordinates.

\begin{thm}\label{permvector}
Suppose $N\geq4$ and $G_N=S_N^+$. Then $B_\xi=A_\xi$ exactly in the following cases.
\begin{enumerate}
\item All entries are equal, or all are distinct.
\item $N=4$ and the equality classes have sizes $2,2$.
\end{enumerate}
In the second case the algebra is generated by $4$ projections of sum $2$, with no further universal relations.
\end{thm}
\begin{proof}
The first cases are clear from the fixed constant vector and from interpolation, respectively. In all other cases except the stated exception we can find $j,k$ with equal entries and $i,l$ with unequal entries, all $4$ positions distinct. Indeed after removing an equal pair, the remainder either contains unequal values or is constant. In the latter case, if it has size at least $3$, take the equal pair from this remainder instead.

Use the 2 magic blocks of Theorem~\ref{frametest} with $p$ on $i,l$ and $q$ on $j,k$. The orbit sees only $p$, since the second block fixes the point. In the image $x_i=\xi_l+(\xi_i-\xi_l)p$. The $j$-th diagonal entry of $\Theta_u(x_i)$ involves $q p q+(1-q)p(1-q)$ with nonzero coefficient. As before this element is outside $\mathbb C[ p ]$, proving strictness.

In the exceptional case subtract the value on one class and divide by the difference of the 2 values. Reordering gives the vector $(1,1,0,0)^t$, without normalization. The orbit is generated by $p_i=u_{i1}+u_{i2}$ and the stabilizer consists of 2 independent magic blocks of size $2$. Its algebra is the group algebra of $\mathbb Z_2*\mathbb Z_2$, with generators $a,b$.

We use the fusion rules of \cite{generic}. For $S_4^+$ the irreducibles are $V_0=1,V_1,\ldots$, with $u=1+V_1$ and
\[
 V_1\otimes V_m=V_{m-1}+V_m+V_{m+1}\qquad(m\geq1),
\]
where addition denotes direct sum. In particular $\dim V_m=2m+1$, as we can also see from the identification $S_4^+\simeq SO_{-1}(3)$ of \cite{bb4}. Restriction to the stabilizer sends $V_1$ to $1+a+b$, by diagonalizing the 2 blocks. In the representation ring, writing $R_m$ for the restriction of $V_m$, we obtain
\[
 R_0=1,\qquad R_1=1+a+b,\qquad
 R_{m+1}=(a+b)R_m-R_{m-1}.
\]
It follows that $R_m$ is the sum of all reduced words of length at most $m$, each once. Indeed each nonempty reduced word has one neighbor of length one less and one of length one more, and the empty word has 2 neighbors of length one. Thus every $V_m$ occurs with multiplicity one in the quotient, by Proposition~\ref{multiplicity}.

The orbit is infinite dimensional. Use independent magic blocks on $1,3$ and $2,4$ to obtain 2 free projections. Its words of length at most $d$ in the $p_i$ transform in copies of $V_0,\ldots,V_d$. This filtration must grow strictly at every step, for equality at a step would make it stable under multiplication by the generators. Starting at $V_0$ and using multiplicity one, we have therefore obtained exactly $V_0,\ldots,V_d$ at step $d$. This proves equality with the quotient and gives dimension $(d+1)^2$ at that step.

Finally let $\lambda_i=2p_i-1$ and put
\[
 x=\frac{\lambda_1+\lambda_2}{2},\qquad
 y=\frac{\lambda_1+\lambda_3}{2},\qquad
 z=\frac{\lambda_1+\lambda_4}{2}.
\]
The inverse formulas give the $4$ signed sums $\pm x\pm y\pm z$ with product of the signs $+1$. Their squares being $1$ is equivalent to
\[
 x^2+y^2+z^2=1,\qquad xy=-yx,\quad yz=-zy,\quad zx=-xz .
\]
By reordering and reducing powers of $z$ with these equations, the filtered algebra is spanned by $x^a y^b z^c$ with $c=0,1$ and $a+b+c\leq d$. There are $(d+1)^2$ such monomials, so there are no further polynomial relations. The norm statement follows from the extension argument for invariant subalgebras of Section~\ref{equations}.
\end{proof}

This gives a stabilizer quotient description of the twisted sphere occurring in the study of Platonic solids \cite{platonic}. For the algebra of 4 projections see also Savchuk \cite{savchuk}. The computation shows why this small case survives. In the diagram below the 2 colors represent the starting values of the coordinates. A block within one color can hide a projection. To detect it by the other block, the latter must join different colors.
\begin{center}
\begin{tikzpicture}[x=8mm,y=8mm]
\foreach \x/\lab in {0/{2+2},6/{3+2}}{
\begin{scope}[xshift=\x cm]
\foreach \i/\col in {0/FirstInk,1/FirstInk,2/SecondInk,3/SecondInk}
 \fill[\col] (\i,0) circle (3pt);
\draw[FirstInk,very thick] (0,.12) arc(180:0:.5);
\node at (1.5,-.52) {$\lab$};
\end{scope}}
\draw[SecondInk,very thick] (2,.12) arc(180:0:.5);
\begin{scope}[xshift=6cm]
\fill[FirstInk] (4,0) circle (3pt);
\draw[ThirdInk,very thick] (3,.12) arc(180:0:.5);
\end{scope}
\end{tikzpicture}
\end{center}
The projection hidden on the left cannot be tested by a disjoint mixed block. The fusion calculation, rather than the absence of this particular witness, proves equality.

\smallskip
\noindent\textbf{Phases.}
We now turn to the remaining intervals of the classification. A projection $p_{ij}$ will be called central when it commutes with the whole coordinate algebra. We test centrality in the dimension under consideration. For instance, for a normal $2\times2$ reflection matrix all supports are central, being one projection and its complement commuting with both row sums.

\begin{thm}\label{reflectionvector}
Let $G_N$ belong to a nonclassical uniform easy reflection family of order $2\leq s\leq\infty$, and let $N\geq2$. For a unit vector $\xi$ we have
\[
 B_\xi=A_\xi
 \quad\Longleftrightarrow\quad
 Z=\emptyset\ \text{ and }\
 \left(\text{all classes are singletons or all }p_{ij}\text{ are central}\right).
\]
In the nonnormal families the classes are given by ordinary moduli.
\end{thm}
\begin{proof}
Suppose first $Z\ne\emptyset$. Choose $j\in Z$ and $i$ with $\xi_i\ne0$. On the diagonal group the orbit generates just the subgroup algebra on the nonzero positions. But the $j$-th diagonal entry of $\Theta_u(x_i)$ maps to $\xi_i g_j g_i g_j^{-1}$. Deleting $g_j$ proves strictness as for frames.

With full support and distinct labels we recover every entry by Proposition~\ref{readclasses}. Suppose instead that the supports are central. We explain the algebra in this case without assuming that the row sums commute. The magic matrix of central projections cuts the algebra into permutation summands, with central units
\[
 e_\sigma=\prod_i p_{i\,\sigma(i)},\qquad \sigma\in S_N .
\]
They add to $1$, and right translation by classical permutations identifies the summands, preserving the row sums. On the identity summand the matrix is diagonal and its algebra is precisely $\mathbb C[\Gamma_N]$, by the universal diagonal quotient. Thus the algebra is $\mathbb C[\Gamma_N]\otimes C(S_N)$, with the $v_i$ in the first factor. The full-support stabilizer is the ordinary product of permutations within the classes. Indeed it is magic with commuting entries and contains all these classical permutations. Its right action fixes the row sums and permutes columns of $p$. Functions on the permutation cosets are generated by the indicators $P_{iC}$, since these record the class assigned to each row. This proves equality.

We are left with noncentral supports and a repeated class. First assume $N\geq3$, choose $j,k$ in this class and $i$ different from both. Take the integer $d$ of Lemma~\ref{gapinteger}. On $\mathbb C^d$ let $U$ be the cyclic shift, $Q$ the projection onto the first basis vector. Consider the matrices
\[
 v_i=U,\qquad v_l=1\ (l\ne i),\qquad
 p|_{\{j,k\}}=\begin{pmatrix}Q&1-Q\\1-Q&Q\end{pmatrix},
 \qquad u_{ab}=p_{ab}v_a ,
\]
where the rest of $p$ is the identity with zero off-block entries. We also use the same model with $Q=1$.

Here is the verification that these models work even for the intermediate groups. The range and initial matrices are both $p$, and $U^s=1$ at finite order. Test each defining partition on an arbitrary list of output indices. In a product move every shift to the right, translating the intervening diagonal projections. For a fixed starting basis label the translated supports specify at each step a permutation of the columns, either the identity or the transposition of $j,k$. Its choice depends on the running exponent of $U$ modulo $d$.

If the outputs are constant on each block, a block assigned $i$ contributes its charge to the shift, and the total exponent is zero modulo $d$. At successive visits to a block assigned $j$ or $k$ the permutation is the same. In fact the intervening exponent is a sum of the individual gap charges for blocks assigned $i$. Thus the forced column indices are also constant on every block, and summing the products gives $1$. These compatible outputs exhaust the norm. Indeed $w=u^e\xi_\pi$ satisfies $\sum_b w_b^*w_b=N^{|\pi|}1$ by unitarity, and the $N^{|\pi|}$ compatible entries have already given $1$ each. Every other entry vanishes by positivity. Thus the fixed-vector equations hold.

The 2 models agree on the orbit since $j,k$ have equal entries and $x_i$ maps to $c_{[i]}U$, with $[i]$ the class of $i$. On dividing by this nonzero coefficient, the $j$-th diagonal entry of $\Theta_u(x_i)$ gives respectively
\[
 Q U Q+(1-Q)U(1-Q),\qquad U .
\]
These differ on the first basis vector. Thus the invariant is missing from the orbit.

For $N=2$ only a nonnormal family can have noncentral supports. Take the same magic block and set both row sums equal to the shift $U$ of order $2$. Now $q=U^*pU$ is also magic. In moving the shifts to the right, the exponent at a projection is the preceding signed length, decreased by one for a starred entry, since $u_{ab}^*=U^*p_{ab}$. Every block alternates, so these endpoint corrections cancel the contribution from the previous visit. Every other letter has charge zero in the gap. Thus the permutation again agrees at repeated visits, independently of the outputs, and the total shift vanishes. The 2 models agree on $x_1=x_2=cU$ in their images. Applying $\Theta_u$ to $x_1$ gives the same distinction as before, since $U$ commutes with $cU$.
\end{proof}

For the original indicator vector this result has a simple consequence. On every nonclassical reflection family a proper nonempty $I$ gives a strict inclusion. At $I=\{1,\ldots,N\}$ we recover the full quotient precisely for central supports. For example the ordinary free reflection groups with normal entries give equality at this last point in dimension $2$ and strictness from dimension $3$ on. The model in the proof with a third index exhibits the noncentrality directly for these free groups.

\smallskip
\noindent\textbf{Several vectors and the first missing degree.}
We can extend the calculation to a list without another group classification. Arrange the vectors as columns of a numerical matrix, and denote its row vectors by $z_j\in\mathbb C^m$. A zero row is a zero label. Use equivalence under a common phase in $\mu_s$ on an entire row.

\begin{prop}\label{genericlist}
For permutations and reflection families the orbit algebra and pointwise stabilizer of a nonzero list equal those of one generic linear combination of the list. In Theorems~\ref{permvector} and \ref{reflectionvector} one can therefore use the classes of the row vectors just described.
\end{prop}
\begin{proof}
Choose a complex linear functional $f$ so that $f(z_j)$ is nonzero for every nonzero row and introduces no new equivalences. At finite order we need only avoid finitely many proper hyperplanes. At infinity avoid the equalities $|f(z_j)|^2=|f(z_k)|^2$ for inequivalent rows. Each is a proper real polynomial condition, since equality for all $f$ would identify the 2 rank-one outer products and hence the rows up to a phase.

Write $\eta_j=f(z_j)$ and normalize the functional so that $\eta$ is a unit vector. On a nonzero class $C$ the ratio $z_{ja}/\eta_j$ is a constant $b_{Ca}$ for each $a$. Thus
\[
 (u\xi^a)_i=\sum_{C\ne Z} b_{Ca} P_{iC}(u\eta)_i.
\]
The projections can be read from $u\eta$ without changing the phases, by the spectral formulas. This proves equality of algebras. Evaluating at a subgroup fixing $\eta$ recovers every $\xi^a$, proving equality of stabilizers.
\end{proof}

The cubic test gives a little more information here. We use the ambient word filtration, so an invariant of degree $2$ can belong to the orbit even if we only know how to express it by a polynomial of much larger degree in the orbit coordinates.

\begin{thm}\label{firstdegree}
For a uniform easy family and a list with $B_E\ne A_E$, the first degree in $u,\bar u$ at which an invariant lies outside $B_E$ is $3$, with one exception. In a nonnormal reflection family with a repeated nonzero row class this first degree is $2$.
\end{thm}
\begin{proof}
For the orthogonal and unitary series and their bistochastic versions use the frame result after a change of basis. Permutations and reflections reduce to one vector by Proposition~\ref{genericlist}. Normalize the phases within each class. To bound the invariant space from above, average over the classical subgroup of the stabilizer. This subgroup permutes the positions in each nonzero class independently, and acts on the zero class by the ordinary monomial group of the given order. For permutations simply use permutations on every class.

At degree one this gives class sums $y_{iC}$ on the nonzero classes and their adjoints. For permutations it gives all class sums, including the zero class. They belong to the orbit. At degree $2$ the permutation calculation gives products of class sums and the diagonal-index contractions
\[
 \sum_{a\in C}u_{ia}^{e}u_{la}^{f},\qquad e,f\in\{1,*\}.
\]
Indeed on a class the orbits of ordered pairs are determined by equality or inequality, and the unequal sum is obtained by subtraction. On the zero class of a reflection group independent phases allow only diagonal contractions, with opposite colors unless $s=2$.

For normal entries the displayed sum on a nonzero class is zero for $i\ne l$, by column orthogonality of supports, and equals $y_{iC}^e y_{iC}^f$ for $i=l$, by row orthogonality. For a singleton class it is already a product of visible entries, without normality. The remaining zero-class contractions are recovered from unitarity by subtracting the nonzero classes. This proves the degree $2$ lower bound when all nonzero classes are singletons or entries are normal. Theorem~\ref{cubictest} supplies the upper bound.

Finally, in the nonnormal case take $j,k$ in a repeated nonzero class $C$. The element
\[
 D=\sum_{a\in C}u_{ja}^2
\]
is invariant because the corresponding stabilizer block is magic. Use the $2$-dimensional shift models in the proof of Theorem~\ref{reflectionvector}, putting the common shift on rows $j,k$ and the identity elsewhere. These models work in any dimension by inserting fixed coordinates, by uniformity. The orbit images agree, even if some other entries are zero. But $D$ gives $0$ for the rank-one projection, since $(QU)^2=((1-Q)U)^2=0$, and $1$ when $Q=1$. This proves the exception.
\end{proof}

We summarize the single-vector calculation. The continuous groups in the table are free, and $d$ is the dimension after removing the constant direction when there is one. The number $r$ is the effective real or complex rank at the end of Section~\ref{frames}. All classical groups give equality.
\begin{center}
\begin{tabular}{|l|p{9.5cm}|}
\hline
\textcolor{FirstInk}{Acting group}&\textcolor{FirstInk}{Condition for the orbit to give the quotient}\\\hline
$O_N^+,U_N^+,B_N^+,C_N^+$ & $r=0$ or $r=d$.\\\hline
$S_N^+$, $N\geq4$ & Constant, distinct, or the $2+2$ pattern at $N=4$.\\\hline
Nonclassical reflections & Full support, and either distinct phase classes or central range projections.\\\hline
\end{tabular}
\end{center}
Thus in the reflection intervals a list of labels and the centrality test suffice, even though the number of uniform families in the intervals need not be countable.

\section{Rectangular partial isometries}\label{rect}

There is a way of putting 2 frames together which brings the spheres, the Stiefel manifolds and the groups themselves into a single picture. Choose orthonormal vectors $e'_1,\ldots,e'_L$ in $\mathbb C^N$ and $f'_1,\ldots,f'_L$ in $\mathbb C^M$. Send $e'_r$ to $f'_r$ and kill the orthogonal complement of the first frame. The resulting operator is
\[
 T=\sum_{r=1}^L f'_r(e'_r)^*.
\]
Changing both frames by the same unitary leaves $T$ unchanged. It is this last observation that will give us some rather interesting stabilizers. We follow the construction in \cite{tas,liber,weig,ng}, with the convention of a left action throughout.

\begin{defn}
For $1\leq L\leq\min(M,N)$ we denote by $O_{MN}^L,U_{MN}^L$ the spaces of real and complex $M\times N$ matrices satisfying
\[
 TT^*T=T,\qquad Tr(TT^*)=L,
\]
where $Tr$ is the sum of the diagonal entries.
\end{defn}

Indeed the first equation says that all singular values are $0$ or $1$. The second counts the $1$'s. We use $J$ for the rectangular matrix with $J_{rr}=1$ for $r\leq L$, and zeroes elsewhere. In either scalar field, writing $G=O,U$ respectively, we have
\[
 G_{MN}^L=\{AJB^*\mid A\in G_M,\ B\in G_N\}
   \simeq (G_M\times G_N)/(G_L\times G_{M-L}\times G_{N-L}).
\]
In fact the first $L$ columns of $A,B$ give the 2 frames above. To stabilize $J$ we must have $AJ=JB$, so the 2 matrices preserve the first $L$ coordinates and agree there. This embeds the first factor of the denominator diagonally. A group of size $0$ in this notation is trivial.

Here is a short dictionary, with $\mathbb K=\mathbb R,\mathbb C$. The line $L=N$, for instance, says that one can forget the choice of a basis in the initial space when this space fills up the whole source.

\begin{center}
\begin{tabular}{|l|l|l|}
\hline
\textcolor{FirstInk}{Parameters}&\textcolor{FirstInk}{Matrices}&\textcolor{FirstInk}{Space}\\\hline
$L=M=1$ & Unit rows & $S^{N-1}_{\mathbb K}$\\\hline
$L=M$ & Orthonormal rows & $G_N/G_{N-M}$\\\hline
$L=N$ & Orthonormal columns & $G_M/G_{M-N}$\\\hline
$L=M=N$ & Surjective isometries & $G_N$\\\hline
\end{tabular}
\end{center}

\medskip
\noindent\textbf{The product action.}
Let us now use compact matrix quantum groups $G_M,G_N$, with fundamental matrices $a,b$ such that $a,\bar a,b,\bar b$ are unitary. The rows and columns of the following representation are indexed by pairs, in the same order as the entries of an $M\times N$ matrix. We take
\[
 w_{(ij)(kl)}=a_{ik}\otimes b_{jl}^*,\qquad
 \xi=\frac{1}{\sqrt L}\sum_{r\leq L}e_r\otimes e_r.
\]
Thus $\xi$ is just $J/\sqrt L$ read as a vector. Our affine coordinates are $x_{ij}=T_{ij}/\sqrt L$, where
\[
 T_{ij}=\sum_{r\leq L}a_{ir}\otimes b_{jr}^*,\qquad
 \Phi(T_{ij})=\sum_{kl}a_{ik}\otimes b_{jl}^*\otimes T_{kl}.
\]
In fact the second formula is the coproduct on the first formula. Notice the conjugate representation on the second side. It gives the adjoint of $B$ in $AJB^*$ without having to reverse the order of the entries of any word.

We can work with the whole product $G_M\times G_N$, or with its image $K$ under $w$, meaning that $Pol(K)$ is the Hopf $*$-algebra generated by the entries of $w$ in the product. They need not give the same acting group. Even for $U_M\times U_N$ the pairs $(z1_M,z1_N)$ with $z\in \mathbb T$ act trivially. The algebra $B_\xi$ generated by the $T_{ij}$ is the same in either description. When considering $A_\xi$ we will specify the acting group. For clarity, the full function algebra of the product is $C^u(G_M)\otimes_{max}C^u(G_N)$, by the universal property for commuting representations. The coaction itself uses the spatial tensor product as in Section 1.

\begin{prop}\label{rectproj}
For the orbit matrix $T$ both $T$ and $\bar T$ are partial isometries. More precisely, we have
\[
 P=TT^*=aJJ^*a^*,\qquad Q=T^*T=b J^*J b^*,
\]
where we suppress the unit of the missing tensor factor. These are projections of trace $L$, and every entry of $P$ commutes with every entry of $Q$.
\end{prop}

\begin{proof}
We have $T=aJb^*$ and $\bar T=\bar a J b^t$ because the entries of $a$ commute with those of $b$ and their adjoints. Multiplication gives the claimed formulas and the partial isometry equations. Taking the trace of $P$ gives $\sum_{r\leq L}\sum_i a_{ir}a_{ir}^*=L$ by the unitarity of $\bar a$. For $Q$ use the unitarity of $\bar b$. The commutation assertion follows from the displayed formulas.
\end{proof}

In the full column case $L=N$, we can see directly how this orbit meets the column construction of \cite{weig,bss}. For $O^+,U^+$ there is a restriction $\rho$ to the first $N$ coordinates, given by $a\to diag(b,1_{M-N})$. The substitution $\theta(b_{ij})=b_{ji}^*$ extends to an involutive $*$-automorphism by the defining relations. Hence the map
\[
 (id\otimes\theta\rho)\Delta:Pol(G_M)\to
 Pol(G_M)\otimes Pol(G_N)
\]
sends $a_{ij}$ to $T_{ij}$ for $j\leq N$. It is injective by applying the counit on the second side. Thus we get precisely the column algebra. For $L=M$ the adjoint exchanges the roles of the 2 groups. In particular the full square orbit recovers the group itself.

\medskip
\noindent\textbf{The diagonal subgroup.}
Here something changes with respect to the classical case. Consider the 2 free series $G_d=O_d^+,U_d^+$, and write $G_d^{cl}=O_d,U_d$, respectively. The argument will also apply to the free reflection and permutation groups considered below.

\begin{thm}\label{rectstab}
For $G=O^+,U^+$ the stabilizer of $J/\sqrt L$ in the full product is
\[
 H_\xi=G_L^{cl}\times G_{M-L}\times G_{N-L},
\]
with the classical factor embedded diagonally.
\end{thm}

\begin{proof}
Write $a,b$ also for the images in the stabilizer. The equality $aJb^*=J$ gives $aJ=Jb$ and $a^*J=Jb^*$. Hence
\[
 a=\begin{pmatrix}c&0\\0&d\end{pmatrix},\qquad
 b=\begin{pmatrix}c&0\\0&f\end{pmatrix}.
\]
The entries of $c$ occur in both tensor factors. They therefore commute with all generators and their adjoints, including one another. The blocks $d$ and $f$ commute entrywise with each other and their adjoints. They separately satisfy the original orthogonal or biunitary relations. Conversely these block matrices over the indicated product satisfy all the relations and fix $J$. Block multiplication gives the coproduct on each factor, proving the assertion.
\end{proof}

Already when $L=M=N$ this gives a warning. Forming the diagonal copy by multiplying the 2 tensor factors would require multiplication to be an algebra map. The classical diagonal above is exactly what remains of that prescription. To compare the 2 algebras we can use a test which works even after passing to the image of the action.

Recall from the proof of Theorem~\ref{cubictest} that
\[
 f\in A_\xi\quad\Longrightarrow\quad
 \Theta_v(f)_{ij}=\sum_s v_{is}f v_{js}^*\in A_\xi
\]
for any unitary representation $v$. Indeed the calculation uses only the coproduct and the unitarity of $v$ restricted to the stabilizer. We apply this with $v=w$. The argument uses only diagonal matrices, a useful feature when passing to smaller groups.

\begin{thm}\label{rectstrict}
Suppose both groups admit diagonal specializations to the generators of free products of cyclic groups of the same order $s\geq 2$, possibly $s=\infty$. For any $1\leq L\leq\min(M,N)$ with $\max(M,N)\geq 2$ we have
\[
 B_\xi\subsetneq A_\xi
\]
for the full product and for its image under $w$. In particular this holds for $O^+$ and $U^+$.
\end{thm}

\begin{proof}
Suppose $M\geq 2$. Send $a$ and $b$ to diagonal matrices with entries $g_1,\ldots,g_M$ and $h_1,\ldots,h_N$ in the group algebras of the free products of $M$ and $N$ cyclic groups of order $s$. In the product of the 2 groups, the image of $B_\xi$ is the group algebra of
\[
 D=\langle (g_r,h_r^{-1})\mid r\leq L\rangle.
\]
It is the graph of the isomorphism $g_r\to h_r^{-1}$ between the 2 free products on the selected generators. In particular there is just one element of $D$ with second component $h_1^{-1}$.

Now take the diagonal entry of $\Theta_w(T_{11})$ at the row $(2,1)$. The resulting element of $A_\xi$ maps to the group element
\[
 (g_2,h_1^{-1})(g_1,h_1^{-1})(g_2,h_1^{-1})^{-1}
 =(g_2g_1g_2^{-1},h_1^{-1}).
\]
Its first component differs from $g_1$ by the reduced word rule. Linear independence of group elements finishes the proof. For $N\geq 2$ we can equally use the row $(1,2)$. All elements used belong to $Pol(K)$ and the same calculation applies there with its own stabilizer. Finally the diagonal specializations exist with $s=2$ for the orthogonal group and $s=\infty$ for the unitary group in their free versions.
\end{proof}

At $L=M=N$ applying $id\otimes\theta$ carries $T_{ij}$ to $\Delta(a_{ij})$. Since $\theta$ reverses the coproduct, we recognize the diagonal space of $G\times G^{opp}$ studied by Kasprzak and So{\l}tan \cite{ks}. They show that it is of quotient type exactly when $G$ is classical. Our calculation also treats rectangular matrices and the image of the action.

\medskip
\noindent\textbf{Which equations define the space?}
There is a different issue below maximal rank. Consider the universal relations of \cite{liber,ng}, which we write for the abstract matrix $T$ as
\[
 TT^*T=T,\qquad \bar T T^t\bar T=\bar T,\qquad
 \sum_{ij}T_{ij}T_{ij}^*=\sum_{ij}T_{ij}^*T_{ij}=L.
\]
In the real case add $\bar T=T$. These equations define a universal $C^*$-algebra since all entries are bounded. The coaction formula above makes sense here too. Indeed replacing $T$ by $aTb^*$ preserves the 2 partial isometry conditions, and summing over the outside indices preserves the 2 traces by biunitarity.

The partition equations of \cite{liber} present the orbit, by Theorem~\ref{invariants}. The orbit algebra is thus a quotient of the universal algebra just defined. To compare the 2 algebras we use a polynomial measuring the commutation of the entries of the initial and range projections.

\begin{thm}\label{rectbare}
Suppose $2\leq L<\min(M,N)$ in the real case or $1\leq L<\min(M,N)$ in the complex case. Then the universal partial isometry relations do not imply the invariant tensor equations of the orbit. The product coaction on the universal algebra admits at least $2$ distinct invariant tracial states.
\end{thm}

\begin{proof}
Put $P=TT^*$, $Q=T^*T$ as before. Consider the polynomial
\[
 C=\sum_{abkl} Q_{ab}P_{kl}Q_{ba}P_{lk}.
\]
It is invariant. Indeed under the coaction the matrices $P,Q$ become $aPa^*,bQb^*$, respectively, now writing $a,b$ for the group matrices. Their coefficients in the acting algebra belong to separate tensor factors. One can therefore sum out the 2 pairs of indices independently, by unitarity and conjugate unitarity, keeping the entries of $P,Q$ in their original order.

On the orbit one can commute the entries of $P$ past those of $Q$. Hence $C=Tr(Q^2)Tr(P^2)=L^2$. In fact on the universal algebra expanding the squares gives
\[
 \sum_{abkl}[Q_{ab},P_{kl}]^*[Q_{ab},P_{kl}]
       =2L^2-C-C^*.
\]
For instance, summing $Q_{ba}Q_{ab}$ over $a,b$ gives $L$, which then multiplies $Tr(P^2)=L$ in the first square term.

For $L=2$ take the following $3\times 3$ matrix over $M_2(\mathbb C)$, using rank one projections $p,q$ given by
\[
 T=\begin{pmatrix}p&0&0\\1-p&0&0\\0&q&1-q\end{pmatrix},\qquad
 p=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 q=\frac12\begin{pmatrix}1&1\\1&1\end{pmatrix}.
\]
It has self-adjoint entries and
\[
 P=diag(p,1-p,1),\qquad Q=diag(1,q,1-q).
\]
Thus all the universal relations hold. However $P_{11}$ and $Q_{22}$ do not commute. The normalized trace of $C$ is $7/2$ instead of $4$. Indeed the $4$ mixed terms have trace $1/8$ each, the $4$ terms with just one of the projections equal to $1$ have trace $1/2$ each, and the last term gives $1$. Another example, with $M=N=4$, is $T=diag(p,1-p,q,1-q)$, giving trace $3$.

For $L=1$ in the complex case choose a unitary $v$ with $vpv^*=q$ and take
\[
 T=diag(vp,v(1-p)),\qquad
 P=diag(q,1-q),\qquad Q=diag(p,1-p).
\]
Both $T$ and $\bar T$ are partial isometries, and the same mixed terms now give trace $1/2$ instead of $1$. In each construction we can increase the rank by adding an identity block and then append zero rows and columns to reach the given sizes. The nonzero commutator persists. Thus by the sum of squares formula the normalized trace has $Re\,tr(C)<L^2$, whereas evaluation at $J$ gives $L^2$. Composing these 2 traces with Haar averaging produces invariant traces since the acting groups are of Kac type. Averaging fixes $C$, so the 2 values remain different.
\end{proof}

It is instructive to locate the missing relation in the partition picture. Expand $C$ from left to right, each projection contributing 2 letters. The row equalities are drawn above the line and the column equalities below it.
\begin{center}
\begin{tikzpicture}[x=1.05cm,y=.55cm,thick]
\foreach \i/\j/\h in {1/2/.9,3/8/2.6,4/7/1.9,5/6/.9}{
 \draw[FirstInk] (\i,.14) .. controls (\i,\h) and (\j,\h) .. (\j,.14);}
\foreach \i/\j/\h in {1/6/-2.6,2/5/-1.9,3/4/-.9,7/8/-.9}{
 \draw[SecondInk] (\i,-.14) .. controls (\i,\h) and (\j,\h) .. (\j,-.14);}
\foreach \i in {1,...,8}{\fill (\i,0) circle (1.7pt);}
\node[FirstInk,anchor=east] at (.8,1) {\small Rows};
\node[SecondInk,anchor=east] at (.8,-1) {\small Columns};
\end{tikzpicture}
\end{center}
Both pairings are noncrossing and join opposite colors of the word $(*,1,1,*,*,1,1,*)$. The union has 2 components, giving precisely the required value $L^2$. With the partition equations imposed, the invariant state is unique as in \cite{liber}. For the rank equations alone, Theorems~\ref{rectbare} and \ref{rectpositive} give the exact range of uniqueness.

\medskip
\noindent\textbf{The positive cases.}
We can also say exactly when the original relations suffice. For clarity, at a word $e$ the invariant equations in question are
\[
 \sum_{ij}\delta_\pi(i)\delta_\sigma(j)
 T_{i_1j_1}^{e_1}\ldots T_{i_kj_k}^{e_k}
   = L^{|\pi\vee\sigma|}1.
\]
Here $\pi,\sigma$ are noncrossing pairings, joining opposite colors in the complex case. Indeed the tensor factors of the product can be collected separately. Their fixed vectors are spanned by the respective pairings, and evaluation at $J$ gives one free choice from $1,\ldots,L$ for each component of the join. Consequently these equations are equivalent to ergodicity. In one direction the displayed polynomials are invariant and can be evaluated at $J$. In the other, Haar averaging a word contracts its letters against the fixed vectors and hence gives a scalar. By Theorem~\ref{invariants}, when ergodicity holds the given equations present the orbit inside the full algebra of the product. At maximal rank one can also use Theorem~\ref{freeframes}. We give the direct computation to bring out the role of the rank.

\begin{thm}\label{rectpositive}
For $O^+$ the product action on the universal partial isometries of rank $L$ is ergodic exactly for $L=1$ or $L=\min(M,N)$. For $U^+$ it is ergodic exactly for $L=\min(M,N)$.
\end{thm}

\begin{proof}
Assume first $L=M$. The projections $TT^*$ and $\bar T T^t$ are identities since the diagonal entries of their complementary projections are positive with sum zero. Choose an adjacent pair in $\sigma$. Summing out its common column gives a Kronecker symbol on the 2 rows, using one of these identities. When the rows are paired in $\pi$ this removes a whole component and gives $M=L$. Otherwise the 2 remaining partners are paired together and the number of components stays the same. The new pairing is noncrossing and still joins opposite colors in the complex case. Induction proves the equations. For $L=N$ we can exchange rows and columns.

There remains the real case at $L=1$. Here we claim that
\[
 T_{ij}T_{kl}=P_{ik}Q_{jl}=Q_{jl}P_{ik}
\]
for every choice of indices. To see the first equality sum the squares of the differences, in the form $D^*D$. The 2 sums of pure squares are $1$, by the trace equations and $P^2=P$, $Q^2=Q$. The mixed term is
\[
 \sum_{ijkl} T_{kl}T_{ij}P_{ik}Q_{jl}
 =\sum_{jkl} T_{kl}T_{kj}Q_{jl}
 =\sum_{kl}T_{kl}^2=1,
\]
by $T^*P=T^*$ and $TQ=T$. Thus the sum of squares is zero. Taking adjoints with the 2 sites exchanged proves the second equality.

Consequently any even word splits into a product of entries of $P$ in the row indices and a product of entries of $Q$ in the column indices. Each pairing sum on the $P$ side equals $1$. Indeed an adjacent pair either takes the trace of one $P$ or multiplies 2 consecutive matrices $P$ into one. Both operations remove the pair, leaving the same calculation with 2 fewer indices. The $Q$ side works in exactly the same way, establishing the claim at rank $1$. Theorem~\ref{rectbare} excludes all remaining cases.
\end{proof}

\section{Partial permutations and reflections}\label{sparse}

The most elementary rectangular examples are the matrices obtained by placing $L$ rooks on an $M\times N$ board, no 2 in the same row or column. In matrix language we have chosen a partial bijection between the columns and the rows. Each rook can now be given a sign, a root of unity or an arbitrary phase. For instance the placement and the matrix below describe the same map, with $|z_i|=1$.
\begin{center}
\begin{tikzpicture}[x=.64cm,y=.64cm,baseline=(current bounding box.center)]
\foreach \j in {1,...,5}{\node[FirstInk] at (\j-.5,4.35) {\small$\j$};}
\foreach \i in {1,...,4}{\node[FirstInk] at (-.35,4.5-\i) {\small$\i$};}
\foreach \j/\i in {2/4,3/1,5/3}{
 \fill[SecondInk!10] (\j-1,4-\i) rectangle (\j,5-\i);
 \node[SecondInk] at (\j-.5,4.5-\i) {$z_\j$};}
\foreach \x in {0,...,5}{\draw[FirstInk!55] (\x,0)--(\x,4);}
\foreach \y in {0,...,4}{\draw[FirstInk!55] (0,\y)--(5,\y);}
\end{tikzpicture}
\qquad $\longleftrightarrow$ \qquad $\begin{pmatrix}
0&0&{\color{SecondInk}z_3}&0&0\\
0&0&0&0&0\\
0&0&0&0&{\color{SecondInk}z_5}\\
0&{\color{SecondInk}z_2}&0&0&0
\end{pmatrix}$
\end{center}
With $s=1$ we get the ordinary partial permutations $S_{MN}^L$. For $1\leq s<\infty$ we allow all $s$-th roots, and with $s=\infty$ all of $\mathbb T$. For square boards the union over all ranks, including the empty placement, is closed under multiplication, but multiplication can decrease the rank. This is one reason to study a fixed rank by means of a group action. For submagic matrices, their completions and the counting of fixed points see \cite{partial,tas,bsk}.

\begin{prop}
The classical space of rank $L$ with phases of order dividing $s$ is
\[
 (H_M^s\times H_N^s)/(H_L^s\times H_{M-L}^s\times H_{N-L}^s),
\]
also with the circle convention at $s=\infty$. Its invariant law is obtained by taking a uniform placement, then putting independent uniform phases at the occupied sites.
\end{prop}

\begin{proof}
Act on $J$ as before. Permutations put the rooks wherever we wish, and diagonal matrices on the left supply the phases. The stabilizer is computed from the same block decomposition as before. The stated law is invariant under both permutations and multiplication by phases, which proves the assertion by transitivity.
\end{proof}

For finite $s$ the cardinality is therefore
\[
 \binom{M}{L}\binom{N}{L}L!s^L.
\]
The same calculation gives a useful exact integration rule even for $s=\infty$. Given a word in entries and adjoints, mark its distinct sites. If these $d$ sites contain an attacking pair, or if $d>L$, the moment vanishes. Otherwise the probability of occupying all the sites is
\[
 \frac{(L)_d}{(M)_d(N)_d},\qquad
 (m)_d=m(m-1)\ldots(m-d+1).
\]
Indeed, remove the $d$ prescribed rooks with their rows and columns and count the remaining placements. The moment is this probability if the charge at each site is divisible by $s$, and zero otherwise. For $s=\infty$ each charge must vanish. This last test follows by integrating the phases separately.

\medskip
\noindent\textbf{The free matrices.}
We can obtain a considerable amount of information by keeping track of the squares of the moduli. For an entry $a_{ij}$ of a group matrix write $p^a_{ij}=a_{ij}a_{ij}^*$ and $q^a_{ij}=a_{ij}^*a_{ij}$. Recall that both matrices are magic for the free reflection groups, including $K_N^{++}$. A rectangular submagic matrix is a matrix of projections which are pairwise orthogonal along each row and each column.

\begin{thm}\label{rectsparse}
For $G=H^{s+}$ with $1\leq s\leq\infty$, using $S^+$ at $1$ and $K^+$ at $\infty$, and also for $G=K^{++}$, the orbit of $J$ has partial isometries as entries, with supports
\[
 T_{ij}T_{ij}^*=\sum_{r\leq L}p^a_{ir}\otimes q^b_{jr},\qquad
 T_{ij}^*T_{ij}=\sum_{r\leq L}q^a_{ir}\otimes p^b_{jr}.
\]
Each support matrix is submagic with sum of entries $L$. For $H^{s+}$ the supports coincide, and at finite $s$ we have $T_{ij}^s=T_{ij}T_{ij}^*$. The full product stabilizer has the form of Theorem~\ref{rectstab}. For $s\geq 2$ and for $K^{++}$ we have strict inclusion $B_\xi\subsetneq A_\xi$ for both acting groups whenever $\max(M,N)\geq 2$.
\end{thm}

\begin{proof}
In the expression $T_{ij}=\sum_{r\leq L}a_{ir}\otimes b_{jr}^*$ the summands have orthogonal ranges and orthogonal initial spaces. Hence their sum is a partial isometry with the indicated supports. For 2 different columns in a fixed row, terms with different $r$ in a product of supports vanish by the first tensor factor. Terms with the same $r$ vanish by the second one. The column argument is identical with the roles exchanged. Summing over $i,j$ gives one unit for each $r$. With normal entries different summands multiply to zero even without taking adjoints, giving the asserted power relation.

For the stabilizer we use the block argument again. Each block still satisfies the corresponding entry relations and its supports sum to one in each row and column. The common block has commuting entries and thus belongs to $H_L^s$, or to $K_L$ in the last case. Conversely the blocks over the product so obtained do give a stabilizer. Finally the diagonal specializations of Theorem~\ref{rectstrict} are available with precisely the order $s$ for $s\geq 2$, and with infinite order for $K^{++}$.
\end{proof}

For $K^{++}$ the 2 supports can genuinely differ. Take $M=2$, put $b=1_N$ and set
\[
 a=\begin{pmatrix}p&1-p\\1-p&p\end{pmatrix}
    \begin{pmatrix}v&0\\0&v\end{pmatrix}
\]
with $p$ a projection and $v$ a unitary not commuting with it. Both $a$ and $\bar a$ are unitary and the entries are partial isometries. Now $T_{11}=pv$ has supports $p$ and $v^*pv$. Thus even a single entry detects the distinction between the 2 free series over $K_N$.

At the other extreme $s=1$, the orbit matrix itself is submagic. Yet the submagic conditions and the prescribed sum alone still allow the $3\times 3$ matrix of Theorem~\ref{rectbare}, including its extensions by identity and zero blocks. The same counterexample to ergodicity applies for every $2\leq L<\min(M,N)$ since the coaction preserves these relations. Indeed the transformed entries are sums of orthogonal projections $a_{ik}\otimes b_{jl}\otimes T_{kl}$. For a fixed row $i$ in a product of 2 such sums, only equal $k$ survive, then only equal $l$ by the submagic condition, and finally only equal columns by orthogonality in $b$. The other check is symmetric and the total sum is preserved by the magic equations.

For all the sparse series we can use the universal partial isometry equations together with the individual entry relations of Theorem~\ref{rectsparse}, namely partial isometry, normality when required and the indicated powers at finite order. The support matrices are then automatically submagic. Indeed the diagonal entries of the 4 projection matrices for $T,\bar T$ bound the respective row and column sums by $1$. These relations are preserved by the coaction. For fixed $i,j$ the summands $a_{ik}\otimes b_{jl}^*\otimes T_{kl}$ have mutually orthogonal ranges and mutually orthogonal initial spaces. When normality is required the summands are normal and mixed products vanish, so the power relations are preserved as well.

\begin{thm}\label{rectsparsepositive}
On the universal sparse spaces for $S^+,H^{s+},K^+$ the product action is ergodic exactly when $L=1$ or $L=\min(M,N)$. For $K^{++}$ it is ergodic exactly at $L=\min(M,N)$.
\end{thm}

\begin{proof}
The counterexamples of Theorem~\ref{rectbare} apply in every excluded case. The projections of the first example satisfy all power relations, and the second example has partial isometries as entries.

For $L=1$ in the normal case the common supports are projections summing to $1$, hence are all mutually orthogonal. Entries at distinct sites then annihilate one another, also with adjoints, and each individual entry is normal. We get precisely the classical space of a single rook with a phase. The classical subgroup already acts transitively.

Suppose $L=M$. Both support matrices have row sums $1$. In the invariant equations of the previous section take the partitions of the corresponding free series. For an interval block of the column partition we have
\[
 \sum_j T_{i_1j}^{e_1}\ldots T_{i_mj}^{e_m}
 =\delta_{i_1=\ldots=i_m}1.
\]
Indeed orthogonality in a column kills a change of row, using alternating exponents for $K^{++}$. At a constant row the product is a support projection by the block condition. Summing gives $1$. Thus we can remove the interval block, joining the row blocks it meets and deleting the indicated points. This is composition with the corresponding cap in the partition category, so the remaining diagram is admissible. Indeed switching all colors preserves each of the categories here, so the column block supplies an allowed cap on the row side. A closed component contributes $M=L$, and otherwise no scalar appears. Induction gives all the invariant equations. The case $L=N$ follows by interchanging rows and columns.
\end{proof}

Here are the results for the universal presentations, putting $d=\min(M,N)$. The second column lists the extra conditions on each entry $x$ of the universal complex partial isometry. The last column gives exactly the ranks for which these equations present the orbit inside the full product algebra, by Theorem~\ref{invariants}.

\begin{center}
\begin{tabular}{|l|l|l|}
\hline
\textcolor{FirstInk}{Series}&\textcolor{FirstInk}{Entry conditions}&\textcolor{FirstInk}{Ergodic ranks}\\\hline
$O^+$ & $x=x^*$ & $1,d$\\\hline
$U^+$ & None & $d$\\\hline
$S^+$ & $x=x^*=x^2$ & $1,d$\\\hline
$H^{s+}$, $2\leq s<\infty$ & Normal partial isometry, $x^s=xx^*$ & $1,d$\\\hline
$K^+$ & Normal partial isometry & $1,d$\\\hline
$K^{++}$ & Partial isometry & $d$\\\hline
\end{tabular}
\end{center}

\medskip
\noindent\textbf{The model with 3 matrices.}
Let us go back to the square case. The approach in \cite{tas} was to start with partial permutations of all possible ranks, to study their multiplication, and then to fix the rank for integration purposes. How does one put a uniform measure on the rank $L$ part? One can choose the domain, the range and a bijection between them. This suggests using $3$ independent permutations, of sizes $N,L,N$. In the orbit picture we have used only $2$.

In fact the $2$ constructions agree exactly. Take any of the series $S,H^s,K,O,U,B$, classical or free, with normal entries in the reflection case. Write $p,q,r$ for the fundamental matrices of sizes $N,L,N$ in separate tensor factors. The models of Propositions 2.8, 3.5 and 4.8 in \cite{tas} are given by
\[
 \pi_L(T_{ij})=\sum_{s,t\leq L}p_{is}\otimes q_{st}\otimes r_{tj}.
\]
We get precisely the orbit algebra of $J$, with its joint invariant law, at every $N,L$. Indeed the matrix on the right is
\[
 p\begin{pmatrix}q&0\\0&0\end{pmatrix}r
 =\left[p\begin{pmatrix}q&0\\0&1_{N-L}\end{pmatrix}\right]Jr.
\]
The substitution of the matrix in brackets for $a$ is the coproduct followed on the second leg by restriction to the first $L$ coordinates. It preserves Haar integration by invariance, and has a left inverse given by the counit on $q$. The substitution $b=r^*$ uses the involution $\theta$ of Section 9, which preserves Haar integration since it reverses the coproduct. This proves both assertions, using full product algebras for the assertion about the image.

It is important here to specify the domain of $\pi_L$. For $O^+,S^+,H^{s+},K^+$ the table gives faithfulness on the universal rank algebra precisely for $L=1$ or $L=N$. For $U^+$ we have used both traces in Section 9. The condition in \cite{tas} fixes only $Tr(TT^*)$. Indeed, if $vv^*=1$ and $v^*v\ne1$, the matrix $T=vJ$ and its entrywise adjoint are partial isometries, with
\[
 Tr(TT^*)=L,\qquad Tr(T^*T)=Lv^*v.
\]
Thus even at full rank the second trace makes a difference to the universal algebra.

For $B_N$ there is a further point, already classical. With $e$ the normalized constant vector, the stochastic condition of \cite{tas} reads $Te=TT^t e$. At a fixed rank $1\leq L<N$ we get a whole interval of $B_N\times B_N$ orbits. Their parameter is
\[
 c=\|Te\|^2=e^tTe\in[0,1].
\]
Indeed write $T=VW^t$ with $V,W$ real orthonormal $L$-frames. The condition says that $V^t e=W^t e=z$, and $c=\|z\|^2$. Given the same $c$ for $2$ such matrices, rotate the frame labels simultaneously on each side so that the $2$ vectors $z$ agree. The frames augmented by $e$ now have the same Gram matrix on the range side, and likewise on the domain side. Extending the resulting isometries gives the required $2$ orthogonal matrices fixing $e$.

Every value occurs already for projections. Take a unit vector $f\perp e$ and project onto the span of $\sqrt c\,e+\sqrt{1-c}\,f$ and $L-1$ orthonormal vectors perpendicular to $e,f$. For $L=N$ only $c=1$ occurs. The model with $3$ matrices selects just the orbit $c=L/N$, as we see by evaluating at $J$.

\medskip
\noindent\textbf{The permutation stabilizer.}
There is no useful diagonal specialization of a magic matrix. Instead of diagonal entries we use $2\times 2$ blocks. For an involution $g$ put
\[
 p_g=\frac{1+g}{2},\qquad
 D_g=\begin{pmatrix}p_g&1-p_g\\1-p_g&p_g\end{pmatrix}.
\]
Each $D_g$ is magic. In this example the product already acts through its full polynomial algebra, since summing $a_{ik}\otimes b_{jl}$ over $k$ or $l$ recovers the individual factors.

\begin{prop}\label{rectmagic}
For the product of free permutation groups we have $B_\xi\subsetneq A_\xi$ if $L\geq 4$, or if $\max(M,N)\geq\max(4,L+2)$.
\end{prop}

\begin{proof}
First suppose $M\geq\max(4,L+2)$. In $a$ place $D_g$ at positions $1,2$ and $D_k$ at the last $2$ positions, keeping the identity elsewhere. Use the group algebra of $\mathbb Z_2*\mathbb Z_2$ with generators $g,k$. Put $b=1_N$. The orbit entries involve only $g$, and $2T_{11}-1$ maps to $g$. Apply $\Theta_a$ to this element and take the last diagonal entry. The result maps to
\[
 p_k g p_k+(1-p_k)g(1-p_k)=\frac{g+kgk}{2},
\]
which lies outside the image of the orbit algebra.

For $L\geq 4$ take instead $D_g,D_k$ in positions $1,2$ and $3,4$ of $a$, and $D_h,D_l$ in the same positions of $b$, over a second copy of the group algebra. The orbit entries generate the group algebra of the graph $g\to h$, $k\to l$. Indeed the first $2$ blocks of $T$ are $D_{g\otimes h}$ and $D_{k\otimes l}$. Use the third diagonal entry of $\Theta_a(2T_{11}-1)$. We obtain $(g+kgk)\otimes h/2$ in the image. Its second summand is outside the graph. Exchanging the factors covers the remaining case.
\end{proof}

The boundary case $M=N=4$, $L=3$ calls for a different argument. The common block is classical, and the 2 omitted columns can be read off from the row and column sums. We can use both facts to obtain a complete answer.

\begin{thm}\label{rectmagicexact}
For the product $S_M^+\times S_N^+$ acting on the rank $L$ partial permutations, with $1\leq L\leq\min(M,N)$, we have
\[
 B_\xi=A_\xi\quad\Longleftrightarrow\quad
 \max(M,N)\leq 3\quad\text{or}\quad
 \big(\max(M,N)=4,\ L=3\big),
\]
where the orbit algebra is generated by the entries of $aJb^t$.
\end{thm}

\begin{proof}
Proposition~\ref{rectmagic} excludes all the other cases. If both dimensions are at most $3$ the groups are classical. We are left with $L=3$ and $3\leq M,N\leq 4$. By the stabilizer calculation we have just the diagonal $S_3$. An omitted column, whenever present, is fixed and is already visible in $B_\xi$, by the formulas
\[
 a_{i4}\otimes 1=1-\sum_j T_{ij},\qquad
 1\otimes b_{j4}=1-\sum_i T_{ij}.
\]

To average a word over the stabilizer, write all its $a$'s on the first line and its $b$'s on the second, keeping the order on each line. Ignore the omitted columns for the moment. The same permutation acts on all the remaining column indices. Hence the average is a linear combination of sums obtained by giving the same index $r\in\{1,2,3\}$ to all points in each block of a noncrossing partition. Indeed the averaging matrix projects onto the fixed tensors of $S_3=S_3^+$, which are spanned by the noncrossing partition vectors. We can read the first line from left to right and the second from right to left for this purpose, since the permutation acts classically. Only the indexing of the tensor is changed. The entries in each monomial remain in their original order.

We show how to write each such sum in $B_\xi$. For a block entirely on the first line, let the rows at its points be $i_1,\ldots,i_m$. Each gap between successive points contains only blocks on that line, by noncrossing. Write $X_1,\ldots,X_{m-1}$ for the sums from these gaps, including any omitted column entries. Starting with innermost blocks we can suppose that each $X_t$ belongs to $B_\xi$ and lies in the first tensor factor. Then
\[
 \sum_{r=1}^3 a_{i_1r}X_1 a_{i_2r}\ldots X_{m-1}a_{i_mr}
 =\sum_j T_{i_1j}X_1 T_{i_2j}\ldots X_{m-1}T_{i_mj},
\]
suppressing units in the other factor. Indeed the $b_{jr}$ commute with all the $X_t$. Their product forces all labels to coincide and summing over $j$ gives $1$. This includes singletons, and the same argument works on the second line.

It remains to join blocks meeting both lines. These occur in the same left-to-right order on the 2 lines, again by noncrossing. For one such block let $i_1,\ldots,i_m$ and $j_1,\ldots,j_n$ be its rows on the 2 lines in this order. With gap sums $X_t$ as above and $Y_t$ in the second factor, form the product
\[
 \underbrace{T_{i_1j_1}X_1 T_{i_2j_1}\ldots X_{m-1}T_{i_mj_1}}_
   {\text{keep }j_1\text{ fixed}}\,
 Y_1 T_{i_mj_2}\ldots Y_{n-1}T_{i_mj_n},
\]
where the part after the brace is empty for $n=1$. The repeated $b_{j_1r}$ first force one common label, and then the repeated $a_{i_mr}$ force that same label all the way to the end. The duplicate projections collapse by idempotence. Thus we have exactly the desired sum for this block, including its gaps. Finally multiply in order, inserting the separate sums between successive blocks and at the ends. This is legitimate since different blocks have independent labels and entries on opposite lines commute. The averages span $A_\xi$, which finishes the proof.
\end{proof}

\medskip
\noindent\textbf{Half-liberated partial isometries.}
The groups $O_N^*,H_N^*$ are obtained from $O_N^+,H_N^+$ by imposing $xyz=zyx$ on entries. Their projective versions are classical, with
\[
 PO_N^*=PU_N,\qquad PH_N^*=PK_N.
\]
See \cite{bv2,bdu}. What happens for partial isometries? This question was raised at the end of Section 5 of \cite{tas}. Let us start with the coordinate algebras.

Take an $M\times N$ matrix $T$ of self-adjoint generators, with $TT^tT=T$ and $xyz=zyx$ for any $3$ entries. We also consider the sparse version, where $(T_{ij}^2)$ is submagic. In either case we can leave the rank unspecified, or impose $\sum_{ij}T_{ij}^2=L$. Denote the resulting universal unital $C^*$-algebra by $A$. Let $X$ consist of the ordinary complex partial isometries of the same size, with rank $L$ when prescribed. In the sparse case take only partial permutations with arbitrary phases. The circle acts on $X$ by multiplying the whole matrix by a scalar.

\begin{thm}\label{halfrect}
Writing $x_a$ for the entries of $T$ and $z_a$ for the coordinates on $X$, the model
\[
 A\to M_2(C(X)),\qquad x_a\to m(z_a)=
 \begin{pmatrix}0&z_a\\ \bar z_a&0\end{pmatrix}
\]
is faithful. We have $C^*(1,x_ax_b)=C(X/\mathbb T)$ via $x_ax_b\to z_a\bar z_b$. At fixed positive rank $A$ is the orbit algebra of $J$ for $O_M^*\times O_N^*$, or for $H_M^*\times H_N^*$ in the sparse case.
\end{thm}

\begin{proof}
These are the matrices of \cite{tas}. For the general method of studying half-liberated spaces by such models see \cite{bbmodel,bic}. Multiplying $3$ matrices $m(z)$ gives the alternating product of the scalars in the upper right corner. Thus half-commutation holds, and $TT^tT=T$ follows from $ZZ^*Z=Z$ on $X$. The squares are $|z_a|^2$ times the identity, which takes care of the other relations.

The even algebra is commutative, by $xyzt=zyxt=ztxy$. The squares are central. With $x$ the column of all entries and $\kappa=\sum_a x_a^2$, put
\[
 Y=xx^*,\qquad Y^2=\kappa Y,\qquad Tr(Y)=\kappa.
\]
At a character of the even algebra, $Y$ is positive, and is either zero or a positive multiple of a rank one projection. Thus its entries are $z_a\bar z_b$ for some vector $z$, including $z=0$ in the first case. Arranging $z$ as a matrix $Z$, apply the character to $(TT^tT-T)_a x_b$. We obtain
\[
 (ZZ^*Z-Z)_a\bar z_b=0
\]
for all $a,b$. Hence $Z$ is a partial isometry. Its rank is the value of $\kappa$, and in the sparse case $(|z_{ij}|^2)$ is submagic. Thus $Z\in X$.

Thus the upper left corner gives all characters, with $zz^*$ determining $z$ up to a common phase. This proves the projective assertion. The sign change $T\to-T$ is implemented in the model by $diag(1,-1)$. Averaging over the sign is faithful on positive elements and has range the even algebra. Applying this averaging to $f^*f$ for any $f$ in the kernel proves faithfulness on $A$.

Finally $T=aJb^t$ satisfies the required relations, since half-commutation holds in each factor and hence for the products of their entries. In the sparse case the squares are the entries of the partial permutation formed from the $2$ magic matrices of squares. Conversely write any $Z\in X$ of rank $L$ as $UJV^*$, using monomial unitaries in the sparse case. Represent the group entries by $m(U_{ij}),m(V_{ij})$. On the span of $e_1\otimes e_2,e_2\otimes e_1$ the entries of the orbit matrix become exactly $m(Z_{ij})$. Thus the faithful family above factors through the orbit.
\end{proof}

Thus the central element $\kappa$ has integer spectrum. Without fixing the rank we get the direct sum over $0,\ldots,\min(M,N)$, with $\mathbb C$ at rank zero.

What about multiplication in the square case, with all ranks allowed? For phased partial permutations ordinary multiplication descends to $X/\mathbb T$. On the half-liberated side $\Delta(x_{ij})=\sum_k x_{ik}\otimes x_{kj}$ preserves the relations, the squares forming the product of the $2$ submagic matrices in separate factors. On $x_{ij}x_{kl}$ we obtain exactly the function $(Z,W)\to(ZW)_{ij}(\bar Z\bar W)_{kl}$, as desired.

For general partial isometries the composition in \cite{tas} restricts the intermediate space to the intersection of the first range and the second domain. In dimension at least $2$ this operation is discontinuous in the matrix topology, even projectively. Indeed the partial identities of distinct lines compose to zero. As one line tends to the other, the limiting pair composes to a rank one projection. Thus this composition does not give a coproduct on continuous functions.

\medskip
\noindent\textbf{The 2 unitary half-liberations.}
Here the choice of relations matters. Following Section 6 of \cite{tas}, we write $U^*$ for the relations $xy^*z=zy^*x$ on entries, and $U^{**}$ for $xyz=zyx$ on entries and their adjoints. See Bhowmick, D'Andrea and D\k{a}browski \cite{bdd} and Bichon and Dubois-Violette \cite{bdu}. Add the respective relations to the complex rank equations of Section 9, keeping both traces.

\begin{prop}\label{unitaryhalfrect}
For $U^{**}$ the resulting algebra presents the product orbit at every rank $1\leq L\leq\min(M,N)$. For $U^*$ this holds exactly at $L=\min(M,N)$.
\end{prop}

\begin{proof}
In both cases the orbit satisfies the indicated relations, by expanding in the $2$ tensor factors. For $U^{**}$ form the column $t$ of all $x_a=T_{ij}$ followed by all $x_a^*$. The preceding proof applies with $Y=tt^*$ and $\kappa=2L$. At a character we get a vector $(z,w)$ giving this rank one matrix. The $2$ trace conditions give $\|z\|^2=\|w\|^2=L$. Multiplying the partial isometry equations for $T,\bar T$ on the right by each $t_b^*$ and evaluating gives $ZZ^*Z=Z$ and $WW^*W=W$. Thus the faithful family now reads
\[
 x_a\to\begin{pmatrix}0&z_a\\ \bar w_a&0\end{pmatrix},
 \qquad Z,W\in U_{MN}^L.
\]
Indeed these matrices satisfy all the relations, and again the upper left corners give all characters of the even algebra. Write $Z=UJV^*$ and $W=U'J(V')^*$. Use the same model for the group matrices with pairs $(U,U')$ and $(V,V')$. On the span of $e_1\otimes e_2,e_2\otimes e_1$ we get exactly the displayed matrices.

For $U^*$ and $L<\min(M,N)$ take the complex example of Theorem~\ref{rectbare}, appending $v1_{L-1}$ and padding by zeroes. Indeed all entries now have the form $vd$ for commuting projections $d$, so $xy^*z=zy^*x$. The entries of $TT^*$ and $T^*T$ still fail to commute across the $2$ matrices, ruling out the orbit.

For the converse take $L=N$, so $T^*T=1$. We use the idea of complexification from \cite{bbcomplex}, where our $U^*$ is denoted by $U^\times$. The entries of $D=(x_a^*x_b)_{ab}$ commute, by $x_a^*x_bx_c^*x_d=x_a^*x_dx_c^*x_b=x_c^*x_dx_a^*x_b$. We have $D\geq0$, $D^2=ND$ and $Tr(D)=N$. Thus at a character of $C^*(D_{ab})$ we have $D_{ab}=\bar g_a g_b$. Since $T^*T=1$, the matrix $G$ of the $g_a$ is an ordinary orthonormal frame. Conversely every such frame occurs, by scalar evaluation.

Every frame extends to a unitary. Thus $C^*(D_{ab})$ embeds in $C(U_M)$ by $D_{ab}\to g_a^*g_b$, with $g_a$ the entries of the first $N$ columns of the coordinate matrix $U$. We can represent the universal algebra faithfully together with $C(U_M)$ so that these common elements agree. Indeed start with a faithful representation of the former and extend its restriction to the common algebra to a representation of the latter on a larger space, by extending cyclic vector states as in Section 6. On the orthogonal complement extend back in the same way, alternating indefinitely. The direct sums on the resulting Hilbert space agree on the common algebra.

We now have $x_a^*x_b=g_a^*g_b$. Put $v=N^{-1}\sum_a x_ag_a^*$. Then $vg_b=x_b$ and $x_b^*v=g_b^*$ by summation, so $v^*v=vv^*=1$. Hence $vU$ is biunitary, satisfies $xy^*z=zy^*x$ and has first $N$ columns $T$. Taking the other group matrix equal to the identity proves factorization through the orbit. For $L=M$ apply the same argument to $T^*$.
\end{proof}

\medskip
\noindent\textbf{A common integration formula.}
We finish by returning to arbitrary easy matrices $a,b$. The next formula from \cite{liber} can be used without choosing defining relations for the orbit. It includes the nonnormal example above. Write $e'$ for the word obtained from $e=(e_1,\ldots,e_k)$ by switching $1$ and $*$ in place. Use $W_M,W_N$ for the Weingarten matrices for $a$ at $e$ and $b$ at $e'$, respectively, taking the Moore-Penrose inverse of the Gram matrix if necessary.

\begin{thm}\label{rectmom}
For the orbit of $J$ we have
\[
 h(T_{i_1j_1}^{e_1}\ldots T_{i_kj_k}^{e_k})=
 \sum_{\pi\sigma\tau\nu}
 \delta_\pi(i)\delta_\tau(j) L^{|\sigma\vee\nu|}
 W_M(\pi,\sigma)W_N(\tau,\nu),
\]
where the first $2$ partitions belong to the family for $a$ at $e$ and the last $2$ to the family for $b$ at $e'$. In particular, if $E$ consists of $K$ sites in distinct rows and columns, the corresponding moment of $\chi_E=\sum_{(i,j)\in E}T_{ij}$ is
\[
 \sum_{\pi\sigma\tau\nu}
 K^{|\pi\vee\tau|} L^{|\sigma\vee\nu|}
 W_M(\pi,\sigma)W_N(\tau,\nu),
\]
with both joins taken among all partitions.
\end{thm}

\begin{proof}
The product Haar state gives the sum over $r\in\{1,\ldots,L\}^k$ of
\[
 h_M(a_{i_1r_1}^{e_1}\ldots a_{i_kr_k}^{e_k})\,
 h_N(b_{j_1r_1}^{e'_1}\ldots b_{j_kr_k}^{e'_k}).
\]
On using the Weingarten formula twice, the summation over $r$ gives $\sum_r\delta_\sigma(r)\delta_\nu(r)=L^{|\sigma\vee\nu|}$. For the second assertion label the sites by $1,\ldots,K$. Equality of labels is equivalent both to equality of rows and to equality of columns, so the outside summation gives the other join in exactly the same way.
\end{proof}

For $O,U$ and the reflection series with $s\geq2$, the word $(1,*)$ has only one admissible partition, giving $h(\chi_E\chi_E^*)=KL/(MN)$. For permutations the same number is the first moment.

In fact the whole $*$-law is symmetric in the rank $L$ and the number $K$ of marked sites. In Theorem~\ref{rectmom} exchange $\pi$ with $\sigma$ and $\tau$ with $\nu$, using the symmetry of both Weingarten matrices.

For ordinary partial permutations this gives the symmetry observed after Theorem 1.6 in \cite{tas}. Take independent uniform permutations $\sigma,\tau\in S_N$ and place rooks at $(\sigma(r),\tau(r))$ for $r\leq L$. The placement is uniform, and the number of fixed points up to $K$ is
\[
 \#\{(r,i)\mid r\leq L,\ i\leq K,\ \sigma(r)=\tau(r)=i\}.
\]
Inverting both permutations preserves their joint law and turns the condition into $\sigma^{-1}(i)=\tau^{-1}(i)=r$, exchanging $K$ and $L$.

\section{Sums of coordinates and limit laws}\label{sec:limits}

With $K$ marked sites in distinct rows and columns the parameter $t=KL/(MN)$ of Section 10 gives the expected number of hits for permutations and the variance for orthogonal matrices. For proportional growth we obtain Poisson and Gaussian limits respectively.

What happens with more general linear combinations, as asked at the end of \cite{liber}? Can we mark a whole square in the corner of a matrix? Does the answer change if we move this square, or divide it into several pieces? For permutations we will see how much weight can accumulate in a single row or column. For orthogonal and unitary matrices we will compare a rectangle with a matching of the same size.

All limits below concern joint $*$-moments. The categories are fixed as the dimensions grow. For a word $e=(e_1,\ldots,e_k)$ of exponents $1,*$, let $e'$ be obtained by switching the exponents in place. For a family of complex matrices $A_t$ of the same size, a choice of indices $t_1,\ldots,t_k$ and a block $V\subset\{1,\ldots,k\}$, put
\[
 A[V]=\sum_{ij}\prod_{r\in V} A_{t_r}(i,j)^{e_r}.
\]
Thus for indicator matrices this counts the sites common to the sets indexed by $V$. Put $A(i,j)=\max_t|A_t(i,j)|$, with the maximum taken over a fixed finite family. We use $S_A,C_A,R_A$ for the total sum, largest column sum and largest row sum of $A$, respectively, increasing each of these numbers to $1$ if necessary. We assume uniformly bounded entries except where we impose Hilbert-Schmidt bounds instead. Implicit constants in moment estimates may depend on the indicated bounds and on the length of the word.

\medskip
\noindent\textbf{A counting rule.}
The elementary observation behind the computation is that a row index can be chosen much more economically once we know a column index. Given partitions $\pi,\tau$ of the $k$ positions, put
\[
 F_A(\pi,\tau)=
 \sum_{ij}\delta_\pi(i)\delta_\tau(j)
 \prod_{r=1}^k A_{t_r}(i_r,j_r)^{e_r}.
\]
Here $i,j$ are multi-indices. All joins in what follows are taken in the lattice of all partitions, even for free quantum groups.

\begin{lem}\label{lem:count}
With $j_0=|\pi\vee\tau|$, we have
\[
 |F_A(\pi,\tau)|\leq {\rm const.}\,
 S_A^{j_0}C_A^{|\pi|-j_0}R_A^{|\tau|-j_0},
 \qquad F_A(\pi,\pi)=\prod_{V\in\pi}A[V].
\]
For indicator matrices the constant can be taken equal to $1$.
\end{lem}
\begin{proof}
Draw a vertex for each block of $\pi$ on the left and for each block of $\tau$ on the right. For every $r$ join the $2$ blocks containing $r$. We have $j_0$ connected components. Here is the picture for $\pi=12|34|56$ and $\tau=1|234|56$, writing the elements in a block next to each other.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small}]
\node[FirstInk] at (0,1.08) {Rows};
\node[SecondInk] at (3.4,1.08) {Columns};
\foreach \x/\y/\n/\lab/\clr in {0/0.43/a/12/FirstInk,0/-0.78/b/34/FirstInk,3.4/0.43/d/1/SecondInk,3.4/-0.78/f/234/SecondInk,5.25/-0.17/c/56/FirstInk,8.65/-0.17/g/56/SecondInk}{
 \node[draw=\clr,fill=\clr!6,rounded corners=2pt,minimum width=9mm,minimum height=6mm] (\n) at (\x,\y) {$\lab$};}
\draw[FirstInk,thick] (a)--node[above]{$1$}(d);
\draw[FirstInk,thick] (a)--node[above]{$2$}(f);
\draw[FirstInk,thick] (b) to[bend left=12] node[above,pos=.34]{$3$}(f);
\draw[SecondInk,dashed] (b) to[bend right=12] node[below]{$4$}(f);
\draw[FirstInk,thick] (c) to[bend left=12] node[above]{$5$}(g);
\draw[SecondInk,dashed] (c) to[bend right=12] node[below]{$6$}(g);
\end{tikzpicture}
\end{center}
In each component keep a spanning tree, bounding the factors on the discarded edges by the uniform bound. In the picture these discarded edges are dashed. Leave one edge of the tree to the end and sum successively over leaves. Removing a row vertex costs at most $C_A$, and removing a column vertex costs at most $R_A$. The last edge costs at most $S_A$. In the picture we get a bound by a constant times $S_A^2 C_A R_A$.

When $\pi=\tau$, every component consists of $2$ vertices joined by all the edges of a single block. The choices in distinct components are independent summations, with no requirement that their labels be different. This gives the equality.
\end{proof}

We will also need to know how fast a nondiagonal entry of the Weingarten matrix tends to zero. For the classical and free pairing calculations see Collins and \'Sniady \cite{csn} and the formulas of \cite{bc}. The estimate for arbitrary sets of partitions is \cite{bcsdef}. We include a proof which uses the distance between the spaces of block-constant vectors.

\begin{lem}\label{lem:decay}
For $n$ sufficiently large, the inverse of the Gram matrix $(n^{|\pi\vee\sigma|})_{\pi\sigma}$ satisfies
\[
 W_n(\pi,\sigma)=O(n^{-|\pi|-|\sigma|+|\pi\vee\sigma|}),
 \qquad W_n(\pi,\pi)=n^{-|\pi|}(1+O(n^{-1})).
\]
The bounds are uniform over the partitions of a fixed word.
\end{lem}
\begin{proof}
The quantity $d(\pi,\sigma)=|\pi|+|\sigma|-2|\pi\vee\sigma|$ satisfies the triangle inequality. Indeed the space of vectors constant on each block of $\pi$ has dimension $|\pi|$, and its intersection with the analogous space for $\sigma$ has dimension $|\pi\vee\sigma|$. The triangle inequality follows by adding the codimensions of $2$ intersections inside the intermediate space.

Divide the $\pi$-th row and column of the Gram matrix by $n^{|\pi|/2}$ for each $\pi$. The result is $1+E$, with zero diagonal for $E$ and other entries $n^{-d(\pi,\sigma)/2}$. In the geometric series for the inverse, every path of length $s$ from $\pi$ to $\sigma$ costs at most
\[
 n^{-\max(s,d(\pi,\sigma))/2}.
\]
There are at most $c^s$ such paths, with $c$ fixed. Sum first up to length $d(\pi,\sigma)$ and then use the geometric bound for the tail. On the diagonal the first correction has length at least $2$. Restoring the row and column factors gives the claim.
\end{proof}

\medskip
\noindent\textbf{One matrix.}
Let $u$ be the fundamental matrix of an easy group or quantum group of size $N$. With $N\times N$ coefficient matrices, form
\[
 Y_t=\sum_{ij}A_t(i,j)u_{ij}.
\]
When $A_t$ is the indicator of $J_t\times I$, we have $Y_t=\sqrt{|I|}\sum_{i\in J_t}x_i$ on the affine space based at the normalized indicator of $I$. Thus scaling the sets gives a way of varying both the base point and the observable.

\begin{prop}\label{prop:onewindow}
Assume $S_A=O(N)$ and $\max(C_A,R_A)=o(N)$. Then
\[
 h(Y_{t_1}^{e_1}\ldots Y_{t_k}^{e_k})
 =\sum_{\pi\in D(e)}\prod_{V\in\pi}\frac{A[V]}{N}+o(1).
\]
If instead $S_A/N\to\infty$ and every admissible partition has all blocks of size at least $2$, the moments of $Y_t/\sqrt{S_A/N}$ are given up to $o(1)$ by the sum over admissible pairings, with block factors $A[V]/S_A$.
\end{prop}
\begin{proof}
The exact formula is the sum of $F_A(\pi,\tau)W_N(\pi,\tau)$ over $\pi,\tau\in D(e)$. Put $j_0=|\pi\vee\tau|$. By the $2$ lemmas the summand is bounded in absolute value by a constant times
\[
 \left(\frac{S_A}{N}\right)^{j_0}
 \left(\frac{C_A}{N}\right)^{|\pi|-j_0}
 \left(\frac{R_A}{N}\right)^{|\tau|-j_0}.
\]
In the first case only $\pi=\tau$ can contribute to the limit. In the second case the last $2$ ratios are bounded, and we must divide by $(S_A/N)^{k/2}$. Since $j_0\leq k/2$, equality is necessary, forcing $\pi=\tau$ to be a pairing. In both cases the diagonal formulas of the lemmas finish the computation.
\end{proof}

For a rectangle of sides $r,s$ with $r,s\to\infty$ and $rs/N\to t<\infty$, the limiting moment is therefore $\sum_{\pi\in D(e)}t^{|\pi|}$. In the case of $S_N^+$ this is the free Poisson limit of the free hypergeometric laws of \cite{hyper}. In contrast, take $s=1$ and $r/N\to t\in(0,1)$. A partial column sum is a projection of mean $r/N$, both for $S_N$ and for $S_N^+$. Its second moment tends to $t$, whereas the partition formula would give $t+t^2$. The product $rs/N$ alone does not determine the answer.

Consider now the classical and free reflection groups. In the dense regime $rs/N\to\infty$, after division by $\sqrt{rs/N}$, only the pairs survive. Signs give the Gaussian and semicircular laws. Uniform phases of order $s_0\geq 3$ give the complex Gaussian and circular laws, since a pair must have opposite colors. At the other extreme $rs/N\to0$, variance normalization can destroy convergence in moments. For example $\sqrt N u_{11}$ on the classical signed permutation group has second moment $1$ and fourth moment $N$.

\smallskip
\noindent\textbf{Arbitrary weights for pairings.}
For $O_N,O_N^+,U_N,U_N^+$ a simple quadratic condition suffices. We can drop all the previous bounds on the coefficients and assume only $Tr(A_t A_t^*)=O(N)$ for each $t$. We then have
\[
 h(Y_{t_1}^{e_1}\ldots Y_{t_k}^{e_k})
 =\sum_{\pi\in D(e)}\prod_{V\in\pi}\frac{A[V]}{N}+O(N^{-1}).
\]
In particular take a single matrix $A_1$ with $Tr(A_1 A_1^*)=N$, real in the orthogonal cases. Every allowed pair has weight $1$. Thus we obtain the standard Gaussian, semicircular, complex Gaussian and circular laws, respectively, even if all the weight is on one entry. With complex coefficients in the orthogonal cases the displayed formula still applies, but a pair of unstarred letters has weight $N^{-1}\sum_{ij}A_1(i,j)^2$, which need not be $1$.

Indeed odd moments vanish. For $k=2m$ every vertex in the graph of Lemma~\ref{lem:count} has degree $2$. Each connected component is a cycle, possibly a double edge. Its contribution is a trace of a product, obtained by following the cycle and summing each index shared by consecutive edges. Going from a row to a column we use $A_{t_r}$ or $\bar A_{t_r}$ according to the exponent, and in the other direction we take the transpose of that matrix. By Cauchy-Schwarz for the trace and submultiplicativity of the Hilbert-Schmidt norm we obtain
\[
 |F_A(\pi,\tau)|\leq
 \prod_{r=1}^{2m}Tr(A_{t_r} A_{t_r}^*)^{1/2}=O(N^m).
\]
For distinct pairings $|\pi\vee\tau|\leq m-1$, so that $W_N(\pi,\tau)=O(N^{-m-1})$ by Lemma~\ref{lem:decay}. The diagonal terms give the stated formula with the same error bound.

For the classical groups see D'Aristotile, Diaconis and Newman \cite{ddn} for the Gaussian limit and Collins and Stolz \cite{colstolz} for joint limits. Meckes \cite{meckes} obtains bounds of order $1/N$ in total variation for the real orthogonal statistic and for each real projection of the unitary statistic.

\medskip
\noindent\textbf{Products of 2 matrices.}
We now use $2$ families $A_t,B_t$ of rectangular complex matrices of size $M\times N$. Let $a,b$ be the fundamental matrices of easy quantum groups of sizes $M,N$, with respective partition sets $D_a,D_b$. In the tensor product with state $h=h_a\otimes h_b$, put
\[
 Z_t=\sum_{ijpq} A_t(i,j)B_t(p,q)\,a_{ip}\otimes b_{jq}^*,
 \qquad D_0(e)=D_a(e)\cap D_b(e').
\]
The meaning of the $2$ coefficient matrices is quite different. Up to normalization, $B_t$ is the vector whose orbit we take, and $A_t$ specifies a linear function on this orbit. We can keep the vector fixed, or compare several orbits under the same action. In particular $B_t(p,q)=1_{p=q\leq L}$ gives the rank $L$ example.

Exchanging $A_t$ and $B_t$ for all $t$ preserves the joint $*$-law of the $Z_t$ in every dimension. Indeed at each word of exponents the moments of $a$ form the Haar projection onto a space spanned by real partition tensors. This projection is real symmetric, so $a$ and $a^t$ have the same joint $*$-moments. Likewise for $b$. Transposing both matrices exchanges the weights without reversing any products. This explains again the symmetry between $K$ and $L$.

For the next result the entries of all coefficient matrices are again uniformly bounded and $M,N\to\infty$ independently. Introduce the parameters
\[
 \lambda=\frac{S_A S_B}{MN},\qquad
 \eta=\max\left(\frac{C_A C_B}{M},\frac{R_A R_B}{N}\right).
\]
For sets, $\lambda$ compares the product of their sizes with the area of the matrix. The parameter $\eta$ makes the same comparison inside individual columns and rows.

\begin{thm}\label{thm:weighted}
Suppose $\lambda=O(1)$ and $\eta=o(1)$. Then
\[
 h(Z_{t_1}^{e_1}\ldots Z_{t_k}^{e_k})
 =\sum_{\pi\in D_0(e)}\prod_{V\in\pi}\frac{A[V]B[V]}{MN}
 +O\left(\eta+\frac1M+\frac1N\right).
\]
In particular there is joint convergence in $*$-moments whenever the block factors converge. If $\lambda\to\infty$, $\eta=O(1)$ and neither category allows singleton blocks, the moments of $Z_t/\sqrt{\lambda}$ are given up to $o(1)$ by the sum over pairings in $D_0(e)$ with block factors $A[V]B[V]/(S_A S_B)$.
\end{thm}
\begin{proof}
Apply the Weingarten formula in each factor. The exact moment is
\[
 \sum_{\substack{\pi,\sigma\in D_a(e)\\ \tau,\nu\in D_b(e')}}
 F_A(\pi,\tau)F_B(\sigma,\nu)
 W_M(\pi,\sigma)W_N(\tau,\nu).
\]
In particular, no reversal is involved in $e'$. In the second factor we multiply the entries $b_{jq}^*$ or $b_{jq}$ in the original order.

We give the counting detail, since discarding nondiagonal terms before doing the summations can give a wrong limit. Write
\[
 j=|\pi\vee\tau|,\qquad l=|\sigma\vee\nu|,\qquad
 m=|\pi\vee\sigma|,\qquad n=|\tau\vee\nu|.
\]
By symmetry of this sum in $A,B$ we may estimate a term with $j\geq l$. Write $\delta=j-l$ and put
\[
 \begin{array}{lll}
 x=|\pi|-j,&p=|\pi|-m,&p'=|\sigma|-m,\\
 y=|\tau|-j,&q=|\tau|-n,&q'=|\nu|-n.
 \end{array}
\]
These integers count mergers of blocks. In particular $\delta\leq p+q$. Indeed, to pass from $\pi\vee\tau$ to the join of all $4$ partitions we can perform the $p$ mergers taking $\pi$ to $\pi\vee\sigma$ and the $q$ mergers taking $\tau$ to $\tau\vee\nu$. Some may already be redundant, and the final join has at most $l$ blocks.

The bound of Lemma~\ref{lem:count} for the first factor is a constant times $S_A^j C_A^x R_A^y$. For the second factor the exponents of $C_B,R_B$ are
\[
 |\sigma|-l=x+\delta-p+p',\qquad
 |\nu|-l=y+\delta-q+q'.
\]
The Weingarten factors contribute at most a constant times $M^{-j-x-p'}N^{-j-y-q'}$. Multiplication now gives the bound, up to the same convention on constants,
\[
 \lambda^l
 \left(\frac{C_A C_B}{M}\right)^x
 \left(\frac{R_A R_B}{N}\right)^y
 \left(\frac{C_B}{M}\right)^{p'}
 \left(\frac{R_B}{N}\right)^{q'}
 \left(\frac{S_A}{MN}\right)^\delta
 C_B^{\delta-p}R_B^{\delta-q}.
\]
Since $p+q\geq\delta$ and $C_B,R_B\geq1$, the last $2$ powers together are at most $\max(C_B,R_B)^\delta$. Using $S_A\leq N C_A$ and $S_A\leq M R_A$ we obtain the simple bound
\[
 {\rm const.}\,\lambda^l\eta^{x+y+p'+q'+\delta}.
\]
If the exponent vanishes, $\pi=\tau$, both $\sigma,\nu$ are coarser than $\pi$, and $l=j$. Hence all $4$ partitions coincide. For these terms use the diagonal formulas of the lemmas. Every other term is $O(\eta)$ in the first regime, as desired.

In the second regime divide by $\lambda^{k/2}$. We have $l\leq j\leq k/2$, so only $l=j=k/2$ needs attention. In this case $\pi=\tau$ and $\sigma=\nu$ are pairings. Their contribution after normalization is bounded by a constant times $M^{m-k/2}N^{n-k/2}$ by Lemma~\ref{lem:decay} and the exact diagonal formula for $F_A,F_B$. Hence the pairings must coincide, giving the second assertion.
\end{proof}

We can now return to ordinary sets of marked entries. If $B$ is the rank $L$ diagonal matrix and the $A_t$ are indicators of sets $E_t$, put $E=\bigcup_t E_t$. The conditions in the first part of the theorem read
\[
 |E|L=O(MN),\qquad
 \max_j\#\{i\mid (i,j)\in E\}=o(M),\qquad
 \max_i\#\{j\mid (i,j)\in E\}=o(N)
\]
for a nonempty union. The factor of a block $V$ is
\[
 \frac{L}{MN}\left|\bigcap_{r\in V}E_{t_r}\right|.
\]
For example, let $M=N=n^4$, $L=n^2$. Take $2$ squares of side $n^3$ displaced horizontally by $[c n^3]$, with $0\leq c\leq 1$. Each has parameter $1$, and the common part has limiting parameter $1-c$. In the free permutation case, splitting into the common part and the $2$ differences gives $3$ freely independent free Poisson variables of rates $1-c,c,c$. Indeed a block meeting distinct pieces has weight zero, which says exactly that the mixed free cumulants vanish. The original sums have the common variable as a summand. Here is the picture, with the limiting parameters written inside the pieces.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[FirstInk!15] (0,0) rectangle (1.3,2.4);
\fill[ThirdInk!14] (1.3,0) rectangle (2.4,2.4);
\fill[SecondInk!13] (2.4,0) rectangle (3.7,2.4);
\draw[FirstInk,thick] (0,0) rectangle (2.4,2.4);
\draw[SecondInk,thick] (1.3,0) rectangle (3.7,2.4);
\node[FirstInk] at (.65,1.2) {$c$};
\node[ThirdInk] at (1.85,1.2) {$1-c$};
\node[SecondInk] at (3.05,1.2) {$c$};
\draw[FirstInk,|<->|] (0,2.65)--node[above]{$X$}(2.4,2.65);
\draw[SecondInk,|<->|] (1.3,-.25)--node[below]{$Y$}(3.7,-.25);
\end{tikzpicture}
\end{center}
In particular, if we denote the original sums by $X,Y$, we get
\[
 \lim h(XY)=1+(1-c).
\]
This example has $n^3$ marked entries on each occupied row of one square. The disjointness condition in \cite{liber} would allow only one.

For a single set satisfying the row and column conditions above, with $|E|L/(MN)\to t$, we obtain the following table by using the same family on the $2$ sides. For the last line write $\mu_s$ for the uniform measure on the $s$-th roots of unity, with $\mu_\infty$ the uniform measure on the circle. The charge of a block is the number of $1$'s minus the number of $*$'s in it. Divisibility by $\infty$ means vanishing.
\begin{center}
\small
\begin{tabular}{|l|l|l|l|}
\hline
\textcolor{FirstInk}{Family}&\textcolor{FirstInk}{Allowed blocks}&\textcolor{FirstInk}{Classical law}&\textcolor{SecondInk}{Free law}\\\hline
$O$ & pairs & Gaussian & semicircular\\\hline
$U$ & opposite pairs & complex Gaussian & circular\\\hline
$B$ & singletons and pairs & shifted Gaussian & shifted semicircular\\\hline
$S$ & all & Poisson & free Poisson\\\hline
$H^s$ & charge in $s\mathbb Z$ & compound Poisson & free compound Poisson\\\hline
\end{tabular}
\end{center}
For $O,U$ we have $h(XX^*)=t$ in the limit. For $B$ the singletons give mean $t$ and the pairs give variance $t$. The Poisson rows have rate $t$, the last one with jump distribution $\mu_s$. Indeed the block factor there, including its admissibility, is
\[
 t\int_{\mathbb T}\prod_{r\in V}z^{e_r}\,d\mu_s(z).
\]
Summing products of these factors over all partitions gives the classical moment formula. Restricting to noncrossing partitions gives its free counterpart. This proves the table. In particular for $M=N$, $K/N\to s_0$ and $L/N\to t_0$, the sum of the first $K$ diagonal entries has the limiting laws of \cite{tas} with parameter $s_0t_0$. For rectangular matrices and arbitrary matchings see \cite{liber}.

For real laws this is the Bercovici-Pata correspondence \cite{bpa}, as in the character computations in \cite{bs}. For complex laws we have given the precise assertion in terms of mixed cumulants. The free variable need not be normal. Also, for a general partition category one has to check whether admissibility can be tested block by block before reading off cumulants in this way.

\medskip
\noindent\textbf{A fourth moment test.}
For the orthogonal and unitary groups we can go further. The restriction on the row and column sums can be replaced by an exact condition in terms of singular values. Take one pair of nonzero matrices $A,B$ of size $M\times N$ and divide each by its Hilbert-Schmidt norm, so that
\[
 Tr(AA^*)=Tr(BB^*)=1.
\]
Thus we use arbitrary weights up to the normalization. With $Z$ defined as above using these matrices, put
\[
 Y=\sqrt{MN}\,Z,\qquad
 q_A=Tr((AA^*)^2),\qquad q_B=Tr((BB^*)^2).
\]
Each $q$ is the sum of the fourth powers of the corresponding singular values. It lies between $0$ and $1$, with $1$ attained precisely for rank one.

The fourth moment theorems of Nualart and Peccati \cite{npecc}
for Wiener chaos and of Kemp, Nourdin, Peccati and Speicher \cite{knps} for Wigner chaos suggest a question here. For our bilinear function of $2$ matrices with the product Haar state, can a single moment detect convergence to the expected law?

\begin{thm}\label{thm:fourth}
Use the same family on both sides, among $O,O^+,U,U^+$, with real weights in the orthogonal cases. As $M,N\to\infty$, the variable $Y$ converges in $*$-moments to the standard Gaussian, semicircular, complex Gaussian or circular variable, respectively, if and only if $q_A q_B\to0$. More precisely,
\[
 h(YY^*YY^*)=
 \begin{cases}
  3+6q_A q_B+O(1/M+1/N)&\text{for } O,\\
  2+2q_A q_B+O(1/M+1/N)&\text{for } O^+, U, U^+ .
 \end{cases}
\]
Thus convergence of this one moment to its prescribed value suffices.
\end{thm}
\begin{proof}
Odd moments vanish. In degree $2m$ every partition in the formula for $Z$ is a pairing. In the graph for $F_A(\pi,\tau)$ every vertex has degree $2$. We obtain disjoint cycles, a double edge counting as a cycle of length $2$. In the unitary case the colors alternate along each cycle, since both $\pi$ and $\tau$ match opposite colors. In the orthogonal case the matrices are real. Hence in both cases
\[
 F_A(\pi,\tau)=
 \prod_{V\in\pi\vee\tau}Tr((AA^*)^{|V|/2}).
\]
Indeed, numbering the row vertices around one cycle by $i_1,\ldots,i_s$, the sum over the column vertex between $i_r$ and $i_{r+1}$ gives $(AA^*)_{i_r i_{r+1}}$ upon choosing the direction of traversal. Closing the cycle gives the trace. The same formula holds for $B$.

Every trace is at most $1$, and the normalizing factor $(MN)^m$ cancels the leading powers in the $2$ inverse Gram matrices. After this cancellation Lemma~\ref{lem:decay} gives an error of order $1/M$ or $1/N$ on replacing each matrix by the identity. Thus the moment is
\[
 \sum_{\pi,\tau\in D(e)}
 \prod_{V\in\pi\vee\tau}
 Tr((AA^*)^{|V|/2})Tr((BB^*)^{|V|/2})+O(1/M+1/N).
\]
Here the partition set is unchanged by switching all colors. Equal pairings give $1$ each. Unequal pairings produce at least one cycle of length $4$ or more, and the product is then at most $q_A q_B$. This proves sufficiency by the usual pairing formulas.

For $e=(1,*,1,*)$ there are $3$ pairings in the classical real case, and $2$ in each of the other cases. Any $2$ distinct pairings give a single cycle of length $4$. Counting ordered choices gives the announced fourth moment and proves necessity.
\end{proof}

For the rank $L$ partial isometries, the normalized diagonal matrix $B$ has $q_B=1/L$. Thus $L\to\infty$ works for every sequence of linear functions, even a single entry. For fixed $L$ we can compare $2$ patterns of $K$ entries. A matching gives $q_A=1/K$, while a full rectangular block has rank one and gives $q_A=1$. In particular, at fixed rank the sum over a rectangle fails the fourth moment test for all $4$ families, however large the rectangle.

Here are $2$ choices of $4$ entries in the same matrix. The coefficient is $1/2$ at each marked site, so that $Tr(AA^*)=1$ in both cases.
\begin{center}
\begin{tikzpicture}[x=.55cm,y=.55cm,thick]
\foreach \i in {0,...,3} {
 \fill[FirstInk!15] (\i,3-\i) rectangle (\i+1,4-\i);
 \fill[FirstInk] (\i+.5,3.5-\i) circle (2.7pt);}
\fill[SecondInk!12] (11,1) rectangle (13,3);
\foreach \x in {11,12}\foreach \y in {1,2}
 \fill[SecondInk] (\x+.5,\y+.5) circle (2.7pt);
\foreach \x in {0,10}{
 \draw[thin,gray!70] (\x,0) grid[step=.55cm] (\x+4,4);
 \draw[black!75] (\x,0) rectangle (\x+4,4);}
\node[FirstInk] at (2,-.77) {$q_A=1/4$};
\node[SecondInk] at (12,-.77) {$q_A=1$};
\end{tikzpicture}
\end{center}
On the left the $4$ singular values are $1/2$. On the right the 2 nonzero rows coincide, so there is only one nonzero singular value, equal to $1$. This explains why making a rectangle larger cannot have the same effect as adding disjoint entries.

\medskip
\noindent\textbf{More factors.}
We finish with the product construction of \cite{weig}. For a fixed number $d$ of easy matrices of sizes $N_a$ tending to infinity, consider the diagonal sum
\[
 Z=\sum_{i\leq K}\sum_{j\leq L}
 u^{(1)}_{ij}\otimes\ldots\otimes u^{(d)}_{ij},
 \qquad 1\leq K,L\leq n=\min_a N_a.
\]
This is $\sqrt L$ times the sum of the corresponding normalized orbit coordinates. Our $K,L$ are denoted by $T,M$ in \cite{weig}. For $d\geq3$ the parameter $KL/\prod_a N_a$ necessarily tends to zero. In fact every fixed moment of positive degree tends to zero. To see this, expand as before, with row and column partitions $\pi_a,\sigma_a$ in each factor. Put $J=|\bigvee_a\pi_a|$, $Q=|\bigvee_a\sigma_a|$. The index sums give $K^J L^Q$, and the $a$-th inverse Gram entry is $O(N_a^{-\max(J,Q)})$. Thus each term is
\[
 O\left(n^{J+Q-d\max(J,Q)}\right)=O(n^{2-d}).
\]
This explains why the most interesting unscaled examples of this diagonal construction already occur with $1$ and $2$ factors.

With pairings only, one can see a further distinction by rescaling. Take all $d$ groups orthogonal, classical or free, and put $Y=Z/\sqrt{KL/\prod_a N_a}$. In degree $2m$ every partition then has $m$ blocks. A nondiagonal inverse Gram entry gains a factor $O(1/N_a)$, since $K^{J-m}L^{Q-m}\leq1$. For the remaining terms $\pi_a=\sigma_a$ for every $a$, and the weight is $(KL)^{J-m}$ up to $O(1/n)$. If $KL\to\infty$, the surviving pairings must therefore agree in all factors. We recover the common partition formula of \cite{weig}, giving Gaussian moments when all factors are classical and semicircular moments as soon as one factor is free.

For $d\geq2$ this growth condition is also necessary for these limits. Indeed take $d_1$ classical and $d_2$ free factors, and let $c=3$ if $d_2=0$ and $c=2$ otherwise. Among the $3^{d_1}2^{d_2}$ choices of pairings on $4$ points there are $c$ common choices. All other choices have a join with a single block. Hence
\[
 h(Y^4)=c+\frac{3^{d_1}2^{d_2}-c}{KL}+O(1/n).
\]
For instance, with $2$ classical factors and $K=L=1$ the fourth moment tends to $9$, as one would expect for the product of $2$ independent standard Gaussian variables.

\section{Twisted orbits and stabilizers}\label{sec:twisting}

We have kept one operation for the end. Take the first column of an orthogonal matrix, and replace the commutation of distinct coordinates by anticommutation. We obtain the twisted real sphere of \cite{sphere}. Now take the sum of all the columns, divided by $\sqrt N$, and perform the same operation on the group. The resulting coordinates commute, and the space is a cube. What happened between the first column and the sum of all the columns?

We will answer this question for arbitrary real vectors, and solve the stabilizer problem for complex vectors as well. There is a second surprise in the case of partial isometries. Here one can twist the coordinates and all their moments quite easily, even when the stabilizer quotient changes considerably.

\medskip
\noindent\textbf{The signs of rows and columns.}
The construction that we need is a finite instance of cocycle deformation, for which we refer to Neshveyev and Tuset \cite{ntwist}. We give the formulas, since the distinction between the signs coming from the rows and those coming from the columns will do most of the work.

Assume that $G\subset U_N^+$ contains the diagonal sign group $D=\{\pm1\}^N$. Its character group is $\Gamma=\mathbb Z_2^N$, with standard generators $e_i$. Left and right translation by $D$ give a double grading of $Pol(G)$, with
\[
  \deg u_{ij}=\deg u_{ij}^*=(e_i,e_j).
\]
Thus a word has 2 degrees, obtained by recording the multiplicities of its row and column indices modulo 2. In particular any relation is a sum of relations homogeneous in both degrees.

\begin{defn}
For $p,r\in\Gamma$ put $\sigma(p,r)=(-1)^{\sum_{i>j}p_i r_j}$. On the vector space $Pol(G)$ we set
\[
 a\cdot_\sigma b=\sigma(p,r)\sigma(q,s)ab,\qquad
 a^\#=\sigma(p,p)\sigma(q,q)a^*
\]
for $a,b$ of degrees $(p,q),(r,s)$ respectively, extending by linearity in the product and conjugate linearity in the involution.
\end{defn}

The generators keep their adjoints. To multiply several of them we read the list of row indices and the list of column indices separately. Every inversion in either list gives a minus sign. Equal indices give no sign.

\begin{prop}
These operations give the polynomial algebra of a compact matrix quantum group $G^\sigma$, with the same coproduct, counit and Haar functional as linear maps. For a word with indices $i,j$ and exponents $d_a\in\{1,*\}$ we have
\[
 h_{G^\sigma}\left(u_{i_1j_1}^{d_1}\ldots u_{i_kj_k}^{d_k}\right)
 =(-1)^{inv(i)+inv(j)}
 h_G\left(u_{i_1j_1}^{d_1}\ldots u_{i_kj_k}^{d_k}\right),
\]
where each product is taken in its own algebra and $inv$ counts strict inversions.
\end{prop}

\begin{proof}
Associativity follows by multiplicativity of $\sigma$ in each variable. The identity
\[
 \sigma(p+r,p+r)=\sigma(p,p)\sigma(r,r)\sigma(p,r)\sigma(r,p)
\]
gives the rule for the adjoint of a product. In the coproduct of $a$ the degrees of the 2 factors have the form $(p,t),(t,q)$. The signs from the middle indices therefore occur twice and disappear, both for products and for adjoints. The counit vanishes unless $p=q$. On every component of degree $(p,q)$ the antipode is given by
\[
 S^\sigma(a)=\sigma(p,p)\sigma(q,q)S(a).
\]
Indeed, in multiplying the 2 legs after applying $S^\sigma$ to the first, the sign left over is $\sigma(p,p)\sigma(p,q)$, equal to 1 when the counit can be nonzero. The other identity follows in the same way.

In each unitarity relation the summed index contributes no sign and the 2 outside indices contribute a sign equal to 1 when they coincide. Thus $u$ and its entrywise conjugate are still unitary, and the entries generate since every word changes by a sign. Finally $h$ is still invariant and
\[
 h(a^\#\cdot_\sigma a)=h(a^*a)
\]
even for inhomogeneous $a$, by orthogonality of different bidegrees under Haar integration. This gives a faithful positive Haar functional on the polynomial algebra. The generators act by contractions in its left regular representation, by unitarity. This realizes the compact matrix quantum group, and the moment formula follows by counting inversions.
\end{proof}

For $G=O_N,U_N$ we write $G^\sigma=\bar O_N,\bar U_N$, respectively. These are the twists from \cite{sphere,ng,bbc}. In either case the entries, with arbitrary choices of adjoints, anticommute in distinct positions of the same row or column and commute otherwise. In particular each entry is normal. These are presentations, together with the original unitarity and reality requirements. Indeed the relations are homogeneous, and twisting them a second time restores ordinary commutativity. Here and below a reality requirement applies only to the orthogonal case.

\medskip
\noindent\textbf{A frame of coordinate vectors.}
Take the first $r$ columns, with $1\leq r\leq N$. Denote by $B$ their polynomial $*$-algebra and by $A$ the polynomial quotient algebra for the subgroup fixing $e_1,\ldots,e_r$ individually. We use $e_i$ also for the ordinary basis vectors. There is a small difficulty in passing to the stabilizer. The relation $u_{11}=1$, for instance, equates terms having different degrees.

\begin{thm}\label{thm:twistframe}
If $D\subset G\subset U_N^+$, the frame algebras $B\subset A$ for $G$ and $G^\sigma$ are identical as pairs of vector spaces under the linear identification of their ambient polynomial algebras. The stabilizer for $G^\sigma$ is the twist of the stabilizer for $G$ by the signs on the last $N-r$ coordinates. In particular equality of the $2$ algebras is preserved in both directions.
\end{thm}

\begin{proof}
Every monomial in the chosen entries and their adjoints changes only by a sign. This proves the assertion for $B$.

For the other assertion first set to zero all the off-diagonal entries in the first $r$ rows and columns. These homogeneous relations define a block diagonal quantum subgroup. Hence the ideal that they generate is the same linear subspace before and after twisting. At this stage the matrix has the form
\[
 diag(t_1,\ldots,t_r,v).
\]
In a surviving word of degree $(p,q)$ we have $p_i=q_i$ for $i\leq r$, and the total parities of the remaining row and column indices agree. In the formula for $\cdot_\sigma$, the signs involving only indices $\leq r$ therefore cancel. Those involving one index on each side of the cut cancel too, since the larger index is always in the last block. The same applies to $\#$.

Thus only the signs of the last block remain. For this smaller grading each $t_i$ has degree zero, and we may now impose $t_i=1$. The resulting quotient map $\pi$ is the old one as a linear map, with twisted multiplication on both sides. Since
\[
 A=\{a\mid (id\otimes\pi)\Delta(a)=a\otimes 1\},
\]
the assertion for $A$ follows.
\end{proof}

There is no restriction in putting the chosen columns first. Changing the order used to count inversions multiplies the bicharacter by
\[
 \lambda(p+r)\lambda(p)\lambda(r),\qquad
 \lambda(p)=(-1)^{\sum_{\{i,j\}\in E}p_i p_j},
\]
where $E$ consists of the pairs whose order changed. Multiplication by $\lambda(p)\lambda(q)$ on degree $(p,q)$ gives an isomorphism of the 2 twists fixing the generators. The same frame conclusion holds for rows by the antipode, with the corresponding left quotient.

For $O_N,U_N$, classical transitivity on frames now gives equality for all these twisted frames. In particular the first column $z$ gives the twisted spheres, with
\[
 \sum_i z_i^* z_i=1,\qquad z_i z_i^*=z_i^*z_i,\qquad
 z_i^a z_j^b=-z_j^b z_i^a\quad(i\ne j,\ a,b\in\{1,*\}),
\]
and $z_i=z_i^*$ in the real case. To see completeness of these equations one can untwist the row degrees alone, since a repeated first column contributes no sign. This gives back the ordinary polynomial presentation of the sphere. The individual coordinates keep their laws, but the order matters for joint moments. For instance on the real twisted sphere, for $i\ne j$,
\[
 h(z_i z_j z_i z_j)=-h(z_i^2 z_j^2)=-\frac{1}{N(N+2)}.
\]

\medskip
\noindent\textbf{Changing the point.}
Let us now take a unit vector $\xi$ and form $z=u\xi$. In a product of the $z_i$ the column indices run over the support of $\xi$. We cannot take their sign outside the sum. Instead we will use the sign to separate columns having distinct weights.

\begin{lem}
For $G=\bar O_N,\bar U_N$, put $D_\xi=diag(|\xi_1|^2,\ldots,|\xi_N|^2)$. The entries of $Q=uD_\xi u^*$ belong to $B_\xi$, with
\[
 Q_{ij}=\frac{z_i z_j^*+(2\delta_{ij}-1)z_j^*z_i}{2}
\]
for all $i,j$.
\end{lem}

\begin{proof}
For $i=j$ the anticommutator removes all terms with distinct column indices, and keeps the diagonal terms twice by normality. For $i\ne j$ the commutator removes all terms with distinct column indices, since in this case they also have distinct row indices. The entries from the same column anticommute, giving again twice the required terms.
\end{proof}

The eigenvalues of $Q$ are prescribed in advance. We can therefore separate the different blocks by ordinary polynomial interpolation, including the block of weight zero when it occurs.

\begin{thm}\label{thm:twistpoint}
Let $G=\bar O_N$ with $\xi\in\mathbb R^N$, or $G=\bar U_N$ with $\xi\in\mathbb C^N$, and $\|\xi\|=1$. Then
\[
 B_\xi=A_\xi\quad\Longleftrightarrow\quad
 |\xi_i|\ne |\xi_j|\quad\text{whenever }i\ne j\text{ and }\xi_i\xi_j\ne0.
\]
More precisely, set $m_t=\#\{i:|\xi_i|^2=t\}$. Up to diagonal conjugation and reordering, the stabilizer is
\[
 H_\xi=\bar G_{m_0}\times\prod_{t>0,\ m_t>0} S_{m_t},
\]
where $\bar G_{m_0}$ denotes the corresponding twisted orthogonal or unitary group on the zero coordinates, omitted when $m_0=0$.
\end{thm}

\begin{proof}
Let $V$ be a diagonal matrix of signs in the real case, or phases in the complex case. The substitution $u\to VuV^*$ preserves the defining relations and coproduct, and $(VuV^*)V\xi=Vz$. Hence it transports the orbit and the stabilizer by the same change of basis. The same applies to a permutation matrix. Thus we can take $\xi_i\ge0$ and order the blocks as we please.

In the stabilizer quotient we have $z=\xi$, so the lemma gives $Q=D_\xi$. Hence $uD_\xi=D_\xi u$, and $u$ is block diagonal. In any block belonging to a positive weight, each row sums to 1. Taking the anticommutator of an entry $a$ with its row sum gives $2a=2a^2$. The normal idempotent $a$ is a projection. The projections in a common row or column sum to 1 by unitarity and so are orthogonal. Entries in different rows and columns commute. Thus the block is a permutation matrix with commuting projection entries. The block at zero is unrestricted apart from the twisted group relations. Different blocks commute, and conversely these block matrices satisfy all the relations and fix $\xi$. This proves the formula for $H_\xi$.

For each distinct weight $t$ let $E_t$ be the coordinate projection onto its block. We have
\[
 P_t=uE_tu^*=\prod_{s\ne t}\frac{Q-s1}{t-s},\qquad
 P_t z=uE_t\xi,
\]
where $s$ ranges over the other distinct weights. Thus if $t>0$ occurs once, at $j$, the whole column $u_{\cdot j}$ belongs to $B_\xi$, by division by $\xi_j$. When all positive weights are simple we have exactly the frame algebra of the support and its pointwise stabilizer. The frame theorem applies.

Finally suppose a positive weight occurs on a set $J$ of size $k\ge2$. Fix $i\in J$. The element
\[
 f=\sum_{j\in J}(u_{ij}^*u_{ij})^2
\]
belongs to $A_\xi$, since right translation by the stabilizer merely permutes these columns. Restrict to the subgroup $\bar O_k$ acting on $J$ and fixing its complement. This restriction is available in both cases. The only variable coordinates left from $z$ are a common scalar times the row sums $y_a=\sum_b v_{ab}$ of the twisted orthogonal matrix $v$.

We have $y_a^2=1$ by row anticommutation and orthogonality. For $a\ne c$ we have
\[
 y_a y_c-y_c y_a=2\sum_b v_{ab}v_{cb}=0.
\]
Thus the image of $B_\xi$ has dimension at most $2^k$. In fact it has dimension $2^k$, as one sees by restricting further to the diagonal signs. This is the cube action from \cite{bbc}.

On the other hand each $v_{ab}^2$ has bidegree zero and corresponds to the ordinary square before twisting. Thus $f$ restricts, after the linear identification, to the classical sum of fourth powers in a row of $O_k$, with all powers of $f$ corresponding to ordinary powers. Rotating in a plane gives the values $\cos^4\theta+\sin^4\theta$. These fill an interval, so the powers are linearly independent. This excludes $f\in B_\xi$ and proves strictness.
\end{proof}

For instance, on the first quadrant of the real circle there are already 3 possibilities. At an endpoint we get a twisted circle. On either open arc indicated below we recover the whole acting group. At the middle point the orbit consists of the 4 vertices of a square.

\begin{center}
\begin{tikzpicture}[scale=1.05]
\draw[gray!65,thin] (0,2.4)--(0,0)--(2.4,0);
\draw[FirstInk,line width=1.5pt] (0:2.1) arc(0:90:2.1);
\draw[dashed,gray] (0,0)--(45:2.1);
\foreach \a in {0,90} {\fill[white] (\a:2.1) circle(3pt); \draw[FirstInk,thick] (\a:2.1) circle(3pt);}
\fill[SecondInk] (45:2.1) circle(3.2pt);
\node[above] at (0,2.25) {$(0,1)$};
\node[below] at (2.1,-.04) {$(1,0)$};
\draw[SecondInk] (45:2.2)--(2.3,2.3)--(3,2.3);
\node[right,SecondInk] at (3,2.3) {$\xi=(1,1)/\sqrt 2$};
\draw[FirstInk] (20:2.2)--(3,.8);
\node[right,FirstInk] at (3,.8) {$B_\xi=Pol(\bar O_2)$};
\begin{scope}[xshift=8cm,yshift=1.2cm]
\draw[gray!65] (-1.35,0)--(1.35,0) (0,-1.35)--(0,1.35);
\draw[gray!55] (0,0) circle(1.25);
\draw[dashed,SecondInk] (45:1.25)--(135:1.25)--(225:1.25)--(315:1.25)--cycle;
\foreach \a in {45,135,225,315} {\fill[SecondInk] (\a:1.25) circle(2.8pt);}
\end{scope}
\end{tikzpicture}
\end{center}

In particular the choice $\xi=|I|^{-1/2}\sum_{i\in I}e_i$ singles out precisely the repeated-weight phenomenon as soon as $|I|\ge2$. This is quite different from what happens for classical orthogonal and unitary groups, where the choice of a unit vector is immaterial.

\medskip
\noindent\textbf{Twisting both factors.}
We end with the rectangles from \cite{liber}. Use either $\bar O_M\times\bar O_N$ or $\bar U_M\times\bar U_N$, with matrices $a,b$. For $1\leq L\leq\min(M,N)$ let $J$ be the rectangular matrix having 1 in the first $L$ diagonal positions and zero elsewhere. Recall the formulas
\[
 w_{(ij)(kl)}=a_{ik}\otimes b_{jl}^*,\qquad
 T_{ij}=\sum_{r\leq L}a_{ir}\otimes b_{jr}^*,\qquad x_{ij}=\frac{T_{ij}}{\sqrt L}.
\]
We take $\xi=J/\sqrt L$ in matrix notation. We can work with the full product, or with the effective image whose polynomial algebra is generated by the entries of $w$.

\begin{thm}\label{thm:twistrect}
The orbit algebra of the twisted rectangle identifies linearly with the classical one. For a word in the $x_{ij}$ and their adjoints its moment is the classical moment times
\[
 (-1)^{inv(i)+inv(j)},
\]
where $i,j$ are the lists of outside row and column indices. For both the full product and the effective image we have $B_\xi=A_\xi$ exactly when $L=1$.
\end{thm}

\begin{proof}
Expand a word using the sums defining $T$. The list of summation indices is the same in both factors. Its inversion sign occurs twice, so it disappears before we take the integral. The remaining sign depends only on the outside indices, giving the linear identification and the moment assertion.

In the full product, imposing $T=J$ amounts to $aJ=Jb$, by multiplying on the right by $b$. Thus both matrices preserve their initial $L$-blocks and the 2 leading blocks coincide. Indeed the displayed condition first kills one off-diagonal block in each matrix, and $a^*J=Jb^*$ kills the others. Since the 2 factors commute, the common block has commuting entries and adjoints. Anticommutation now forces products of distinct entries in one row or column to vanish. The common block therefore belongs to the classical monomial group, with signs in the real case and phases in the complex case. Conversely this block and the 2 remaining twisted blocks satisfy all the equations, with different blocks commuting.

At $L=1$ the common scalar block is just the classical one. As in the frame proof, after setting the off-diagonal blocks to zero only the twists on the 2 complementary blocks survive. Identifying the scalar entries is then a homogeneous relation of degree zero. Hence the stabilizer quotient map is the classical one as a linear map, and so are the coinvariant spaces. Classical transitivity and the first assertion give equality. This gives equality also in the effective image. Indeed restriction of the full stabilizer map to $Pol(w)$ factors through the effective stabilizer map, since it sends $T$ to $J$. Thus an effective coinvariant is a full-product coinvariant as well.

Suppose now $L\ge2$. In the full product an extra invariant is
\[
 f=\sum_{r\leq L}(a_{1r}^*a_{1r})^2\otimes 1,
\]
by the monomial description. In the linear identification this is the same polynomial on the classical product, since all squares $a_{1r}^*a_{1r}$ have degree zero. It does not belong to the classical orbit algebra. Simultaneous right rotation of the first 2 columns in both matrices fixes $T$ but changes $f$ at the identity from 1 to $1/2$ for a rotation by $\pi/4$. Thus $f$ does not belong to the twisted orbit algebra either.

There is a point to check for the effective image. Its stabilizer might impose fewer relations on the $w$ than the computation with the separate factors. Write $\pi$ for the effective stabilizer map, so $\pi(T)=J$. For $r\leq L$ unitarity gives, suppressing the tensor factor 1,
\[
 \sum_j w_{(sj)(rr)}^* T_{tj}=a_{sr}^*a_{tr},\qquad
 \sum_j T_{tj} w_{(sj)(rr)}^*=a_{tr}a_{sr}^*.
\]
In fact all $a_{is}^*a_{it}$ belong to this algebra, since they are $\sum_j w_{(ij)(s1)}^*w_{(ij)(t1)}$. After applying $\pi$ the 2 displayed sums agree, since $T$ becomes scalar. For $s\ne t$ their right sides are opposite, so both vanish under $\pi$. For $s=t$ we get
\[
 q_{sr}=\pi(a_{sr}^*a_{sr})=
 \begin{cases}\pi(w_{(ss)(rr)}^*)&s\leq L,\\0&s>L.\end{cases}
\]
For fixed $r$ the $q_{sr}$ sum to 1 and are pairwise orthogonal, since
\[
 (a_{sr}^*a_{sr})(a_{tr}^*a_{tr})
 =(a_{sr}^*a_{tr})(a_{tr}^*a_{sr})
\]
by normality and centrality of squared moduli. Thus they are projections. For $s\leq L$ their row sum over $r\leq L$ is also 1, by $\pi(T_{ss}^*)=1$. Now
\[
 (id\otimes\pi)\Delta(a_{1r}^*a_{1r})
 =\sum_{s\leq L} a_{1s}^*a_{1s}\otimes q_{sr}.
\]
Squaring and summing over $r\leq L$ gives $f\otimes 1$, as desired.
\end{proof}

We can now compare 2 ways of seeing a twisted square matrix group as an affine homogeneous space. Taking all its columns as a frame gives the full stabilizer quotient. Taking the orbit of the identity under left and right multiplication gives the same coordinate algebra. Indeed $ab^*$ is again a twisted matrix by the coproduct formula, since adjoint transposition preserves the defining relations, and setting $b=1$ recovers $a$. Yet for size at least 2 this orbit misses part of the stabilizer quotient. Thus even when we know the space, its generators and all their joint moments, the question about the stabilizer still depends on how the space was obtained.

\end{document}